\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}

\usepackage{flafter}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns}
\definecolor{bluegreen}{HTML}{007084}
\definecolor{rust}{HTML}{B44215}
\definecolor{violet}{HTML}{6A4B9B}
\definecolor{ink}{HTML}{35425C}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=bluegreen,citecolor=bluegreen,urlcolor=bluegreen,
pdfauthor={Haibo Lu},pdftitle={Slow manifolds and interlacing diffusion spectra in fast-reaction systems}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{cons}[thm]{Construction}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}

\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mathcal A}

\newcommand{\E}{\mathcal E}

\newcommand{\K}{\mathcal K}

\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}

\newcommand{\X}{\mathcal X}

\newcommand{\Sc}{\mathcal S}
\newcommand{\D}{\mathrm D}
\newcommand{\di}{\,\mathrm d}

\newcommand{\sym}{\operatorname{sym}}
\newcommand{\sa}{\operatorname{sa}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\no}[2]{\lVert #1\rVert_{#2}}

\newcommand{\cs}{C_*}
\newcommand{\bm}[1]{\boldsymbol{#1}}
\newcommand{\hd}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\stp}[2]{\hd{Step #1. #2}}
\newcommand{\pt}[1]{\par\noindent\textbf{(#1)}\enspace}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Slow manifolds and interlacing diffusion spectra]{Slow manifolds and interlacing diffusion spectra in fast-reaction systems}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{2 January 2027}
\begin{document}
\begin{abstract}
We study locally invariant graphs over current slow coefficients in
coupled fast-reaction systems on the cubic three-torus with fixed,
possibly unequal slow diffusivities. Below the fast decay scale, cutoff
balance and finite matrix tests characterize the existence of $C^1$ graphs
through zero with uniformly bounded slopes and uniform normal domination.
We optimize the relative exponent for families covering all small
relaxation times $\eps$. The largest retained rate is asymptotic to a
prescribed diverging continuous scale whose product with $\eps$
converges below the fast bound. With one cutoff per speed, positivity
requires a common reaction-corrected gap. Allowing spectral splitting
at repeated speeds guarantees a positive supremum.
Tracking without domination is possible at equal diffusion rates across
waves. For any two distinct speeds, coupling can place the sharp
limiting cutoff anywhere strictly between zero and the fast rate for
uniformly bounded, uniformly Lipschitz graphs on a fixed ball as both
cuts grow.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
A high Fourier mode of a slow field can decay faster than a low mode
of a fast field. With several slow diffusivities even modes at the
same wave vector can have different decay rates. On the cubic
three-torus $\T^3=(\R/2\pi\Z)^3$ we consider
\begin{equation}\label{pde}
 \begin{aligned}
 u_t&=D\Delta u+A(x)u+\eps^{-1} f(x,u,v),\\
 v_t&=S\Delta v+g(x,u,v),
 \end{aligned}
\end{equation}
where $D,S$ are constant real symmetric positive definite matrices.
The relaxation time is $\eps>0$. The fields have arbitrary finite
numbers of components. We assume a smooth attracting branch $u=h(x,v)$
of $f=0$ through the zero equilibrium. We ask which coefficients of
$v$ can be prescribed at the current time on a locally invariant
manifold of \eqref{pde}.

Hummel and Kuehn \cite[\S5]{HK} split the slow space by decay rates
and prescribe the slower part. For fast reactions, Kuehn and Sulzbach
\cite[Theorem 3.1, (3.1)]{KS} obtain slow manifolds under a gap
condition. They ask about existence and counterexamples when this
condition fails \cite[\S4, p.~34]{KS}. On the cubic torus the gaps
between successive distinct Laplacian energies are at most three
by the three-square theorem \eqref{three}.
Pooling the diffusion spectra can reduce the largest available gap
further. We give examples with exact locally invariant graphs on
a fixed ball for which the strict condition \cite[(Y7)]{KS} fails
at every cut in the representation of Section~\ref{sec:gap}.

\subsection{Which rates to separate}
Write $s_i$ for the distinct eigenvalues of $S$, $E_i$ for their
eigenspaces and $\Pi_i$ for the orthogonal projections onto $E_i$.
An $E_i$-wave of energy $j=|k|^2$ has diffusion rate $s_i j$.
Let $\Lambda$ denote the largest retained diffusion rate.
For the selection problem we ask for exponential contraction in
the quotient by the tangent space relative to every tangent
direction. We call this property normal domination and give its
uniform version in Section~\ref{sec:criterion}. For locally invariant
$C^1$ graphs through zero with uniformly bounded slopes and uniform
normal domination, we prove that every wave of rate below
$\Lambda-O(1)$ must be retained. Thus we retain $E_i$ up to energy
$\Lambda/s_i+O(1)$. Even a bounded change at these endpoints can
decide whether domination holds.

The bounded correction to the diffusion rates comes from the
response of the fast field. Write
\[
 F=f_u,\qquad B=f_v,\qquad G=g_u,\qquad H=g_v
\]
at $(x,h(x,v),v)$. For a slow variation of diffusion rate
$s_i j$ put $\theta=\eps s_i j$. Substituting a fast variation
of the same rate into the frozen fast equation gives the leading
response $K_i$ and the corresponding reaction on $E_i$,
\begin{equation}\label{response}
 \begin{split}
 K_i(x,v,\theta)&=\big[\theta(D/s_i-I)-F\big]^{-1}B|_{E_i},\\
 M_i(x,v,\theta)&=\Pi_i\big(H|_{E_i}+G K_i(x,v,\theta)\big).
 \end{split}
\end{equation}
In particular $K_i(x,v,0)=h_v|_{E_i}$. At positive $\theta$,
substituting $h_v$ in place of $K_i$ can give a different selection.
For unequal fast diffusivities we also have to check stability of
$F-rD$ for every $r\ge0$. Diffusion-driven instability can occur even
if $F$ is stable \cite[\S1]{GA}.

Let $\eps\downarrow0$ with $\eps\Lambda\to\Theta$ strictly below
the weakest decay rate of $F(x,0)-rD$ over $x\in\T^3$ and $r\ge0$.
Suppose first that $\Theta>0$ and that we choose a graph for
every small $\eps>0$. Denote the extreme real
parts of the eigenvalues of the spatial mean of $M_i(x,0,\Theta)$
by $\alpha_i\le\beta_i$. At speed $s_i$ keep the whole space $E_i$
at each wave through a positive energy $n_i$ represented by three
integer squares. Let $e_i$ be the next represented energy. The
signed gap between the corrected rates is
\begin{equation}\label{intro-gap}
 \min_i(s_i e_i-\beta_i)-\max_i(s_i n_i-\alpha_i).
\end{equation}
Theorem~\ref{thm:selection} concerns $C^1$ graphs through zero with
uniformly bounded slopes on some fixed neighborhood. With one cutoff
per speed, a positive uniform relative exponent is possible precisely
when \eqref{intro-gap} is positive for some choice of the $n_i$.
Its supremum is then the supremum of \eqref{intro-gap}. The same
statement holds at $\Theta=0$ when $\Lambda/h_*(\eps)\to1$
for a prescribed positive continuous $h_*(\eps)\to\infty$
with $\eps h_*(\eps)\to0$. Given the rational relations among the
reciprocal speeds and exact real comparisons, we give a finite
procedure for the optimization.

When a speed is repeated, we can split $E_i$ into groups of
generalized eigenspaces of the mean of $M_i(x,0,\Theta)$, one
group per real part $c$ of its eigenvalues. We retain each group
below a common threshold in $s_i j-c$. Orthogonal projection onto
the span of the retained directions gives physical coordinates
even when the groups are oblique to each other. The supremum of
the resulting gaps is positive and equals the supremal relative
exponent among all orthogonal projections commuting with slow
diffusion. In both cases we prescribe only the leading growth
of the rank,
\[
 \frac{4\pi}{3}\Lambda^{3/2}\sum_i(\dim E_i)s_i^{-3/2}.
\]
If the largest retained rates differ by $O(1)$, these choices
can differ only in a band of bounded width. Equal leading ranks
alone give no such bound. A Jordan block at either bounding rate
can prevent attainment of the optimal exponent.

Theorem~\ref{thm:criterion} treats individual sequences of
projections without requiring spatial separation of wave vectors
within a speed. The finite matrices retain the coupling between
waves of the same speed in a band. Besides exponential separation
we need a uniformly bounded inverse for projection of the slower
matrix subspace onto the prescribed coordinates. The test concerns
existence \emph{with} uniform normal domination. Excluding invariant
graphs themselves requires a separate argument.

\subsection{A fixed physical neighborhood}
Theorem~\ref{thm:fixed} gives a sufficient condition on a prescribed
$H^4$ ball. With one cutoff per speed we use \eqref{intro-gap}
with the symmetric parts of the means evaluated at a common slow
field. We require a uniform positive margin on a larger ball.
For a given cut, $\Lambda$ must be large, $\eps\Lambda$ must stay
strictly below the fast bound on that ball, and distinct wave
vectors in the band must be sufficiently far apart at each speed.
For selection below the fast bound, one pattern with strict
margin at the target suffices. Lemma~\ref{lem:repeat} moves it to
high rates with the required separation.

Even with coupling in both directions the graphs attract nearby
solutions. On fixed input balls the graph at the retained part of
$v$ differs from $(h(x,v),v)$ by $O(\eps+\Lambda^{-1})$ in $H^2$,
including first derivatives. The projected slow flows have this
$C^1$ accuracy in $H^4$ from time zero on fixed intervals where
the critical orbit stays uniformly inside the ball.

For every pair of distinct speeds, Theorem~\ref{thm:sharp} gives a
family in which we can prescribe the limiting cutoff anywhere
strictly between zero and the fast rate. Here we seek graphs
on a fixed ball with uniformly bounded values and Lipschitz constants,
using growing energy cuts for both speeds.
A retained wave generates a fast response that differs from
its equilibrium value. This difference drives an omitted wave at another
speed. At equal decay rates the resulting generalized eigenvector
precludes a Lipschitz graph through the equilibrium. On the prescribed
ball, uniform bounds alone require a graph to contain the equilibria
used in this argument. On a smaller neighborhood the same system admits
normally dominated graphs beyond the threshold.

\subsection{Error and slope of the fast component}
Theorem~\ref{thm:quant} compares a nearby solution with one orbit
on the graph, allowing an adjustment of the initial slow coordinates.
Tracking holds even on the half-line if the projected solution stays
in a smaller ball. For comparison with the critical equation on a
fixed interval, Proposition~\ref{prop:free} needs no spectral cut.
The error in the slow field and its first variation is $O(\eps)$
in $H^4$ for bounded initial fields sufficiently close to the branch
in $H^2$ when the critical orbit stays uniformly inside the domain.

On the graph itself the fast field can still be far from
$h(x,v)$ in $H^4$. If a variation in some $E_i$ changes
the branch in a component of diffusivity different from $s_i$,
Theorem~\ref{thm:loss} gives the sharp scale
\[
 \min(1,\eps\Lambda)\Lambda^{-\sigma/2},\qquad 0\le\sigma\le2,
\]
for this error in $H^{4-\sigma}$ on a fixed ball. The lower
bound applies to uniformly bounded continuous invariant graphs
if every diffusion rate below $\Lambda-O(1)$ is retained.
Proposition~\ref{prop:formula} gives a more accurate comparison
in $H^4$ using the response \eqref{response} at each frequency.

Theorem~\ref{thm:cost} determines the infimum of the asymptotic
Lipschitz bounds on the fast component of a local graph, even
if we require a relative exponent arbitrarily close to optimal.
At a common scaled spatial energy $r=\eps |k|^2$ one must combine
the columns $K_i(x,0,s_i r)$ for all $s_i r\le\Theta$ and take
the supremum of the resulting matrix norm over $x,r$.
We also have to include the operator norm of multiplication by
$h_v(x,0)$ on $H^4$. The larger of these two bounds is sharp.
We obtain the lower bound by prescribing the amplitudes of a
packet at a common terminal time. A related test at a singular
response excludes even graph germs with a uniform linear bound at
zero for a class with noncommuting fast matrices.

\subsection{Relation to earlier constructions}
For a scalar diffusion operator on each field, the unpublished
manuscript \cite[Theorems A--D]{LuScalar} constructs exact graphs
by subtracting the fast response on a sparse band. It proves the
single-speed rule $3-(\beta_1-\alpha_1)$ for $s_1=1$, an obstruction
by transfer between components of that speed and estimates in two
Sobolev norms. Its Section~11 also tests slopes and approximation
errors by short waves. We use these ideas and the cutoff by initial
segments of Fourier coefficients in \cite[\S5.1]{LuFold}. The present argument
compares a finite matrix evolution with the full tangent and quotient
evolutions. This allows different cuts at different speeds, projections
inside a multiple speed, and a fast matrix $D$ that need not commute
with $F$. We give the proofs for \eqref{pde} here.

Exponential dichotomies and frequency tests already enter abstract
inertial manifold theory. For example, Anikushin
\cite[Theorem 7, \S5.3]{Ani} derives a quadratic inequality from
a resolvent condition and recovers a classical gap bound.
Our local test eliminates both the fast field and the slow waves
outside a band. Its necessity concerns the resulting matrix
evolution and its projection onto the given coordinates.

Kostianko and Zelik \cite[Proposition~4.4 and Remark~4.5]{KZ}
give an obstruction over a prescribed base for a principal operator
with Jordan blocks. Under strict violation of their gap condition
they choose a bounded linear perturbation that brings two rates
together and introduces a rotation. The projection then fails to be
injective on the proposed inertial manifold. In
Theorem~\ref{thm:sharp} the diffusion matrices are symmetric and the
reaction is fixed as the cuts vary. We choose an equilibrium where
the reaction transfers a retained wave to an omitted one. In
Lemma~\ref{lem:res} we detect a nonzero vector in the kernel of
the projection by applying the shifted generator to a generalized
eigenvector.

Spatial averaging on the cube goes back to Mallet-Paret and Sell
\cite{MS}. Kostianko, Li, Sun and Zelik
\cite[(4.4), Theorem 4.2, Propositions 6.1--6.2]{KLSZ} use approximation
by a scalar on intermediate modes. For systems the mean can be a
matrix \cite[discussion after Lemma 7.19]{Zelik}. In complex
Ginzburg--Landau equations rapid oscillations due to dispersion
permit additional averaging \cite[\S3]{KSZ}. In \eqref{pde}, waves
near the same large diffusion rate at distinct speeds have radii
separated by order $\sqrt{\Lambda}$. This accounts for the
compression to $E_i$ in \eqref{response}. Within a speed we need
to arrange spatial averaging simultaneously with the desired
three-square gaps. For equal diffusion on a Neumann cube, Romanov
\cite[Lemmas 3.2--3.3 and Proposition 3.4]{Rom} excludes normally
hyperbolic inertial manifolds using four equilibria at which the real
parts of the reaction Jacobian eigenvalues differ by $0,1,2,3$,
respectively.

For a partly dissipative FitzHugh--Nagumo system Zhao and Wang
\cite[Main Theorem]{ZW} prescribe low voltage modes, with fixed
dimension for sufficiently large damping in the recovery ODE.
In \eqref{pde} the fast field diffuses and its forcing derivative
can grow like $\eps^{-1}$. A full slow graph is available for the
linear equal-diffusion problem in \cite[(2.1), Theorem 3.3]{KLS}.
The small-cross-diffusion theorem in \cite[(1.5), (S1), (G),
Theorem 2.1]{DKSTT} takes the cross coefficient to zero and assumes
a gap. Thin-domain reduction in \cite[Remark 4.11, Theorems 4.25
and 5.6]{Thin} distinguishes an exact splitting construction from
an approximate expansion. Spectral renormalization
\cite[Theorems 3.2, 4.5 and 8.3]{Ren} creates a gap at high
frequencies and compares the resulting flow to the original one.
The graphs here are invariant for \eqref{pde} with its full diffusion
operators. Their dimension counts free current coordinates.
In Galerkin approximation at a fold the rank specifies the
truncation used to resolve the manifold \cite[\S6]{Fold},
\cite[Theorems A--C]{LuFold} or its tangent spaces at first hits
\cite[Theorems A--D]{LuT}.

\hd{Organization}
We use the matrix test of Section~\ref{sec:criterion} to optimize
the cuts in Section~\ref{sec:selection}. Sections~\ref{sec:fixed}
and~\ref{sec:obstruction} treat a prescribed ball. The fast
estimates of Section~\ref{sec:fast} enter both directions of
Theorem~\ref{thm:criterion}. For necessity we pass from domination
to a jump problem \eqref{green} on the full space. Strictly below
the fast bound, \eqref{small-out} allows us to correct the source
so that the band equation is homogeneous away from the jump.
In Section~\ref{sec:necessary} we recover the matrix splitting
and check injectivity and surjectivity of the prescribed
projection on the slower subspace separately.

For sufficiency, Section~\ref{sec:construction} uses the reference
evolutions of Section~\ref{sec:extension} to prove \eqref{mixed}
with terminal data in the physical coordinates. We construct
a graph for \eqref{aux} and control its slope by the product
estimate \eqref{product}. On the chart the added linear terms
cancel, giving \eqref{pde} at positive $\eps$
(Section~\ref{sec:chart}). Section~\ref{sec:dynamics} uses two
weights for domination and adjusts the initial coordinates for
tracking. In Section~\ref{sec:limits} we first compare with the
critical flow without a graph (Proposition~\ref{prop:free}),
then estimate the effect of projecting the initial data.
Sections~\ref{sec:sharpness} and~\ref{sec:cost} use high frequencies
to test the error and the slope.

\hd{Conventions and notation}
We use real fields, complexified in spectral calculations, and
normalized volume on $\T^3$. Spatial mean is denoted by
$\av{\cdot}$. We write
$\no vj^2=\sum_{k\in\Z^3}(1+|k|^2)^j|\widehat v(k)|^2$,
$\nn v=\no v4$, and use Hilbert product norms.
A field argument in a pointwise function denotes substitution.
Derivatives of maps on fields are Fr\'echet derivatives.
For a matrix $L$ let $\sa(L)=\max\Re\spec L$ and
$\sym L=(L+L^*)/2$. In Fourier sums a real conjugate pair counts
two real coefficients.

\section{A criterion on the boundary modes}\label{sec:criterion}
We first specify the projections and uniform estimates in the local
problem. The matrix test will only involve the linearization at zero.
We use a separate condition along the branch for the result on a
prescribed ball.

\subsection{Branch, coordinates and dynamics}
Let $u,v$ have $l,m$ real components, respectively. Take $A$ smooth
and periodic. Write $B_R$ for the open $H^4$ ball of slow fields
about zero, and $c_4$ for an embedding constant from $H^4$ to $C^0$.
On $|z|\le c_4R_+$ assume that $h(x,z)$ is smooth and that $f,g$
are smooth on a neighborhood of the pointwise graph. We require
\begin{equation}\label{branch}
 h(x,0)=0,\qquad g(x,0,0)=0,\qquad f(x,h(x,z),z)=0.
\end{equation}
We define the fast decay bounds
\begin{equation}\label{fast-bound}
 a_e=\inf_{x,\,r\ge0}-\sa(F(x,0)-rD),\qquad
 a=\inf_{x,\,|z|\le c_4R_+,\,r\ge0}-\sa(F(x,z)-rD).
\end{equation}
Here and below $x\in\T^3$. For the local construction we require
$a_e>0$. The largest eigenvalue of $\sym(F(x,z)-rD)$ tends to
$-\infty$ uniformly as $r\to\infty$, so both infima reduce to
compact sets. Thus we can take $a$ arbitrarily close to $a_e$ by
reducing $R_+$. For $0\le\theta<a$ the inverses in \eqref{response}
exist, since $r=\theta/s_i$ gives $\sa(F-rD+\theta I)<0$.
When $D=dI$, \eqref{fast-bound} only tests $r=0$.

Set $\A=-S\Delta$. A projection $P$ will be a nonzero finite-rank real
$H^4$-orthogonal projection commuting with $\A$, so that it preserves
each diffusion eigenspace. Set $Q=I-P$ and
\begin{equation}\label{balance}
 \Lambda=\max\spec\A|_P,\qquad \tau=\min\spec\A|_Q.
\end{equation}
Here a restriction to a projection means restriction to its range.
A family is \emph{balanced} if $\Lambda-\tau$ is bounded above.
This requires all eigenspaces below $\Lambda-O(1)$ to be retained.
Such projections are uniformly bounded also on $H^j$, $0\le j\le4$.
Indeed on an eigenspace of rate $\rho$ the factors
$(1+\rho/s_i)^{(j-4)/2}$ for changing order are comparable across
speeds, uniformly in $\rho$.
In particular for balanced cuts and large $\Lambda$,
\begin{equation}\label{weak-tail}
 \no{Qv}j\le C\Lambda^{-(4-j)/2}\nn v,\qquad 0\le j\le4 .
\end{equation}

\begin{defn}\label{def:graph}
A graph over $P$ on the ball of radius $R$ is a map
\begin{equation}\label{graph}
 \Gamma(p)=(U(p),p+q(p)),\qquad p\in P B_R,\qquad Pq=0 ,
\end{equation}
with values in the $H^4$ product space $\X$. Local forward invariance
means that solutions starting on the graph remain on it while
$p=Pv$ stays in the chart. For a germ at an equilibrium it suffices
to have this property locally in space and forward time.
On a $C^1$ graph, $T(t)$ denotes the tangent evolution and $N(t)$
the induced evolution on the quotient of $\X$ by the tangent space,
with its quotient norm. We say that a family has \emph{uniform normal
domination} of relative exponent $\beta>0$ if
\begin{equation}\label{domination}
 \nn{N(t)}\,\nn{T(t)^{-1}}\le C e^{-\beta t}
\end{equation}
along graph orbits in the charts, with a common constant.
We measure slopes by $\nn{\D(U,q)}$ from the base in $H^4$.
\end{defn}

By invariance the exact equation for the coordinates is
\begin{equation}\label{reduced}
 p_t=-\A p+P g(x,U(p),p+q(p)).
\end{equation}
On a $C^1$ graph the finite-dimensional variational equation for
\eqref{reduced} gives an invertible tangent evolution $T(t)$ between
the corresponding tangent spaces. At an equilibrium we require
\eqref{domination} for all $t\ge0$ even for a germ. Absolute contraction
of $N(t)$ and tracking by a graph solution are separate estimates.

\subsection{The finite matrices}
Consider a sequence with $\eps\to0$, $\Lambda\to\infty$ and
$\limsup\eps\Lambda<a_e$. We also allow families indexed by all
small $\eps$, with eventual assertions understood accordingly.
For $L>0$ let
\begin{equation}\label{band}
 I_b=\bm1_{\{|\A-\Lambda|\le L\}},\quad I_o=I-I_b,\quad
 P_b=P|_{I_b},\quad Q_b=Q|_{I_b},\quad P_o=P|_{I_o},\quad Q_o=Q|_{I_o}.
\end{equation}
The subscript $b$ denotes the band and $o$ its complement.
For fixed $L$ the radii $|k|=\sqrt{\Lambda/s_i}+O(L/\sqrt\Lambda)$
distinguish the speeds. We arrange separation within a speed
in Lemma~\ref{lem:repeat}.
Put $M=\diag_i M_i$ relative to $\bigoplus_i E_i$.
With $\theta=\eps\Lambda$ form the real matrix
\begin{equation}\label{matrix}
 C_L=-\A|_{I_b}+ I_b M(x,0,\theta)|_{I_b}.
\end{equation}
Its entries require only Fourier coefficients of the functions
in \eqref{response} at differences of band vectors.
All matrix norms on the band use the $H^4$ weights. The matrix
can have dimension increasing with $\Lambda$.

\begin{defn}\label{def:test}
For $d>0$ we say the matrices pass the test at $d$ if there is
$K\ge1$ such that for arbitrarily large \emph{fixed} $L$, eventually
one can choose a real $\lambda$ with $|\lambda-\Lambda|\le K$
and the following properties.
The spectrum of $C_L+\lambda I$ misses the imaginary axis.
Write $\mathsf R_+,\mathsf R_-$ for its projections onto the generalized
eigenspaces in the open right and left half-planes, respectively. Then
\begin{align}
 \nn{e^{-t(C_L+\lambda I)}\mathsf R_+},\
 \nn{e^{t(C_L+\lambda I)}\mathsf R_-}&\le K e^{-dt}\quad(t\ge0),\label{split}\\
 P_b:\ran\mathsf R_+\longrightarrow\ran P_b
 &\text{ is bijective with inverse }J_b,\quad\nn{J_b}\le K .
 \label{transverse}
\end{align}
The same $K$ works for all the indicated $L$ and parameters.
\end{defn}

How far along the family we must go in Definition~\ref{def:test}
may depend on the fixed width $L$. The center $\lambda$ may vary
with both $L$ and $\eps$, but $K$ is uniform in both.

Eigenvalue locations alone do not control transient growth in
\eqref{split}. Condition \eqref{transverse} tests the coordinates.
Once $\dim\ran\mathsf R_+=\dim\ran P_b$, the quantity to bound
away from zero is
$\sigma_{\min}(P_b|_{\ran\mathsf R_+})$, the reciprocal of
$\nn{J_b}$ in the bijective case. Neither test requires
a subspace of the full linearized PDE as input.

For strict exponents, even the time checks in \eqref{split} can
be made finite for each matrix. Write $A'=C_L+\lambda I$ and
$V_\pm(t)=e^{\mp t A'}\mathsf R_\pm$. For $0<d'<d$ choose
$t_0$ with $K e^{-(d-d')t_0}<1$. On a grid of $[0,t_0]$ containing
both ends with mesh at most $(1+\nn{A'}+d')^{-1}$, check
\[
 e^{d't}\nn{V_\pm(t)}\le K,\qquad
 e^{d't_0}\nn{V_\pm(t_0)}<1 .
\]
These inequalities follow from \eqref{split}. Conversely the
exponential from the preceding grid point costs at most a factor
$e$ after weighting. Iterating the estimate at $t_0$ thus gives
\eqref{split} with $eK,d'$. Uniformity along a family remains
essential.

\begin{main}\label{thm:criterion}
Assume \eqref{branch}. Let $\eps\to0$ and $\Lambda\to\infty$.
\begin{enumerate}
\item Suppose locally invariant $C^1$ graph germs through zero have
uniformly bounded slopes at zero and satisfy \eqref{domination} there
with common prefactor and exponent $\beta\ge0$. Then the cuts are
balanced and $\limsup\eps\Lambda\le a_e$. If the latter inequality
is strict and $\beta>0$, Definition~\ref{def:test} holds for every
$0<d<\beta/2$, in fact for all sufficiently large fixed $L$.
\item Suppose the cuts are balanced, $\limsup\eps\Lambda<a_e$
and Definition~\ref{def:test} holds at $d>0$. For each $0<\beta<2d$
there are $R>0$ and, eventually, locally invariant $C^1$ graphs
\eqref{graph} through zero on $P B_R$ with uniformly bounded slopes.
They satisfy \eqref{domination} and
\begin{equation}\label{absolute}
 \nn{N(t)}\le C e^{-(\Lambda-C)t}.
\end{equation}
The tracking and convergence estimates of
Section~\ref{sec:fixed} hold as well.
\end{enumerate}
\end{main}

Thus for $\limsup\eps\Lambda<a_e$, positive uniform domination
of the germs in Theorem~\ref{thm:criterion}(1) is possible exactly
for balanced cuts satisfying Definition~\ref{def:test} at some
$d>0$. Theorem~\ref{thm:criterion}(2) then gives graphs on a
fixed ball. Its tracking and convergence conclusions are those
of Theorem~\ref{thm:quant}, with constants allowed to depend on
the test bounds and the requested exponent. The supremal relative exponent is twice the
supremum of these $d$. We assert neither attainment nor a common
radius as the supremum is approached.

A count of lattice cubes gives, for any balanced family,
\begin{equation}\label{rank}
 \operatorname{rank}P
 =\frac{4\pi}{3}\Lambda^{3/2}\sum_i(\dim E_i)s_i^{-3/2}
       +O(\Lambda).
\end{equation}
Indeed the allowed partial eigenspaces lie between two full cuts
at $\Lambda-O(1)$ and $\Lambda$. For each speed the union of
unit cubes about the lattice points in a ball differs from that ball
only within bounded distance of its sphere. When
$\eps\Lambda\to\Theta>0$ the leading coefficient in units of
$\eps^{-3/2}$ is consequently the coefficient of $\Lambda^{3/2}$
in \eqref{rank} times $\Theta^{3/2}$.

\section{Optimal choices of slow coefficients}\label{sec:selection}
We optimize the relative exponent in Theorem~\ref{thm:criterion}.
The arithmetic depends on whether we keep each $E_i$ intact at
every wave or may separate directions with the same diffusivity.

\subsection{Whole spaces and spectral subspaces}
Write $\Sc=\{|k|^2:k\in\Z^3\}$. The three-square theorem
\cite[Theorem 4.9]{Pollack} states that the positive integers outside
$\Sc$ are exactly
\begin{equation}\label{three}
 4^h(8l+7),\qquad h,l\in\Z_{\ge0} .
\end{equation}
They have residues $0,4,7$ modulo eight, so successive elements
of $\Sc$ are at most three apart. For $n\in\Sc$ let $e(n)$ be
its successor in $\Sc$. A \emph{whole-speed cut} retains all of
$E_i$ at every wave with energy at most $n_i\in\Sc$, including all
multiplicities. Each speed has its own cutoff $n_i$.

Fix $0\le\Theta<a_e$. Form
\begin{equation}\label{means}
 m_i=\av{M_i(x,0,\Theta)},\qquad
 \alpha_i=\min\Re\spec m_i,\qquad \beta_i=\max\Re\spec m_i .
\end{equation}
For a finite list of triples $(s_j,\alpha_j,\beta_j)$ with $s_j>0$
and $\alpha_j\le\beta_j$, put
\begin{equation}\label{opt}
 \begin{aligned}
 \mathcal D(\bm n)&=\min_j\{s_j e(n_j)-\beta_j\}
                     -\max_j\{s_j n_j-\alpha_j\},\\
 \mathcal D_*&=\sup_{n_j\in\Sc,\ n_j\ge1}\mathcal D(\bm n).
 \end{aligned}
\end{equation}
For the list $(s_i,\alpha_i,\beta_i)$ from \eqref{means} denote
the supremum by $\mathcal D_{\rm w}$. For $\mathcal D_{\rm s}$
use one triple $(s_i,c,c)$ per distinct real part $c$ in $\spec m_i$.
To realize a positive gap for this second list we choose a common
threshold $\lambda$ in the gap.

\begin{cons}\label{con:flags}
At speed $s_i$ and wave $k$, take the real subspace with
complexification equal to the sum of the generalized eigenspaces
of $m_i$ for which
\begin{equation}\label{corrected}
 s_i |k|^2-\Re z<\lambda,\qquad z\in\spec m_i .
\end{equation}
Use orthogonal projection onto this subspace. Use the same $\lambda$
at every wave, avoiding all the levels in \eqref{corrected}.
\end{cons}

Complex conjugation preserves these sums and the prescription at
$-k$ is the same as at $k$. Thus the projection is real, commutes
with diffusion and is independent of the Jordan bases.
In Construction~\ref{con:flags} all directions tied at one
corrected rate lie on the same side of the cut. In particular
we never separate a conjugate pair or split a Jordan chain.

For Figure~\ref{fig:flags} take $s_1=1$, $s_2=2$,
$m_1=\left(\begin{smallmatrix}0&4\\0&4\end{smallmatrix}\right)$
and $m_2=(1)$. In row order $(s_i,c)=(1,0),(1,4),(2,1)$,
the threshold $\lambda=7.5$ gives cuts $(6,11,4)$.
The raw rates interlace, with $\Lambda=11$ and $\tau=8$.
After correction the gap is $(7,8)$, of length one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,>=Stealth,ink]
\begin{scope}[x=5.15mm,y=6mm,xshift=4.25mm,yshift=8mm]
\fill[bluegreen!10] (7,-.55) rectangle (8,2.55);
\draw[violet,densely dashed,thick] (7.5,-.55)--(7.5,2.55);
\node[violet,above] at (7.5,2.55) {$\lambda=7.5$};
\foreach \y/\shift/\speed/\list in {
 7/0/1/{6,8,9,10,11,12,13},6/4/1/{6,8,9,10,11,12,13},5/1/2/{6,8,10,12},
 2/0/1/{6,8,9,10,11,12,13},1/4/1/{6,8,9,10,11,12,13},0/1/2/{6,8,10,12}}{
 \node[anchor=east,ink] at (1.7,\y) {$(\speed,\shift)$};
 \draw[ink!45] (1.73,\y)--(13.24,\y);
 \foreach \j in \list{
  \pgfmathsetmacro{\xp}{\j-(\y<4 ? \shift : 0)}
  \pgfmathtruncatemacro{\kept}{(\j-\shift)<7.5}
  \ifnum\kept=1
    \filldraw[bluegreen] (\xp,\y) circle (2.45pt);
  \else
    \draw[rust,fill=white,line width=1pt] (\xp,\y) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);
  \fi
 }
}
\foreach \y in {7.85,-.84}{
 \draw[ink,->] (1.73,\y)--(13.45,\y);
 \foreach \x in {2,...,13}{
  \draw[ink] (\x,\y+.08)--(\x,\y-.08);
  \ifdim\y pt>1pt
   \node[ink,above] at (\x,\y+.04) {$\x$};
  \else
   \node[ink,below] at (\x,\y-.04) {$\x$};
  \fi
 }
}
\node[anchor=east,ink] at (1.7,8.22) {$(s_i,c)$};
\node[anchor=west,ink] at (13.5,7.85) {$s_i j$};
\node[anchor=west,ink] at (13.5,-.84) {$s_i j-c$};
\draw[rounded corners=2pt,violet] (9.63,5.58) rectangle (10.37,7.42);
\draw[violet,->] (9.67,5.58) to[out=218,in=28] (8.52,4.26);
\node[violet,anchor=east] at (8.53,4.14) {one free line at $j=10$};
\end{scope}
\draw[ink!40] (88,-2)--(88,61);
\node at (119.5,57.5) {\textbf{One wave} \quad $j=10$ in $E_1$};
\begin{scope}[shift={(105,20)},x=25mm,y=25mm]
 \draw[ink!72,->] (0,-.45)--(0,1.16) node[above,ink] {$x_2$};
 \draw[ink!72,->] (-.5,0)--(1.5,0) node[right,ink] {$x_1$};
 \draw[ink,densely dashed,thick] (-.45,.45)--(.5,-.5) node[right] {$\ker P$};
 \draw[bluegreen,line width=1.15pt] (-.41,-.41)--(1.04,1.04) node[right] {$\ran P$};
 \draw[rust,line width=1.1pt,->,shorten <=1.5mm,shorten >=.8mm] (1,0)--(0,0);
 \node[rust,anchor=north] at (1.48,-.06) {$\ker\mathsf R_+$};
 \draw[violet,line width=1pt,->,shorten <=1.5mm,shorten >=4.1mm] (1,0)--(.5,.5);
 \draw[violet,line width=.8pt] (.615,.385)--(.5,.5);
 \draw[ink,line width=.6pt] (.41,.41)--(.50,.32)--(.59,.41);
 \draw[rust,line width=1pt,fill=white] (1,0) ++(-2.4pt,-2.4pt) rectangle ++(4.8pt,4.8pt);
 \node[below] at (1,-.035) {$z$};
 \fill[bluegreen] (.5,.5) circle[radius=2.8pt];
 \node[above left,inner sep=4pt] at (.5,.5) {$Pz$};
 \fill[ink] (0,0) circle[radius=1.65pt];
 \node[anchor=north,inner sep=1pt] at (.14,-.62) {$\mathsf R_+z=0$};
\end{scope}
\end{tikzpicture}
\caption{The same levels $6\le s_i j\le13$ before and after
subtracting $c$, with one disc (retained) or square (omitted)
per level in each row. The right panel compares projections of
$z=(1,0)$.}
\label{fig:flags}
\end{figure}

At $j=10$ in $E_1$ the free line is spanned by $(1,1)$.
For the shifted mean block $m_1+(\lambda-10)I$ the spectral
projection $\mathsf R_+$ has this range and kernel $\R(1,0)$.
The orthogonal projection $P$ has kernel $\R(1,-1)$.
Thus for $z=(1,0)$ we have $\mathsf R_+z=0$ and $Pz=(1/2,1/2)$.
On the common range $P$ is the identity, so for this block the
inverse $J_b$ in \eqref{transverse} is inclusion.

For whole-speed cuts the spread of four at speed one bounds
\eqref{opt} above by $3-4=-1$. The successors of $(110,54)$ are
$(113,56)$, giving $\min(109,111)-\max(110,107)=-1$.
Thus $\mathcal D_{\rm w}=-1$. For the three rows of
Figure~\ref{fig:flags}, the cuts $(443,446,222)$ have successors
$(445,449,224)$. The corrected intervals $(443,445)$, $(442,445)$
and $(443,447)$ share the gap $(443,445)$, so
$\mathcal D_{\rm s}\ge2$. A larger gap would be at
least three by integrality. The two speed-one gaps would then
both have length three and their starting energies would differ
by four. This is impossible since every gap of three starts at
$6\bmod8$ by \eqref{three}. Thus $\mathcal D_{\rm s}=2$.

For the optimization, let $h_*(\eps)$ be any positive continuous
function tending to infinity with $\eps h_*(\eps)\to\Theta$.
We consider families for every sufficiently small $\eps>0$ with
$\Lambda/h_*(\eps)\to1$. If $\Theta>0$ we may simply take
$h_*(\eps)=\Theta/\eps$, and this convention imposes only
$\eps\Lambda\to\Theta$. We allow the neighborhood, slopes and
prefactor in \eqref{domination} to depend on the proposed exponent.

\begin{main}\label{thm:selection}
Assume \eqref{branch} and $0\le\Theta<a_e$. For locally invariant
$C^1$ graphs through zero with uniformly bounded slopes on some
fixed ball, the following hold.
\begin{enumerate}
\item Among whole-speed cuts a positive uniform relative exponent
is possible exactly when $\mathcal D_{\rm w}>0$. In that case its
supremum is $\mathcal D_{\rm w}$.
\item Among all projections of Section~\ref{sec:criterion} the supremum
is $\mathcal D_{\rm s}>0$. Construction~\ref{con:flags} realizes
every smaller positive exponent.
\end{enumerate}
In both cases one can take $\Lambda=h_*(\eps)+O(1)$ for each
strictly smaller positive exponent. If the linearization at zero is
spatially constant, the upper bounds apply along any sequence
$\Lambda\to\infty$, $\eps\to0$, $\eps\Lambda\to\Theta$.
\end{main}

Thus for distinct simple slow speeds there is always a positive
local exponent below $a_e$, even with large coupling. With one
speed $s_1$ the whole-speed answer is
$3s_1-(\beta_1-\alpha_1)$ when positive, since
$e(110)=113$ by \eqref{three}. With $s_1=1$, $D=dI$ this recovers
the local threshold of \cite[Theorem D]{LuScalar} on the stated
scales. The upper bound for that single speed also holds without a
prescribed scale by the residue argument using \eqref{two-edges}
at the end of the proof of Theorem~\ref{thm:selection}(1).

\subsection{Simultaneous shell selection}
To realize a gap from \eqref{opt}, we move a finite pattern of
levels to high energies. At the same time we separate the wave
vectors on each band. The list may contain repeated speeds.

\begin{lem}\label{lem:repeat}
Fix a list $s_1,\ldots,s_p>0$, positive $n_j\in\Sc$, and
$B_0,b,\delta>0$. There are arbitrarily large positive $t$ with
bounded gaps for which one can choose $n'_j\in\Sc$ satisfying
\begin{equation}\label{translate}
 |s_j(n'_j-n_j)-t|<\delta,\qquad
 e(n'_j)-n'_j=e(n_j)-n_j .
\end{equation}
For each $j$ distinct vectors in
$\{k:\big||k|^2-n'_j\big|\le B_0\}$ have distance greater than $b$.
Equal speeds have equal integer increments.
\end{lem}
\begin{proof}
We first preserve the energy gaps, then exclude short displacements
and finally translate all the levels by nearly the same amount.

\stp{1}{Lattice and energy gaps}
Put $r=(1/s_j)_j$. Let $V$ be the real subspace perpendicular to
all integer relations on $r$, that is, all $a\in\Z^p$ with $a\cdot r=0$.
Choose an integer matrix $U$ whose columns are a lattice basis of
$V\cap\Z^p$. Such a basis spans $V$ by rational elimination. Write
$r=U\omega$. The entries of $\omega$ are rationally independent,
since a further rational relation would place $r$ in a proper
rational subspace of $V$. No row $U_j$ is zero and equal speeds
give equal rows. We use increments $U_j z$, $z\in\Z^{\dim V}$.

By \eqref{three}, membership of each positive integer from $n_j$
through $e(n_j)$ is determined by its residue modulo a sufficiently
large power of two. We impose $z=0$ modulo a common such power.

\stp{2}{Separation of wave vectors}
We refine the congruence argument of \cite[Lemma 3.1]{LuScalar}.
Suppose $0<|a|\le b$, $|k|^2=n'_j+i$, $|k+a|^2=n'_j+l$ and
$|i|,|l|\le B_0$, where $n'_j=n_j+U_jz$. Then
\begin{equation}\label{crossproduct}
 d_a=|a|^2,\qquad k\cdot a=w=(l-i-d_a)/2,\qquad
 |a\times k|^2=d_a(n'_j+i)-w^2 .
\end{equation}
Only integral $w$ need be considered. For each choice of row,
$a$ and integral offsets $|i|,|l|\le B_0$ choose a fresh odd prime
$q\nmid d_a$ for which $-d_a$ is a nonsquare and $U_j$ is nonzero
modulo $q$. There are infinitely many such primes. Indeed, list the
previously used primes and the common prime divisors of the entries
of $U_j$, omitting all primes dividing $2d_a$. Take $u>0$ with $u\equiv-1\bmod 8d_a$ and
$u\equiv1$ modulo each listed prime. By quadratic reciprocity
$(-d_a/u)=-1$, since $(2/u)=1$ and $(p'/u)=1$ for odd primes
$p'\mid d_a$. Some prime divisor $q$ of $u$ therefore satisfies
$(-d_a/q)=-1$, and it divides neither $2d_a$ nor the entire row.

Prescribe $d_a(n'_j+i)-w^2\equiv q\bmod q^2$. Some entry of
$d_a U_j$ is a unit modulo $q^2$, so we can choose a solution
class for $z$. On $a^\perp$ over $\mathbb F_q$ the dot product
has determinant $d_a$ up to squares, as we see by adjoining $a$
to a basis. Since $-d_a$ is a nonsquare, this binary form has no
nonzero isotropic vector. By \eqref{crossproduct}, $a\times k$
would have zero squared length modulo $q$, hence vanish modulo $q$.
Its squared length would then vanish modulo $q^2$, a contradiction.
We combine the chosen
classes by the Chinese remainder theorem to obtain
$z\equiv z_0\bmod M_0$.

\stp{3}{Simultaneous translation}
On the torus $\R^{\dim V}/M_0\Z^{\dim V}$ the line $t\omega$ visits
each open ball at positive times with bounded waiting time.
Indeed the average over an interval of length $T$ of each nonconstant
Fourier character along the line is $O(1/T)$ uniformly in the
starting time. For a smooth nonnegative function of positive integral
supported in the ball, absolute convergence of its Fourier series
therefore gives uniform convergence of the time averages to a
positive mean. In a sufficiently small ball about $z_0$ we obtain
$z\equiv z_0\bmod M_0$ with
$|s_j U_j z-t|=|s_j U_j(z-t\omega)|<\delta$ for every $j$.
This proves \eqref{translate}, since all new energies are positive
for large $t$.
\end{proof}

For each fixed $L$, band vectors at distinct speeds are separated
by at least $c\sqrt\Lambda$ for large $\Lambda$, by their radii.
For a multiplication operator with symbol $a(x)$ bounded in $H^4$,
a compression in which all contributing Fourier differences have
length greater than $b$ has norm on the band at most
\begin{equation}\label{sap}
 C\sum_{|k|>b}|\widehat a(k)|
       \le C(1+b)^{-5/2}\nn a\qquad(\Lambda>2L).
\end{equation}
Indeed the weights are comparable within the band, so Young's
inequality followed by Cauchy--Schwarz gives the bound. In particular
all off-diagonal speed compressions tend to zero. With the
separation of Lemma~\ref{lem:repeat}, multiplication on each
speed is close to its mean on the entire band.

\subsection{Necessary inequalities at two rates}
An upper bound obtained by allowing a small loss in the exponent
can miss an obstruction at equality. We compare two matrix
exponentials with no such loss. This will also permit tests on
individual waves without requiring separation throughout a band.

For a sequence of represented energies $j\to\infty$ we use
$k\in\Z^3$ with $|k|^2=j$ such that
\begin{equation}\label{direction}
 \big||k+l|^2-j\big|\to\infty\qquad(0\ne l\in\Z^3\text{ fixed}).
\end{equation}
Write $E_i(c)$ for the sum of the complex generalized eigenspaces
of $m_i$ with eigenvalues of real part $c$. Write $E_i^*(c)$
for the corresponding sum for $m_i^*$.

\begin{prop}\label{prop:edges}
Assume the hypotheses of Theorem~\ref{thm:criterion}(1) and
$\eps\Lambda\to\Theta\le a_e$. Consider waves $k,k'$ at speeds
$s_i,s_h$ of rates $\rho=s_i|k|^2$, $\rho'=s_h|k'|^2$ within
bounded distance of $\Lambda$. Require \eqref{direction} for both
sequences unless the linearization is spatially constant.
At $\Theta=a_e$ assume the inverses in \eqref{response} at
$(x,0,\Theta)$ exist for these speeds at every $x$.
Put $h_0=\liminf(\rho'-\rho)$. In each case below,
for the indicated subspaces $\U,\V$ one has
\begin{equation}\label{edge-bound}
 \nn{e^{t m_h}|_{\U}}\,\nn{e^{-t m_i^*}|_{\V}}
                        \le C e^{(h_0-\beta)t}\qquad(t\ge0).
\end{equation}
\begin{enumerate}
\item If $P$ fixes the entire $E_i$ wave at $k$ and annihilates
the entire $E_h$ wave at $k'$, take
$\U=E_h^\C$, $\V=E_i^\C$, the complexified spaces.
\item If $\beta>0$, there exist centers $\lambda=\Lambda+O(1)$
depending only on the family and the domination bounds. If
$\rho-c\le\lambda\le\rho'-c'$ along a subsequence for real parts
$c,c'$ at the respective speeds, one may use
\eqref{edge-bound} on that subsequence with
$\U=E_h(c')$, $\V=E_i^*(c)$, regardless of the choice of $P$.
\end{enumerate}
\end{prop}

In part~(2) we take $h_0=\liminf(\rho'-\rho)$ along the chosen
subsequence on which both inequalities for $\lambda$ hold.
On any further subsequence we take the lower limit there as well.
We prove Proposition~\ref{prop:edges} in Section~\ref{sec:necessary}.
For nonzero $\U,\V$ in \eqref{edge-bound}, let $c'$ be the largest
real part in $\spec(m_h|_{\U})$ and $c$ the smallest in
$\spec(m_i^*|_{\V})$. Comparing spectral radii gives
\begin{equation}\label{two-edges}
 \beta\le h_0-c'+c .
\end{equation}
At equality in \eqref{two-edges}, every eigenvalue at either extreme must be
semisimple. Indeed a Jordan block of size greater than one contributes
an additional unbounded polynomial factor to one norm, while the
other is bounded below by its spectral radius.

\subsection{Proof of the optimal rates}\label{sec:oneband}
To use Lemma~\ref{lem:repeat} we need a sufficient condition
on one band. Assume \eqref{branch} and take balanced cuts with
$\eps\to0$, $\Lambda\to\infty$ and $\eps\Lambda\le a_0<a_e$.
Fix the balance bound, $a_0$, $K,d$ and $0<\beta<2d$.
For one sufficiently large fixed $L$, suppose that eventually
there is a center $|\lambda-\Lambda|\le K$ giving the splitting
and bounds \eqref{split}--\eqref{transverse} of
Definition~\ref{def:test} with $C_L$ replaced by a real
reference matrix
\begin{equation}\label{ref-matrix}
 C^0=-\A|_{I_b}+\mathsf B|_{I_b},\quad \mathsf B=I_b\mathsf B I_b,\quad \nn{\mathsf B}\le K ,
\end{equation}
with $\nn{C^0-C_L}$ sufficiently small. The positive error
tolerance can be fixed before $L$. These hypotheses on one band
suffice for the conclusions of Theorem~\ref{thm:criterion}(2)
by the construction in Sections~\ref{sec:extension}--\ref{sec:dynamics}.

\begin{proof}[Proof of Theorem~\ref{thm:selection}]
\pt{1} We first give the lower bound. Suppose
$\mathcal D(\bm n)>2d>\beta>0$ in \eqref{opt}. Apply Lemma~\ref{lem:repeat}
with $\delta$ small enough that the new gap still exceeds $2d$.
We may take $\max_i s_i n'_i=h_*(\eps)+O(1)$, since the waiting
time is bounded. Center $\lambda$ at the midpoint of the new gap.
Both $|\Lambda-\lambda|$ and $\Lambda-\tau$ are bounded in terms
of the speeds and the means, independently of the band width.
In \eqref{ref-matrix} take $\mathsf B$ to be the band restriction of
$\diag_i m_i$, extended by zero. The real parts of the eigenvalues of
$C^0+\lambda I$ are at least $\mathcal D(\bm n')/2$ on the retained
band and at most $-\mathcal D(\bm n')/2$ on the omitted band.
The fixed slack over $d$ absorbs the polynomial factors in the
Jordan forms of $e^{\pm t m_i}$, giving \eqref{split} with a
uniform $K$. Since $\ran\mathsf R_+=\ran P_b$, the inverse $J_b$
in \eqref{transverse} is inclusion.
After fixing $L$, choose $B_0$ in Lemma~\ref{lem:repeat} large
enough to contain all the band energies at the corresponding speeds.
The relative offsets are bounded independently of the waiting time.
By \eqref{sap}, increasing $b$ and then taking $\eps$ small gives
the required error, since $\eps\Lambda\to\Theta$.
This proves existence with the claimed accuracy in the cutoff.

For the converse consider a family with exponent $\beta>0$.
By Theorem~\ref{thm:criterion}(1) the cuts are balanced.
Fix $L$ large enough to include all the last and next shells
in the band \eqref{band}, using \eqref{three}.

For $j\in\Sc$, $j>0$, write $j=4^r j_0$ with $4\nmid j_0$.
We explain the choice of a subsequence on which $j_0$ tends to
infinity for \emph{all} the energies in the band. For any integer
$M_0\ge1$ and $X$ large, consider
\[
 s_i4^r j_0\in[X/2,3X],\qquad 1\le j_0\le M_0 .
\]
There are at most $C M_0$ such numbers. Intervals of radius
$\eta_{M_0} X$ about them leave a point of $[X,2X]$ uncovered for
$\eta_{M_0}>0$ sufficiently small. By continuity we can take
$h_*(\eps)$ equal to this point. First take $X$ large enough that
$|\Lambda-h_*(\eps)|+L<\eta_{M_0}X$ there, then let $M_0$
increase. This gives the asserted subsequence.

For $j_0\to\infty$ with $j_0\not\equiv0,4,7\bmod8$, all integer
representations of $j_0$ as a sum of three squares, divided by
$\sqrt{j_0}$, become equidistributed on the unit sphere for normalized
area \cite[\S4, pp.~2474--2475]{RWY}. The hypothesis holds by
\eqref{three}. Choose representations tending in direction to a
fixed unit vector perpendicular to no nonzero lattice vector, using
successively smaller caps. Multiplication by $2^r$ gives waves
satisfying \eqref{direction} at energy $j$. For a spatially
constant linearization no subsequence or direction choice is needed.

For any last retained shell $n_i$ and first omitted shell
$e_h=e(n_h)$, Proposition~\ref{prop:edges}(1) and
\eqref{two-edges} give
\[
 \beta\le\liminf \big(s_h e_h-\beta_h-s_i n_i+\alpha_i\big).
\]
The minimum over finitely many pairs commutes with the lower
limit. This proves $\beta\le\mathcal D_{\rm w}$.
On any sequence one can instead bracket each cut $n_i$ by
the last energy at or below $n_i$ and the first above it from
the residues $1,2,3,5,6$ modulo eight. These energies are at
most three apart and admit the choices in \eqref{direction}
without removing powers of four.
Applying \eqref{two-edges} gives the upper bound
$\min_i\{3s_i-(\beta_i-\alpha_i)\}$ on any sequence.
This suffices in particular for one speed.

\pt{2} For the expanded list there is a positive gap. The number of
levels $s_i j-c$, $j\in\Sc$, in any interval of unit length is
bounded by a constant $N_0$ depending on the list, by integer
spacing on each copy. Some open subinterval of length at least
$1/(N_0+1)$ misses them all. At large positive levels its adjacent
cuts give at least this value in \eqref{opt}.

For the lower bound repeat the construction in part~(1) with the
expanded list. Equal speeds have identical increments, so the
order of their cuts is preserved. Positivity of the common gap
means that \eqref{corrected} with its midpoint selects exactly
these cuts. The right half-plane subspace of $C^0+\lambda I$ is
$\ran P_b$, so $J_b$ in \eqref{transverse} is inclusion even when
$\mathsf R_+$ is oblique. Only sums of a fixed finite set of matrix
projections occur, so the Jordan estimates are uniform as before.
The largest retained diffusion rate differs from the midpoint by a
bounded amount. This gives the desired graphs.

For the upper bound take the centers $\lambda=\Lambda+O(1)$ of
Proposition~\ref{prop:edges}(2). For each triple $(s_i,c,c)$ choose
the largest $j\in\Sc$ with $s_i j-c\le\lambda$ and its successor
$j'=e(j)$. By \eqref{three}, both $s_i j$ and $s_i j'$ lie within
bounded distance of $\Lambda$. Choose $L$ to include them and take
a subsequence as in part~(1). Apply \eqref{two-edges} to each pair
of corrected levels bracketing $\lambda$, allowing the lower and
upper levels to come from different triples. Their minimum distance
has lower limit at least $\beta$, so $\mathcal D_{\rm s}\ge\beta$.
This argument does not prescribe which parts of a diffusion
eigenspace $P$ retains.
\end{proof}

\subsection{Finite evaluation of the arithmetic supremum}
Lemma~\ref{lem:repeat} turns any successful pattern into a family
of cuts. We give a finite method to find the supremum without an
unbounded enumeration of patterns. For arbitrary real input data
we take the rational relation space of the reciprocal speeds as
given and use exact comparisons of real numbers.

\begin{prop}\label{prop:finite}
The number $\mathcal D_*$ in \eqref{opt} is the largest of the
values of finitely many linear programs with finitely decidable
congruence conditions. The same procedure applies if the minimum
in the pairwise expression
\begin{equation}\label{pairwise}
 \mathcal D(\bm n)=\min_{i,j}
 \{s_i(n_i+\delta_i)-s_j n_j-\beta_i+\alpha_j\},\qquad
 \delta_i=e(n_i)-n_i ,
\end{equation}
omits the pairs $i=j$, provided the list has at least two entries.
\end{prop}
\begin{proof}
We reduce the search to finitely many lattice cosets, test the
gaps in each coset and then optimize the rate differences.

\stp{1}{Lattice cosets}
Use $r,V,U,\omega$ as in Lemma~\ref{lem:repeat}. Testing $n_i=1$
for all $i$ in the chosen list of pairs gives a lower bound $b_0$. Since
$1\le\delta_i\le3$, a pattern attaining at least $b_0$ has
$|s_i n_i-s_j n_j|\le C$ for all $i,j$, with for example
$C=3\max_i s_i+2\max_i(|\alpha_i|+|\beta_i|)+|b_0|$.
Thus $\bm n$ lies within a bounded distance of $\R r$.
Choose independent integer rows spanning the relation space.
Each has bounded integral pairing with $\bm n$, leaving a finite
list of systems of integer linear equations. By integer row and
column reduction, discard insoluble systems and write the solutions
of each remaining system as
\begin{equation}\label{cosets}
 \bm n=\bm n^0+Uz,\qquad z\in\Z^{\dim V}.
\end{equation}
Fix also one of the finitely many vectors of gaps
$\delta_i\in\{1,2,3\}$.

\stp{2}{Testing the gaps}
For positive $n_i$ the gap tests are
\[
 n_i,n_i+\delta_i\in\Sc,\qquad
 n_i+t\notin\Sc \quad(t\in\Z,\ 0<t<\delta_i).
\]
By \eqref{cosets} the tested integers are affine forms $a+uz$
with integral coefficients and row vector $u$. For a positive
integer we read the bits from least to most significant. By
\eqref{three} the integer is missing precisely when the number of
initial zeros is even and the first $1$ and the next two bits
are all ones.

We read the binary digits of all coordinates of $z$ simultaneously,
starting at the low end.
For each form the initial carry is $a$. Given the carry $q$ and
a column $\eta\in\{0,1\}^{\dim V}$, the output bit and next carry are
\[
 \big((q+u\eta)\bmod 2,\ \lfloor(q+u\eta)/2\rfloor\big).
\]
After $k$ columns the emitted digits give the form modulo $2^k$
by induction, also for negative coefficients. The carries stay in
$[-B,B]$ for $B=|a|+\sum |u_j|+2$. Each form also records just
the parity of the initial zero count, its first significant digits
until the decision, or that the required answer has been obtained.
We discard transitions giving a wrong answer and search the resulting
finite directed graph from its initial state for a state with all
decisions correct.
An actual positive pattern gives such a finite path. An accepting
path gives a cylinder $z=z_0\bmod 2^k$ on which all tests have
been decided whenever the forms are positive.

\stp{3}{Density and optimization}
In an accepting cylinder the vectors of pairwise rate differences
are dense in those obtained from \eqref{cosets} with $z$ real.
For $y\in\R^{\dim V}$, Step~3 of Lemma~\ref{lem:repeat} gives
integer vectors $z$ in the cylinder arbitrarily close to $y+t\omega$ for
arbitrarily large $t$. All tested forms are then positive. Since
$U(t\omega)=tr$, the translation adds $t$ to every $s_i n_i$
and preserves all rate differences. For each accepted system and
gap vector we thus maximize a real variable bounded above by each
expression in \eqref{pairwise}, using real $z$. These objectives
are bounded above by
the diagonal terms or by averaging two reversed pairs. The largest
value equals the desired supremum. The density argument need not
produce an integer maximizer.
\end{proof}

When the reciprocals are rationally independent and there is
one entry per speed, the whole-speed formula simplifies to
\begin{equation}\label{independent}
 \mathcal D_{\rm w}=\min_i\{3s_i-(\beta_i-\alpha_i)\}.
\end{equation}
Indeed the individual lengths give the upper bound. Take all gaps
equal to three, feasible by $n_i=110$. Here $V$ is the full space,
so the midpoints of the corrected intervals can be aligned in the
real optimization. Hence in this case the upper bound for whole-speed cuts also
holds on arbitrary sequences. For dependent speeds the positions
can matter even for simple components, as the pooled spectrum
for $b=2$ in Section~\ref{sec:pooled} shows.

\section{Graphs on prescribed balls and quantitative estimates}\label{sec:fixed}
For a graph on a prescribed ball, we must allow for variation of
the spatial means along an orbit. We impose a sufficient condition
on a larger closed ball. Both endpoints of the separating interval
are evaluated at the same field $v$, but its center can move with $v$.

\subsection{A common gap on the branch}
For $\nn v\le R_+$ and $0\le\theta\le a_0<a$, let
$\alpha_i(v,\theta),\beta_i(v,\theta)$ now denote the smallest and
largest eigenvalues of
\[
 \sym\av{M_i(x,v(x),\theta)} .
\]
For whole-speed cuts $\bm n=(n_i)$ define the uniform margin
\begin{equation}\label{margin}
 \begin{split}
 \Delta(\bm n,\theta)=\inf_{\nn v\le R_+}\big[
 &\min_i\{s_i e(n_i)-\beta_i(v,\theta)\}\\
 &-\max_i\{s_i n_i-\alpha_i(v,\theta)\}\big].
 \end{split}
\end{equation}
The eigenvalues $\alpha_i(v,\theta),\beta_i(v,\theta)$ are uniformly
Lipschitz in $\theta$ by the resolvent formula on the compact pointwise
domain and the Rayleigh quotient. The same bound holds for each
extremum in \eqref{margin}, so $\Delta$ is uniformly Lipschitz too.
For unit $u\in E_i$, $w\in E_j$ at the same field $v$, set
$M_i=M_i(x,v(x),\theta)$ and likewise for $M_j$.
Then $\beta_i(v,\theta)-\alpha_j(v,\theta)$ is the maximum over
$u,w$ of the spatial mean of
$u^{\mathsf T} M_i u-w^{\mathsf T} M_j w$.
A pointwise upper bound uniform in $x,v,u,w$ therefore suffices.
For one speed we subtract the supremum of the widths of the
symmetric means over the ball from the diffusion gap.

\begin{main}\label{thm:fixed}
Assume \eqref{branch} with $0<a_0<a$. Fix $0<R<R_+$, a margin
$\gamma>0$, a relative exponent $0<\beta<\gamma$ and $0<\mu\le1/2$.
There are $L,b_0,\Lambda_0$ with the following property. Take
whole-speed cuts and $\eps>0$ with
\begin{equation}\label{margin-hyp}
 \Lambda\ge\Lambda_0,\qquad \theta=\eps\Lambda\le a_0,\qquad
 \Delta(\bm n,\theta)\ge\gamma .
\end{equation}
At each speed assume distinct wave vectors in the set
$\{k:\big|s_i|k|^2-\Lambda\big|\le L\}$ have distance greater
than $b_0$.
Then \eqref{pde} has a locally invariant $C^1$ graph
\eqref{graph} through zero on $P B_R$ satisfying
\eqref{domination}, \eqref{absolute} and
\begin{equation}\label{slopes}
 \nn{\D U}\le C,\qquad \nn{\D q}\le\mu,\qquad
 \nn q\le \cs/\Lambda .
\end{equation}
Here and in the estimates below, $C$ is independent of
$\gamma,\beta,\mu,\Lambda,\eps$. The thresholds and $\cs$ may
also depend on $\gamma,\beta,\mu$.
For fixed cuts the choice can be made jointly $C^1$ in $(p,\eps)$
on intervals of positive $\eps$ satisfying \eqref{margin-hyp}, with
one-sided derivatives at included endpoints.
\end{main}

The constants $C$ may depend on the equations, the branch,
$a_0,R,R_+$ and the norms. Condition \eqref{margin-hyp} bounds
$\Lambda-\tau$ independently of the margin. In fact every retained
endpoint is at most every omitted endpoint plus a fixed bound on
the reaction corrections. The same observation bounds all
$|s_i n_i-\Lambda|$.

Fix $\Theta\in[0,a_0)$ and suppose one positive pattern satisfies
$\Delta(\bm n,\Theta)>\beta>0$. Choose
$\beta<\gamma<\Delta(\bm n,\Theta)$ and fix the parameters of
Theorem~\ref{thm:fixed}. As in Theorem~\ref{thm:selection},
Lemma~\ref{lem:repeat} gives $\Lambda=h_*(\eps)+O(1)$ for all
sufficiently small $\eps$. The common translation cancels in
\eqref{margin}. With the errors in \eqref{translate} small enough,
\eqref{margin-hyp} follows from $\eps\Lambda\to\Theta$ and uniform
Lipschitz continuity. For
one speed $s_1=1$ and $D=dI$, starting from $n_1=110$ recovers
the sufficient width bound of three in \cite[Theorem A]{LuScalar}.
In this case the congruences alone give an arithmetic progression.

The symmetric part can be computed in any fixed inner product
on each $E_i$. One can also split a repeated speed when the same
subspaces work along the branch.

\begin{cor}\label{cor:fixed}
Let $E_i=\bigoplus_j E_{ij}$ be fixed real direct sums preserved
summand by summand by
$\av{M_i(x,v(x),\theta)}$ for $\nn v\le R_+$, $0\le\theta\le a_0$.
Choose an inner product on each summand. In \eqref{margin} use one
entry per summand with speed $s_i$, its own cut and the symmetric
extrema of the restriction in that inner product. Take the original
$H^4$-orthogonal projection onto the sum of the retained spaces
at each wave. Then Theorem~\ref{thm:fixed} holds with this margin
and projection. Constants can depend on the fixed decompositions
and inner products.
\end{cor}

\begin{proof}
We give the changes to the proof in
Sections~\ref{sec:extension}--\ref{sec:dynamics}. When compressing
multiplication we keep the band at each distinct speed intact.
Only for the band evolution estimate \eqref{reference} do we use
the direct sum inner product with mutually orthogonal summands. The two
invariant projections there are now along the given direct sums,
onto the retained and omitted summands. The Rayleigh quotient
argument for \eqref{moving} applies to each summand. Returning to
the physical norm costs a fixed factor.

Since
$\ran\mathsf R_+=\ran P_b$, the inverse $J_b$ in \eqref{transverse}
is inclusion. In particular the generator at $\chi=0$ preserves
$\ran P_b$ even though it need not commute with $P_b$.
Section~\ref{sec:construction} uses this invariance and the bounds
\eqref{reference} and \eqref{transverse} for the two subspaces.
Since $J_b$ is inclusion, $\Psi=I-JP=Q$ in
Section~\ref{sec:mixed}. This allows $\mathsf R_-\ne Q_b$.
All cutoff, slope and tracking estimates use the original norms.
\end{proof}

For instance, if the means are the constant matrices in
Figure~\ref{fig:flags}, use their real eigenlines in
Corollary~\ref{cor:fixed}. The optimizing pattern $(443,446,222)$
has margin two, whereas the illustrated pattern $(6,11,4)$ has
margin one. The unsplit test cannot give a positive
margin even after changing inner products, since every symmetric
width is at least the spread of the real parts.

\subsection{Attraction and the singular limit}
The following estimates apply to the graphs in both
Theorems~\ref{thm:criterion}(2) and~\ref{thm:fixed}. For
Theorem~\ref{thm:criterion}(2) the radius is chosen in the construction
and constants may depend on the test bounds and the requested exponent.
The slopes are uniformly bounded, but $q$ can have a linear term
of order one on the band.

Write $\Gamma_0(v)=(h(x,v),v)$ and denote by $S_0(t)$ the flow of
\begin{equation}\label{critical-flow}
 v_t^0=-\A v^0+g(x,h(x,v^0),v^0).
\end{equation}
Let $S_P(t)$ be the local flow of \eqref{reduced}. For maps of the
initial data write $|F|_{1,j}$ for the supremum over the stated
domain of $\no Fj+\nn{\D F}_{H^4\to H^j}$, with the restricted
input norm on a projected ball.

\begin{thm}\label{thm:quant}
In both constructions the graphs extend to a slightly larger ball.
A solution meeting the graph lies on it throughout the preceding
connected interval in the chart.
\begin{enumerate}
\item For an orbit set
$E(t)=\nn{(u(t),v(t))-\Gamma(Pv(t))}$. Fix $0<r<R$. If
$\nn{Pv(t)}\le r$ for $0\le t\le T$ and $E(0)<e_r$ for a
sufficiently small fixed $e_r>0$, there is a solution $p_*(t)$
of \eqref{reduced} in the chart with
\begin{equation}\label{tracking}
 E(t)+\nn{(u(t),v(t))-\Gamma(p_*(t))}
 \le C_r e^{-(\Lambda-C)t}E(0)\quad(0\le t\le T).
\end{equation}
The same orbit works on the entire interval, including for
$T=\infty$. The initial projection can change.
\item With $\delta_\Lambda=\eps+\Lambda^{-1}$ one has
\begin{equation}\label{graph-limit}
 |U-h(p+q)|_{1,2}\le C\eps\quad(P B_R),\qquad
 |\Gamma P-\Gamma_0|_{1,2}\le C\delta_\Lambda\quad(B_R).
\end{equation}
\item Fix $0<r<r'<R$ and $T<\infty$. Consider initial data
$v_0\in B_r$ for which $\nn{S_0(t)v_0}\le r'$ on $[0,T]$.
For sufficiently large $\Lambda$ the trajectory $S_P(t)P v_0$
exists in the chart up to $T$. For $0\le t\le T$, writing
$F_t=\Gamma S_P(t)P-\Gamma_0 S_0(t)$, one has
\begin{align}
 |F_t|_{1,4-\sigma}&\le C\delta_\Lambda^{\sigma/2}
                           \qquad(0\le\sigma\le2),\label{flow-weak}\\
 |S_P(t)P-P S_0(t)|_{1,4}&\le C\delta_\Lambda,\label{projected}\\
 |F_t|_{1,4}&\le C\left(\delta_\Lambda+e^{-\tau t}
                             +\frac{\eps}{\eps+t}\right).\label{layer}
\end{align}
The bounds apply on this set with derivatives from the ambient
$H^4$ space. The constants may also depend on $r,r',T$.
\end{enumerate}
\end{thm}

For Theorem~\ref{thm:fixed} both $e_r$ and $C_r$ in \eqref{tracking}
are independent of $\gamma,\beta,\mu$.
Figure~\ref{fig:tracking} shows why we estimate two errors.
The vertical error $E(t)$ uses the current projection $p(t)=Pv(t)$,
which need not solve \eqref{reduced}. The other error,
$E_*(t)=\nn{(u(t),v(t))-\Gamma(p_*(t))}$, uses one solution of
\eqref{reduced} throughout the interval. For finite $T$ we match
$p_*(T)=p(T)$, allowing $p_*(0)$ to differ from $p(0)$.
For $T=\infty$ we take a subsequential limit of the initial coordinates
as the terminal time tends to infinity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth,font=\small,ink]
 \node at (39,61) {\textbf{Initial adjustment} \quad $t=0$};
 \node at (117.5,61) {\textbf{Terminal projection} \quad $t=T$};
 \draw[ink!35] (80,-1)--(80,64);
 \foreach \x in {0,84}{
  \begin{scope}[xshift=\x mm]
   \draw[->] (3,5)--(3,52);
   \node[anchor=west,inner sep=0pt] at (1,55) {$(u,Qv)$};
  \end{scope}
 }
 \draw[->] (3,5)--(76,5) node[right,inner sep=1pt] {$p$};
 \draw[->] (87,5)--(146,5) node[right,inner sep=1pt] {$p$};
 \draw[ink,line width=1.2pt]
    (5,14).. controls (14,13) and (20,13) ..(26,14)
     .. controls (31,14.83) and (35,16) ..(40,17.5)
     .. controls (47,19.6) and (51,22.36) ..(58,23)
     .. controls (66,23.73) and (70,23.6) ..(74,23);
 \draw[ink,line width=1.2pt]
    (89,14).. controls (98,13) and (104,13) ..(110,14)
    .. controls (115,14.83) and (119,16) ..(124,17.5)
    .. controls (131,19.6) and (135,22.36) ..(142,23)
    .. controls (143,23.09) and (144,23.16) ..(145,23.2);
 \draw[ink!65,densely dotted,line width=.7pt]
   (26,5)--(26,14) (58,5)--(58,23) (124,5)--(124,17.5);
 \node[below] at (26,5) {$p_*(0)$};
 \node[below] at (58,5) {$p(0)$};
 \node[below] at (124,5) {$p_*(T)=p(T)$};
 \draw[bluegreen,line width=1.1pt] (26,14)--(58,45)
    node[sloped,above,midway] {$E_*(0)$};
 \draw[rust,dash pattern=on 4pt off 2pt,line width=1.15pt] (58,23)--(58,45)
    node[right,midway] {$E(0)$};
 \draw[rust,dash pattern=on 4pt off 2pt,line width=1.15pt] (124,17.5)--(124,38)
    node[above left,pos=.51] {$E(T)=E_*(T)$};
 \foreach \x/\y in {58/45,124/38}
   \fill[ink] (\x,\y) circle[radius=2.65pt];
 \node[above] at (58,45.5) {$Y(0)$};
 \node[above] at (124,38.5) {$Y(T)$};
 \foreach \x/\y in {26/14,124/17.5}
    \fill[bluegreen] (\x,\y+1.8)--(\x+1.8,\y)--(\x,\y-1.8)--(\x-1.8,\y)--cycle;
 \draw[rust,line width=1pt,fill=white] (56.8,21.8) rectangle (59.2,24.2);
 \node[above] at (17,16) {$\Gamma(p_*(0))$};
 \node[below,fill=white,inner sep=1pt] at (58,19.35) {$\Gamma(p(0))$};
 \node at (136,12) {$\Gamma(p_*(T))$};
\end{tikzpicture}
\caption{Schematic of \eqref{tracking} for finite $T$.
From $Y=(u,v)$ the dashed segment measures the vertical error
and the solid segment the error to one tracking orbit.}\label{fig:tracking}
\end{figure}

If $\eps\Lambda\to\Theta>0$, then $\delta_\Lambda=O(\eps)$.
Uniform $H^4$ convergence on $B_R$ fails at $t=0$. Indeed, for
$v_0\in\ran Q$ of norm $R/2$, the slow components of
$\Gamma(Pv_0)$ and $\Gamma_0(v_0)$ are $0$ and $v_0$, respectively.
Section~\ref{sec:sharpness} tests the loss of derivatives on
matched inputs in $P B_R$.

\subsection{The gap condition of Kuehn and Sulzbach}\label{sec:gap}
Condition \cite[(Y7), (3.1), p.~18]{KS} requires $L<1$,
where $L$ is a sum of three nonnegative terms. We bound the
second term from below for the slow operator $-\A$ on
$Y_j=H^{2+2j}$, $0\le j\le1$. In the notation of \cite{KS} set
$h'=-\zeta^{-1}(\eps\omega_A+\lambda_0)$. For a split commuting
with $-\A$ as in (Y1), (Y5) requires $N_F^\zeta<N_S^\zeta$ and
the bounds
\[
 \begin{aligned}
 \nn{e^{-t\A}y_F}_{Y_1}
 &\le C_B t^{\delta-1}e^{-(h'-N_F^\zeta)t}\nn{y_F}_{Y_\delta},\\
 \nn{e^{t\A}y_S}_{Y_1}
 &\le M_B e^{(h'-N_S^\zeta)t}\nn{y_S}_{Y_1}
 \end{aligned}
\]
on the omitted and retained parts respectively, $t>0$,
$0<\delta\le1$. Commutation preserves each eigenspace.
Testing at large times on eigenvectors bounds the retained
rates above by $h'-N_S^\zeta$ and the omitted rates below by
$h'-N_F^\zeta$. Thus no multiplicity can be split. Completeness
of the eigenspaces implies that every nontrivial such split is
a cut with last retained and first omitted rates satisfying
\[
 \rho_-\le h'-N_S^\zeta<h'-N_F^\zeta\le\rho_+ .
\]
By \eqref{three} the spectrum of the slowest speed alone gives
$\rho_+-\rho_-\le3\min_i s_i$.

Let $\rho=h'-(N_S^\zeta+N_F^\zeta)/2$. For a first omitted wave
$y$, multiply the forward bound of (Y5) by $e^{\rho t}$ and
integrate over positive times. For the second summand of $L$
we obtain
\begin{equation}\label{y7}
 \frac{2^\delta L_g C_B\Gamma(\delta)}
             {(N_S^\zeta-N_F^\zeta)^\delta}
 \ \ge\ \frac{L_g\nn y_{Y_1}}{(\rho_+-\rho)\nn y_{Y_\delta}}
 \ \ge\ \frac{L_g}{3\min_i s_i}.
\end{equation}
The last inequality uses monotonicity of the Sobolev weights.
Here $\Gamma(\delta)$ is the gamma function. The bound $L_g$ on
the full derivative in \cite[(N1), (2.2)]{KS} implies
$\nn{\D_v g\,y}_{Y_\delta}\le L_g\nn y_{Y_1}$.
In particular we can bound $L_g$ from below using constant variations.
If $L_g\ge3\min_i s_i$, then \eqref{y7} gives $L\ge1$,
so \cite[(Y7)]{KS} fails at every such cut. This comparison
concerns only the gap condition in this representation.
Pointwise invertibility of $f_u$ need not give the isomorphism
$X\to X_\gamma$ in \cite[(IFT)]{KS}. For example, on the heat
scale $X=H^2$, $X_1=H^4$, multiplication by $-I$ does not map
$X$ into $X_1$ for $\gamma=1$.

\section{A sharp obstruction between distinct speeds}\label{sec:obstruction}
A loss of normal domination need not preclude an invariant graph.
To obstruct the graph itself on a prescribed ball we use variation
of the reaction corrections across speeds. We give a family with two
simple slow speeds, for which the local conclusion of
Theorem~\ref{thm:selection} holds at every ratio below the fast rate.
The obstruction on the larger ball involves only transfers between
\emph{different} speeds.

\subsection{The relevant arithmetic distance}\label{sec:pooled}
By choice of time unit take $s_1=1$, $s_2=b>1$. Use whole-speed
cuts and write
\begin{equation}\label{edges}
 \begin{aligned}
 T_i&=s_i n_i,\qquad U_i=s_i e(n_i),\qquad
 h_b(\bm n)=\min(U_2-T_1,U_1-T_2),\\
 H_b&=\sup_{n_1,n_2\in\Sc,\ n_i\ge1}h_b(\bm n).
 \end{aligned}
\end{equation}
This supremum omits the two within-speed comparisons.
It is the cross term in Proposition~\ref{prop:finite} with zero
shifts. For the resonance argument we need a retained wave near
$\Lambda$ and an omitted wave close in rate at the other speed,
even when the two retained endpoints are far apart.

\begin{lem}\label{lem:pair}
One has $3/2<H_b\le 3(1+b)/2$. For all large $n_1,n_2$ there
are a retained wave at one speed of rate $T$ and an omitted wave
at the other of rate $T+h$ with
\begin{equation}\label{pair}
 \Lambda-C_b\le T\le\Lambda,\qquad -3/2\le h\le H_b .
\end{equation}
\end{lem}
\begin{proof}
Averaging the two cross differences gives
$h_b(\bm n)\le((U_1-T_1)+(U_2-T_2))/2\le3(1+b)/2$.
At speed one use a gap of three starting at $110+128k$, $k\ge0$,
by \eqref{three}. Some midpoint is not in $b\Z$. Otherwise both
$223/2$ and $128$ belong to $b\Z$, hence $1/2\in b\Z$ by coprimality,
which is impossible. Such midpoints occur arbitrarily far out by
the same argument applied to successive pairs. Bracketing one strictly
by the speed-$b$ spectrum gives $h_b>3/2$.

If $h_b\ge0$ we choose a pair realizing the minimum in \eqref{edges}.
Then $|T_1-T_2|\le3b$. If $T_1>U_2$, let $r$ be the largest
speed-$b$ rate at most $T_1=\Lambda$. It is omitted and
$T_1-r\le3b$. Among the speed-one rates at most $T_1$, choose
$T$ nearest to $r$. Since $T_1$ itself is represented and consecutive
energies differ by at most three, $|h|=|r-T|\le3/2$ and
$T\ge\Lambda-3b-3/2$. If $T_2>U_1$, we send at $T_2$ and
choose a nearest speed-one rate at or above $U_1$, again within
$3/2$ of $T_2$.
\end{proof}

If $b$ is irrational then $H_b=3(1+b)/2$ by alignment of midpoints
in Proposition~\ref{prop:finite}. The supremum is then unattained,
since exact alignment at maximal lengths would require
$2n_1+3=b(2n_2+3)$. For $b=2$, integrality gives
$H_2\le4$, and $(n_1,n_2)=(222,110)$ gives equality. Indeed the
two intervals are $[222,224]$ and $[220,226]$.
The largest gap in the union of the uncorrected spectra is only
two. Every positive even integer missing at speed one has the form
$n=4^h(8l+7)$ with $h\ge1$. Since $n/2\in\Sc$, speed two supplies
the rate $n$. The remaining missing integers are precisely $7\bmod8$.

The pooled spectrum for $b=2$ gives an example of nonattainment
even with the freedom in Theorem~\ref{thm:selection}(2). Take
$D=S=\diag(1,1,2)$, $A=0$, $f=v-u$ and
\[
 g=u-v+(v_2+v_3,v_3,v_1+v_2)^{\mathsf T}.
\]
For $0\le\Theta<1$ we have
$m_1=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$,
$m_2=0$ and $\mathcal D_{\rm w}=\mathcal D_{\rm s}=2$.
If $\beta=2$ were attained, the neighboring levels around
$\lambda=\Lambda+O(1)$ in Proposition~\ref{prop:edges}(2)
would eventually have to be two apart by
\eqref{two-edges} and integrality. Every such gap starts at
$6\bmod8$, a represented energy at speed one. Along a subsequence
use this speed on the left and a fixed speed on the right.
Equality in \eqref{two-edges} contradicts the Jordan block in $m_1$.

\subsection{A family with a prescribed limiting cutoff}
Fix $0<d<1$ and $0<\theta_*<1$. Put
\begin{equation}\label{target}
 W(\theta)=a_++\frac{\omega}{1-(1-d)\theta},\qquad
 W(\theta_*)=H_b,\qquad W(0)>3/2 .
\end{equation}
Choose $\omega>0$ small and set $a_+=H_b-\omega/(1-(1-d)\theta_*)>0$.
Let $A=0$, $S=\diag(1,b)$ and $D=dS$. Both fields have two
components. Write $v=(v_1,v_2)$ and take, for $i\ne j$,
\begin{equation}\label{system}
 \begin{aligned}
 \alpha(v)&=a_1(v_1)a_1(v_2),\qquad f_i=\alpha(v)(v_i-u_i),\\
 g_i&=m_+(v_j)(a_+v_i+\omega u_i)-\tfrac32 m_-(v_j)v_i
               +B_0 v_j^2\phi(x)(u_j-v_j).
 \end{aligned}
\end{equation}
Here $B_0>0$ and $\widehat\phi(k)=2^{-|k|_1}$ for every $k$,
where $|k|_1$ is the sum of the absolute coordinates.
The term with $\phi$ vanishes on the branch but couples the speeds
in both directions away from it.

The smooth functions $0\le m_\pm\le1$ have support in
$(.95,.99)$ and $(-.99,-.95)$, respectively. Let
$A_1>2+1/((1-d)\theta_*)$ and $1\le a_1\le A_1$, with $a_1=1$
near zero. On subintervals of $(.95,.99)$ and $(-.99,-.95)$,
respectively, require the paths
\[
 (m_+,a_1)\colon (1,1)\to(1,A_1)\to(0,A_1),\qquad
 (m_-,a_1)\colon (0,A_1)\to(1,A_1).
\]
Each arrow varies one coordinate. On the positive interval
$a_1$ increases first, then $m_+$ decreases. Such functions are obtained
by rescaling smooth increasing steps constant near their ends,
and returning to the values $m_\pm=0$, $a_1=1$ outside the intervals.

We use $R=1$ and $R_+=1.02$. In our normalization $c_4<1.28$
is possible. Indeed summing $(1+|k|^2)^{-4}$ on the cube
$|k|_\infty\le3$ gives less than $1.603$, and the tail is at most
$26\int_3^\infty t^{-6}\di t$, by counting $24j^2+2$ points on
$|k|_\infty=j$. Since $1.28\cdot1.02<.95\sqrt2$, at most one
of the two inputs is in the indicated supports at a spatial point.

The branch is $u=v$, with $F=-\alpha I$, $a=a_e=1$.
For the coordinate vectors $\bm e_i$ we have
$K_i\bm e_i=\alpha\bm e_i/(\alpha-(1-d)\theta)$.
Thus each $M_i$ in \eqref{response} is scalar and equals
\begin{equation}\label{family-mean}
 m_+(v_j)\left(a_++\frac{\omega\alpha}{\alpha-(1-d)\theta}\right)
               -\tfrac32 m_-(v_j).
\end{equation}
Since $\alpha\ge1$ and $W(\theta)>3/2$, the support restriction gives
$|\av{M_1-M_2}|\le W(\theta)$ for $0\le\theta<1$.
Both signs of this bound are attained at constant equilibria
\begin{equation}\label{axes}
 E_{j,s}:\quad u=v=s\,\bm e_j,\qquad |s|\le .99,
\end{equation}
using the start of the positive segment with $m_+=a_1=1$
and the two choices of $j$. It follows that
\begin{equation}\label{exact-margin}
 \Delta(\bm n,\theta)
   =\min\{U_1-T_1,\ U_2-T_2,\ h_b(\bm n)-W(\theta)\}.
\end{equation}
At either such $E_{j,s}$ the variation $\delta u=0$, $\delta v=\bm e_j$
gives $\delta g_i=-B_0s^2\phi(x)$. Since $\widehat\phi(0)=1$,
the zero Fourier coefficient gives $L_g\ge B_0s^2$.
For $B_0\ge4$ and $s>.95$ we have $B_0s^2>3$.
Thus by \eqref{y7} condition \cite[(Y7)]{KS} fails at every
cut in the representation of Section~\ref{sec:gap}. The following
obstruction holds for every $B_0>0$, however small.

\begin{main}\label{thm:sharp}
For \eqref{system} use whole-speed cuts with both $n_i\to\infty$
as $\eps\to0$.
\begin{enumerate}
\item For $0\le\Theta<\theta_*$ the supremum of uniform relative
exponents for locally invariant $C^1$ graphs with uniformly bounded
values and slopes on $P B_1$, $\eps\Lambda\to\Theta$, is
\begin{equation}\label{sharp-beta}
 \sup_{\bm n}\min\{U_1-T_1,\ U_2-T_2,\ h_b(\bm n)-W(\Theta)\}>0 .
\end{equation}
Each smaller positive exponent is possible for all small $\eps$.
For $\theta_*\le\Theta<1$ no such positive exponent is possible.
On a sufficiently small fixed neighborhood of zero some positive
exponent is possible for every $0\le\Theta<1$.
\item For all small $\eps$ there exist graphs of
Theorem~\ref{thm:fixed} on $P B_1$ with $\eps\Lambda\to\theta_*$
from below and $\nn{\D q}\to0$. Conversely, any family of
uniformly bounded, uniformly Lipschitz locally invariant graphs
on $P B_1$ satisfies, eventually,
\begin{equation}\label{sharp-bound}
                   \eps(\Lambda-C_{b,d})<\theta_* .
\end{equation}
No anchor at zero or attraction is required. The optimal leading
coefficient of rank in units of $\eps^{-3/2}$ for these families is
\begin{equation}\label{sharp-rank}
                \frac{4\pi}{3}(1+b^{-3/2})\,\theta_*^{3/2}.
\end{equation}
\end{enumerate}
\end{main}

Here the supremum in \eqref{sharp-beta} is over positive represented
$n_1,n_2$. In part~(2) the values and slopes stay uniformly bounded
while the positive exponents in the construction tend to zero.
For $b=2$ the pair $(222,110)$ maximizes the smaller
of the two cross differences. Figure~\ref{fig:collision} compares
the loss of the margin in \eqref{exact-margin} with a resonance
at positive $\eps$ for these cuts. Take $d=\theta_*=1/2$, $a_+=2$,
$\omega=3/2$ and $m_+(s)=a_1(s)=1$. At $E_{j,s}$ only the
other speed receives the correction $W(\theta)$. At $\theta=0$
the two fields give disjoint open intervals of admissible centers,
each of length $1/2$. Formula~\eqref{exact-margin} gives the
margin $1/2$ over the whole ball. At $\theta=\theta_*$ the
endpoints at $E_{1,s}$ meet at $222$. This contact alone does
not exclude a graph. At resonance we shall also test whether the
sending wave forces the resonant receiving mode.

\subsection{Equilibria and linear graphs}
The obstruction needs a linear subspace, although a Lipschitz graph
need not be differentiable at a specified equilibrium. We justify both
the presence of the equilibria and the passage to a linear graph.
Write $\pi(u,v)=Pv$.

\begin{lem}\label{lem:forced}
For \eqref{system}, given bounds on graph values and Lipschitz
constants on $P B_1$, all locally invariant graphs with these bounds
contain every $E_{j,s}$ in \eqref{axes} when $\min n_i$ is sufficiently
large and $\eps$ sufficiently small, independently of each other.
\end{lem}
\begin{proof}
At the graph point over $p=s\bm e_j$ put
$B'=\nn{u-p}+\nn q$. By \eqref{reduced} and boundedness of the
fields, $\nn{p_t}\le C B'$ at time zero. The Lipschitz estimate
on the graph gives $\nn{u_t}+\nn{q_t}\le C B'$ there.
Indeed the right difference quotients obey this bound in the limit
superior in $H^4$ and converge in $H^2$ by the equations. Weak
compactness yields the asserted $H^4$ bound. Thus the slow row gives
$\nn q\le C B'/\min_i U_i$. For $w=u-p$ the fast row gives
\[
 (\alpha(v)-\eps D\Delta)w=\alpha(v)q-\eps u_t .
\]
The inverse estimate in $H^4$ is uniform. First $w\in H^6$ by
this identity at fixed $\eps$. Pair derivatives of order $k\le4$
with the same derivatives of $w$ in $L^2$. The undifferentiated
coefficient is at least one. The commutator at $k\ge1$ is bounded
by $C\no w{k-1}$ in $L^2$ by the product rule, using the bounded
$H^4$ norm of $\alpha(v)$ and $H^2\subset L^\infty$, $H^1\subset L^4$.
Induction gives $\nn w\le C(\nn q+\eps B')$. Thus
$B'\le C((\min_i U_i)^{-1}+\eps)B'$, so $B'=0$ once both cutoffs
are large and $\eps$ is small.
\end{proof}

At $E_{j,s}$ write $r=\alpha(s\bm e_j)/\eps$, $m=m_+(s)$ and
$A_s=m a_+-3m_-(s)/2$. We use $x',y'$ for the two variations
of $u_j,v_j$ at the sending speed. At diffusion rate $t'$ their
matrix is
\begin{equation}\label{sender}
 \begin{pmatrix}-d t'-r&r\\0&-t'\end{pmatrix}.
\end{equation}
At wave $l$ the variations of $u_i,v_i$ at the receiving speed
$s_i$, $i\ne j$, have matrix and forcing
\begin{equation}\label{receiver}
 C(t'')=\begin{pmatrix}-d t''-r&r\\m\omega&-t''+A_s\end{pmatrix},
 \qquad
 \binom{0}{B_0s^2\widehat{\phi(x'-y')}(l)},\qquad t''=s_i|l|^2 .
\end{equation}
These formulas follow because $u=v$ at the equilibrium and
$m_\pm$ vanish near zero. All eigenvalues of these two matrices
are real, since the off-diagonal product in $C(t'')$ is nonnegative.

To test \eqref{receiver} we need an invariant subspace of the
linearized equation.

\begin{lem}\label{lem:tangent}
A locally invariant Lipschitz graph germ through $E_{j,s}$ over
$\pi$ implies a linear graph over $\pi$ invariant for the linearized
generator $\mathcal L_s$, with no larger slope.
\end{lem}
\begin{proof}
We adapt the argument of \cite[Lemma 4.1]{LuScalar} to the two
different diffusion spectra. We translate to the equilibrium and
denote the Lipschitz bound of the vertical map by $K_0$.

\stp{1}{Linear images with bounded slopes}
By the scalar Rademacher theorem all real Fourier coordinates of
the parametrization are simultaneously differentiable on a set
of full measure in the finite-dimensional base. At each such point
the coordinate derivatives give a bounded linear lift $J$ with
$\pi J=I$ and vertical part of norm at most $K_0$, by summing
the squares of finitely many weighted coordinates first. Directional
difference quotients converge weakly to this lift by boundedness
and density.

Fix a positive time $t$. On a sufficiently small neighborhood of
the equilibrium the semiflow to $t$ is $C^1$ and graph points remain
on the graph, by continuous dependence and local invariance.
Section~\ref{sec:heat} gives the local $C^1$ semiflow for fixed $\eps$.
Apply the graph Lipschitz inequality to two evolved points and
pass to directional difference quotients at a differentiability
point. The derivative of the flow acts on the weak limit, the
projected differences converge strongly in the finite-dimensional
base, and the norm of the
vertical part is weakly lower semicontinuous. Thus the image of
the lift has the same slope bound relative to its projection.

Choose such points tending to the equilibrium and pass to a
subsequence with lifts converging weakly on a basis to $J_0$.
For each fixed $t$, the flow derivatives converge in operator norm
to $e^{t\mathcal L_s}$. Hence $e^{t\mathcal L_s}J_0$ satisfies
the same inequality for every $t\ge0$. The linear flow is injective
by successive solution of \eqref{sender} and \eqref{receiver}.
Consequently the square matrix $\pi e^{t\mathcal L_s}J_0$ is invertible.

\stp{2}{An invariant limit}
Set $J_t=e^{t\mathcal L_s}J_0(\pi e^{t\mathcal L_s}J_0)^{-1}$.
Each fixed Fourier row before inversion is a sum of polynomials
in $t$ times real exponentials, with uniformly bounded polynomial
degree, absolutely summable coefficients and finitely many
distinct exponents above each lower bound. To see this, the triangular
matrix \eqref{sender} has diagonal rates from two arithmetic
progressions. Its off-diagonal entry in the exponential is $r$
times a divided difference of exponentials, with $t$ times the
exponential at equality. At a given wave the denominator is, up
to sign, $r-(1-d)t'$. Its nonzero values are bounded away from zero
at fixed parameters since $1-d>0$.
The Fourier coefficients of the input and of $\phi$ are absolutely
summable. For a fixed receiving wave the convolution in time involves
only the two further eigenvalues of \eqref{receiver}, with a possible
linear polynomial if they coincide. Nonzero differences between
either eigenvalue and the sending exponents are again bounded away
from zero. Integration preserves the asserted form.

The form is preserved under finite sums and products. After grouping
equal exponents, each nonzero expression has a leading exponential
times a nonzero polynomial, with exponentially smaller remainder up
to a polynomial factor. By Cramer's rule each bounded coordinate of
$J_t$ therefore has a limit. Uniform boundedness gives weak convergence
on the base to a lift $J_\infty$ with the same slope bound.
For $h>0$ pass to the limit in
\[
 J_{t+h}\,\pi e^{h\mathcal L_s}J_t=e^{h\mathcal L_s}J_t
\]
using strong convergence after $\pi$. Thus $\ran J_\infty$ is
invariant under $e^{h\mathcal L_s}$. The continuous semigroup on
this finite-dimensional subspace is a matrix exponential, so
$\ran J_\infty$ lies in the domain of $\mathcal L_s$ and is
invariant under $\mathcal L_s$.
\end{proof}

\subsection{Resonance and the rank bound}
At resonance we use a left null vector of the shifted matrix
in \eqref{receiver} to detect the forcing.

Consider first the parameters of Figure~\ref{fig:collision} at
$E_{1,s}$ with $m_+(s)=a_1(s)=1$. We take the sending wave
$k=(14,5,1)$ and the receiving wave $l=(10,3,2)$.
At $\eps=1/436$ the shifted receiving matrix is
$C(226)+222 I=\left(\begin{smallmatrix}-327&436\\3/2&-2\end{smallmatrix}\right)$
with left null row $z=(1,218)$. Start with just the sending
eigenmode at $k$, with $\widehat{y'}(k,0)=1$ and zero receiving
data. Write $Y_l(t)$ for the column of receiving variations at $l$.
By \eqref{sender} the initial lag is
$\widehat{x'-y'}(k,0)=111/325$.
Multiplying \eqref{receiver} on the left by $z$ gives
\[
 \frac{\di}{\di t}\big(e^{222t} zY_l(t)\big)
    =218\,B_0s^2\,\frac{111}{325}\,2^{-7}.
\]
Since $z$ annihilates $C(226)+222 I$, the nonzero right side
shows that the forcing at $l$ in \eqref{receiver} lies outside
the range of this shifted matrix.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8.63mm,y=1mm,font=\small,ink,>=Stealth]
 \node[anchor=west] at (-3.3,66.5) {\textbf{Limiting intervals}};
 \node[anchor=east] at (13.82,66.5)
   {$W(0)=7/2\qquad W(\theta_*)=4\qquad\theta_*=1/2$};
 \node[anchor=east] at (-1.65,58.5) {field};
 \node[anchor=east] at (-.51,58.5) {$s_i$};
 \node at (12.12,58.5) {strict choices of $\lambda$};
 \draw[->] (-.32,55.5)--(10.45,55.5);
 \foreach \x in {216,...,226}{
   \draw (\x-216,55.5)--++(0,1.1);
   \node[above,inner sep=1pt] at (\x-216,56.6) {$\x$};
   \draw[ink!26,line width=.48pt] (\x-216,0)--(\x-216,55.5);
 }
 \newcommand{\MarginPair}[9]{%
   \pgfmathsetmacro{\ybase}{64-18*#1}
   \node[anchor=east] at (-1.65,\ybase+3) {$E_{#2,s}$};
   \node[anchor=east] at (-1.65,\ybase-3) {$\theta=#3$};
   \node[anchor=east] at (-.51,\ybase+3) {$1$};
   \node[anchor=east] at (-.51,\ybase-3) {$2$};
   \ifnum#1<3
      \fill[violet!22] (#8-216,\ybase-5.6) rectangle (#9-216,\ybase+5.6);
      \node[violet] at (12.12,\ybase) {$(#8,#9)$};
   \else
      \draw[violet,densely dotted,line width=1.5pt] (#8-216,\ybase-2)--(#8-216,\ybase+2);
      \node[violet] at (12.12,\ybase) {$\varnothing$};
   \fi
   \draw[bluegreen,line width=1.65pt] (#4-216,\ybase+3)--(#5-216,\ybase+3);
   \draw[rust,line width=1.35pt,dash pattern=on 3.6pt off 2pt] (#6-216,\ybase-3)--(#7-216,\ybase-3);
   \foreach \a in {#4,#5}{\draw[bluegreen,line width=1pt] (\a-216,\ybase+1.35)--++(0,3.3);}
   \foreach \a in {#6,#7}{\draw[rust,line width=1pt] (\a-216,\ybase-4.65)--++(0,3.3);}
 }
 \draw[ink!35,line width=.55pt] (-3.21,37)--(13.6,37) (-3.21,19)--(13.6,19);
 \MarginPair{1}{1}{0}{222}{224}{216.5}{222.5}{222}{222.5}
 \MarginPair{2}{2}{0}{218.5}{220.5}{220}{226}{220}{220.5}
 \MarginPair{3}{1}{1/2}{222}{224}{216}{222}{222}{222}
\end{tikzpicture}
\par
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,ink,>=Stealth]
 \draw[ink!50] (0,43)--(148,43);
 \node[anchor=west] at (0,38.5) {\textbf{Finite transfer} \quad $E_{1,s}$};
 \node[anchor=east] at (148,38.5)
   {$\eps=1/436\qquad \eps\Lambda=222/436=111/218$};
 \node[bluegreen] at (16,31) {$k=(14,5,1)$};
 \node[bluegreen] at (16,25.5) {$|k|^2=222$};
 \node[rust] at (85,31) {$l=(10,3,2)$};
 \node[rust] at (85,25.5) {$2|l|^2=226$};
 \draw[bluegreen,line width=.95pt] (1,7.7) rectangle (31,21.6);
 \node[bluegreen] at (16,17.5) {$\widehat{x'-y'}(k,t)$};
 \node[bluegreen] at (16,11.25) {$(111/325)\,e^{-222t}$};
 \draw[violet,line width=1.1pt,->] (31.6,14.65)--(73.6,14.65);
 \node[violet] at (52.5,18.8) {$B_0s^2\widehat\phi(l-k)$};
 \node[violet] at (52.5,10.6) {$\widehat\phi(l-k)=2^{-7}$};
 \draw[rust,line width=.95pt,rounded corners=4pt] (74,7.7) rectangle (96,21.6);
 \node[rust] at (85,14.65) {$Y_l(t)$};
 \draw[ink,line width=1.05pt,->] (96.5,14.65)--(112,14.65);
 \node at (104,18.5) {$z$};
 \node at (129.5,18.7) {$zY_l(t)$};
 \node at (129.5,10.9) {$\dfrac{12099}{20800}\, B_0s^2\,t e^{-222t}$};
 \node[anchor=east] at (148,28.3) {$z=(1,218)$};
 \node at (74,1.4) {$\det(C(226)+222 I)=(\eps^{-1}-436)/2
    \qquad 4\ \text{at }\eps=1/444\qquad 0\ \text{at }\eps=1/436$};
\end{tikzpicture}
\caption{Corrected rates and detected transfer for $b=2$,
$(n_1,n_2)=(222,110)$, $d=\theta_*=1/2$, $a_+=2$, $\omega=3/2$.
Only the shaded interiors admit a center.
The law for the scalar $zY_l(t)$ uses a single sending eigenmode
with $\widehat{y'}(k,0)=1$ and zero receiving data.}\label{fig:collision}
\end{figure}

In Lemma~\ref{lem:res} we choose the equilibrium using the rates
in Lemma~\ref{lem:pair}. The waves can be much farther apart than
in Figure~\ref{fig:collision}. Any nonzero transfer will suffice.
If a graph germ existed, the linear graph of Lemma~\ref{lem:tangent}
would contain a generalized eigenvector $w$ such that
$w'=(\mathcal L_s+T I)w$ satisfies $\pi w'=0$.
The left null row at the omitted wave will give $w'\ne0$.

\begin{lem}\label{lem:res}
Let $T,T+h$ be as in \eqref{pair}, with sender $j$ and receiver $i$.
For $T$ sufficiently large, suppose
\begin{equation}\label{res-range}
 \eps\big((1-d)T-dH_b\big)\ge(1-d)\theta_*,
 \qquad \eps\Lambda\le1/(1-d).
\end{equation}
At some $E_{j,s}$ there is no locally invariant Lipschitz graph germ
over these cuts.
\end{lem}
\begin{proof}
We seek $r>T$. Then $d(T+h)+r-T>0$, so $-T$ is an eigenvalue
of $C(T+h)$ precisely when
\begin{equation}\label{res}
 h=A_s+\frac{m\omega}{1-\eps((1-d)T-dh)/\alpha(s\bm e_j)} .
\end{equation}
We can solve \eqref{res} with $s\ne0$ and $r\ge(1+c)T$ for some
fixed $c>0$. If $h\ge0$ start on the positive plateau at
\[
 \alpha_0=\frac{\eps((1-d)T-dh)}{(1-d)\theta_*}
               \in[1,A_1].
\]
There $\alpha_0/\eps=T/\theta_*-O(1)$ and the right side
of \eqref{res} equals $H_b$. As we increase $\alpha$ to $A_1$
and then decrease $m$ to zero, the denominator stays positive
and the right side reaches zero. Since $0\le h\le H_b$, continuity
gives a solution. If $h<0$ we use the negative
segment, with $m=0$, $m_-=-2h/3$ and $\alpha=A_1$.
Then $r\ge A_1(1-d)T$.

As a polynomial in $z$, the determinant
\[
 \det(C(z)+T I)=(dz+r-T)(z-T-A_s)-r m\omega
\]
has roots $T+h$ and $(T-r)/d+A_s-h$. The latter is strictly
negative for large $T$. Thus there is no retained receiving wave
at the eigenvalue $-T$. The eigenvalue at $T+h$ is simple,
since the first diagonal entry is strictly below $-T$ and the
off-diagonal product is nonnegative.

Suppose a graph germ exists. Take the invariant linear graph of
Lemma~\ref{lem:tangent} and complexify it. Projection onto the
sending $v_j$ shell at $T$ is onto and intertwines its generator
with $-T I$. It therefore maps the generalized $-T$ space onto
that shell. Choose $w$ there projecting to a single wave
$e^{ik\cdot x}$. By \eqref{sender}, $y'=e^{ik\cdot x}$ has no
other modes. Since $r>T$ the whole sending part is an eigenvector
and
\[
 x'-y'=\frac{(1-d)T}{r-(1-d)T}\,e^{ik\cdot x}.
\]
Consequently $w'=(\mathcal L_s+T I)w$ has zero sending part.
Since $w'$ is generalized at $-T$, its receiving part can be
supported only at rate $T+h$. For a wave $l$ there let $z=(z_1,z_2)$
be a nonzero left null vector of $C(T+h)+T I$. The first row is
nonzero, so $z_2\ne0$. Pairing with the forcing in \eqref{receiver}
gives
\[
 z\,\widehat{w'_{\rm rec}}(l)=
 z_2 B_0s^2\,\frac{(1-d)T}{r-(1-d)T}\,\widehat\phi(l-k)\ne0 .
\]
This scalar shows that $w'\ne0$. Yet $w'$ belongs to the invariant
linear graph and $\pi w'=0$, since every receiving wave at $T+h$
is omitted. This contradicts injectivity of $\pi$ on the graph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
\pt{1} If $0\le\Theta<\theta_*$, \eqref{target} and the definition of
$H_b$ give a positive value in \eqref{exact-margin} for some
pattern. Every positive exponent strictly below \eqref{sharp-beta}
is obtained by Theorem~\ref{thm:fixed} and Lemma~\ref{lem:repeat}.
For the local assertion fix smaller radii $0<R<R_+$ with
$c_4R_+<.95$. Both $m_\pm$ vanish throughout this ball, hence
both means in \eqref{family-mean} vanish. A threshold above $b$,
the larger of the two first positive rates, and outside the pooled
spectrum gives a positive margin. For $0\le\Theta<1$ choose $\Theta<a_0<1$
and apply Theorem~\ref{thm:fixed} and Lemma~\ref{lem:repeat}.
The radii are common to all these targets.

For the upper bound take a family in the statement with
$0\le\Theta<1$ and exponent $\beta>0$. By Lemma~\ref{lem:forced}
the graphs contain all the equilibria \eqref{axes}. By
Theorem~\ref{thm:criterion}(1) at zero the cuts are balanced.
There the slow equations of the linearization are autonomous
heat equations. A first omitted slow wave gives a quotient
solution whose slow projection is that wave times its heat
factor, and a last retained wave tests the inverse tangent via
\eqref{reduced}. The quotient norm controls the omitted coefficient
when the retained projection is zero, by the slope bound.
Letting time tend to infinity gives $\beta\le U_i-T_i$
for each $i$.

For distinct $i,j$ use $E_{j,s}$ with $m_+(s)=a_1(s)=1$.
The last retained $v_j$ wave gives a left tangent eigenfunctional with
eigenvalue $-T_j$ by \eqref{sender} and surjectivity of the
coordinates. On an omitted $i$ wave at $U_i$, a right eigenvector
of \eqref{receiver} with zero sending part gives a nonzero quotient
eigenvector. There is an eigenvalue $-U_i+\rho_\eps$ satisfying
\[
 \rho_\eps=a_++\frac{\omega}
    {1-(1-d)\eps U_i+\eps\rho_\eps},
 \qquad \rho_\eps=W(\Theta)+o(1).
\]
Indeed $\eps U_i\to\Theta$ by balance and the scalar equation has
a simple root at the limiting parameters. Testing \eqref{domination}
at arbitrarily long times gives $\beta\le U_i-T_j-W(\Theta)+o(1)$.
Combining the four bounds yields \eqref{sharp-beta} and excludes
positive exponents for $\theta_*\le\Theta<1$.

\pt{2} Fix $\theta_*<a_0<1$ and take $\Theta_k\uparrow\theta_*$
from below. For each $k$ choose a pattern giving positive margin,
use $\mu_k=1/(k+2)$ and choose a positive exponent smaller than
that margin. By Theorem~\ref{thm:fixed} and Lemma~\ref{lem:repeat},
for all sufficiently small $\eps$ we have a graph with
$|\eps\Lambda-\Theta_k|<(\theta_*-\Theta_k)/2$.
Using successively smaller
parameter intervals $(\eps_{k+1},\eps_k]$ with
$\eps_{k+1}<\eps_k/2$ gives the desired family.
By \eqref{slopes} and the anchor at zero its values and slopes
are uniformly bounded independently of the margins and exponents.

For the converse, if $\eps\Lambda\le1/(1-d)$, failure of
\eqref{sharp-bound} implies \eqref{res-range} by \eqref{pair}
with $C_{b,d}=C_b+dH_b/(1-d)$. This contradicts
Lemmas~\ref{lem:forced} and~\ref{lem:res}.
If $\eps\Lambda>1/(1-d)$, apply Lemmas~\ref{lem:forced}
and~\ref{lem:tangent} at zero. On the resulting linear graph
write the fast output as $U'p$. The base evolves by $-\A|_P$.
In the speed attaining $\Lambda$ choose a retained rate $T$ at
or below $1/((1-d)\eps)$ within $3b$ of that number. For a unit
base wave there the corresponding row of invariance gives
\[
 (1-(1-d)\eps T)(U'p)_{\rm wave}=p_{\rm wave}.
\]
In the normalized wave basis the right side is one, while
$0\le1-(1-d)\eps T\le3b(1-d)\eps$. This contradicts the
uniform slope bound for small $\eps$.
Finally the lattice count for each $n_i\le\Lambda/s_i$ gives
the upper bound \eqref{sharp-rank} even for unbalanced cuts.
The constructed family is balanced, so \eqref{rank} gives equality
in the limit.
\end{proof}

By \eqref{sharp-bound} any excess of $\eps\Lambda$ over
$\theta_*$ is at most $C_{b,d}\eps$. The construction from below
gives no corresponding $O(\eps)$ error estimate. In particular the
criterion does not classify individual cuts at the limiting value.

\subsection{Coupling without transfer between waves}
An equal rate across the cut need not obstruct the graph property.
We show this with two-way coupling at every frequency. Use
$S=\diag(1,2)$, $D=dS$, $0<d<1$, $A=0$, and
\begin{equation}\label{ordinary-linear}
 f=v-u,\qquad g=J(u-v),\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
For $N\equiv1\bmod8$ let $n_1=2N$ and let $n_2$ be the predecessor
of $N$ in $\Sc$. By \eqref{three} both $N$ and $2N$ are
represented. A speed-one wave at $2N$ is retained while
the speed-two wave of energy $N$ is omitted. In
Figure~\ref{fig:wave} take $k=(4,1,1)$ and $k'=(3,0,0)$.
The inverse tangent norm in \eqref{domination} can be tested on
the retained wave at $k$ and the quotient norm on the omitted
wave at $k'$. The tie at $2N$ concerns diffusion rates.
The coupling in \eqref{ordinary-linear} acts at each wave separately,
so the vertical arrows show the differences relevant to tracking.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8mm,y=1.75mm,>=Stealth,font=\small,ink]
 \fill[ink!10] (5.33,16) rectangle (20.6,20);
 \draw[ink!50,line width=.55pt] (5.33,16)--(20.6,16) (5.33,20)--(20.6,20);
 \draw[violet,dashed,line width=.85pt] (5.33,18)--(20.6,18);
 \draw[->] (5.33,4.35)--(21.16,4.35) node[anchor=west] {$j$};
 \draw[->] (5.33,4.35)--(5.33,42.6) node[above] {$s_i j$};
 \foreach \j in {6,...,20}{
   \draw[ink!70] (\j,4.35)--++(0,-.7);
   \node[below,inner sep=1.25pt] at (\j,3.65) {$\j$};
 }
 \foreach \a in {6,12,18,24,30,36,40}{
   \draw[ink!70] (5.33,\a)--++(-.16,0);
   \node[left,inner sep=1.25pt] at (5.17,\a) {$\a$};
 }
 \foreach \j in {9,18}{
   \draw[ink!60,densely dotted,line width=.6pt] (\j,4.35)--(\j,\j);
   \draw[violet,{Stealth[length=1.8mm]}-{Stealth[length=1.8mm]},line width=1.05pt,
   shorten >=1.45mm,shorten <=1.45mm] (\j,\j)--(\j,2*\j);
 }
 \node[violet,anchor=west] at (9.13,13.55) {$k'$};
 \node[violet,anchor=west] at (18.13,27) {$k$};
 \node[anchor=west] at (20.22,40) {$s_2=2$};
 \node[anchor=west] at (20.22,21.15) {$s_1=1$};
 \node[anchor=west,violet] at (13.18,22.7) {$\Lambda=\tau=18$};
 \newcommand{\WaveMark}[3]{%
   \ifnum#3=1\relax
      \fill[bluegreen] (#1,#2) circle[radius=2.65pt];
   \else
      \draw[rust,line width=.95pt,fill=white] (#1,#2)
        ++(-2.4pt,-2.4pt) rectangle ++(4.8pt,4.8pt);
   \fi}
 \WaveMark{6}{6}{1}
 \WaveMark{8}{8}{1}
 \WaveMark{9}{9}{1}
 \WaveMark{10}{10}{1}
 \WaveMark{11}{11}{1}
 \WaveMark{12}{12}{1}
 \WaveMark{13}{13}{1}
 \WaveMark{14}{14}{1}
 \WaveMark{16}{16}{1}
 \WaveMark{17}{17}{1}
 \WaveMark{18}{18}{1}
 \WaveMark{19}{19}{0}
 \WaveMark{20}{20}{0}
 \WaveMark{6}{12}{1}
 \WaveMark{8}{16}{1}
 \WaveMark{9}{18}{0}
 \WaveMark{10}{20}{0}
 \WaveMark{11}{22}{0}
 \WaveMark{12}{24}{0}
 \WaveMark{13}{26}{0}
 \WaveMark{14}{28}{0}
 \WaveMark{16}{32}{0}
 \WaveMark{17}{34}{0}
 \WaveMark{18}{36}{0}
 \WaveMark{19}{38}{0}
 \WaveMark{20}{40}{0}
 \WaveMark{6.46}{39.8}{1}\node[anchor=west] at (6.76,39.8) {retained};
 \WaveMark{6.46}{36.2}{0}\node[anchor=west] at (6.76,36.2) {omitted};
 \draw[violet,{Stealth[length=1.65mm]}-{Stealth[length=1.65mm]},line width=1.05pt]
    (6.46,30.95)--(6.46,34.25);
 \node[anchor=west] at (6.76,32.6) {same wave vector};
 \fill[ink!10] (6.16,27.8) rectangle (6.76,30.2);
 \draw[violet,dashed,line width=.8pt] (6.16,29)--(6.76,29);
 \node[anchor=west] at (6.76,29) {$|s_i j-18|\le 2$};
\end{tikzpicture}
\caption{Diffusion rates in \eqref{ordinary-linear} for $N=9$,
with one mark per speed and represented energy. The dashed line
marks a tie across the cut in the shaded band \eqref{band} of
half-width $L=2$.}\label{fig:wave}
\end{figure}

We claim that for
$\eps\Lambda\to\Theta<1$ there are uniformly bounded linear graph
maps on these cuts, with absolute normal decay \eqref{absolute} and
tracking \eqref{tracking}, although no family of bounded-slope
$C^1$ graphs through zero has positive uniform domination.

Indeed both means in \eqref{means} vanish. As $N\to\infty$,
Proposition~\ref{prop:edges}(1) at the two equal rates precludes
positive uniform domination. We construct the graph separately
at each wave of energy $j$. For $j\le n_2$ we solve for $u=K v$ by
\[
 -K+I-\eps j(dS K-K S)-\eps K J(K-I)=0 .
\]
Regard $z=\eps j$ and $\eps$ as independent parameters and fix
$\Theta<a_0<1$. At $\eps=0$ the derivative in entry $il$ is
multiplication by $-1-z(ds_i-s_l)$, bounded away from zero on
$0\le 2z\le a_0$, which covers these waves eventually.
The entrywise linear solution is bounded, so the implicit function
theorem on this compact parameter range gives uniformly bounded
solutions $K$.

For $n_2<j\le 2N$ we set $v_1=1$ and seek an eigenvector with
eigenvalue $-j+\rho$. The equations are
\begin{equation}\label{one-wave}
 (I+\eps j(dS-I)+\eps\rho I)u=v,\quad
 (j+\rho)v_2=(J(u-v))_2,\quad \rho=(J(u-v))_1 .
\end{equation}
Divide the middle equation by $j$ and replace $\eps j$ by $z$.
With $\eps$ and $1/j$ set independently to zero and
$0\le z\le a_0$, the limiting equations determine $v_2=0$, then
$u$ and $\rho$, with uniformly invertible triangular derivative.
Compactness again gives bounded solutions and $v_2=O(1/j)$.
We take the spans of these eigenvectors on $n_2<j\le2N$ and
the zero space on $j>2N$. This gives a real invariant linear graph
with a uniform slope.

For this linear graph we verify both normal decay and tracking
wave by wave using vertical representatives, as in
Section~\ref{sec:dynamics}. On $j\le n_2$ the vertical error is purely
fast and decays at least as $Ce^{-(1/\eps-C)t}$. Its forcing of
the projected equation can be matched by integrating from the
future, since the inverse projected flow grows at most as
$e^{(\Lambda+C)t}$. For $n_2<j\le 2N$ only one slow coordinate is retained.

Put $a'=(1+a_0)/2$. On this second range take
$\rho_j=\min(2j,a'/\eps)$. Then $\rho_j\ge\Lambda$ and
$\rho_j-j\ge c\Lambda$ since $j\ge N$ and $\eps\Lambda\le a_0$.
For vertical components of magnitudes $X,Z$ in the fast and
omitted slow fields, respectively, the equations give
\[
 X'\le-(1/\eps-C)X+(C/\eps)Z,\qquad
 Z'\le-(2j-C)Z+CX.
\]
Let $\widehat X,\widehat Z$ be the suprema on any finite interval
starting at zero, with weight $e^{(\rho_j-C_0)t}$. By integration,
\[
 \widehat X\le X(0)+C'\widehat Z,\qquad
 \widehat Z\le Z(0)+\frac{C}{C_0-C}\widehat X .
\]
For large $C_0$ both are bounded by $C(X(0)+Z(0))$. If $B_j$ is the projected generator
and $b_j(t)$ the extra projected forcing due to this vertical error,
the projected solution plus
\[
 \int_t^\infty e^{-(r-t)B_j}b_j(r)\di r
\]
solves the unforced projected equation. By \eqref{one-wave} the
inverse exponential grows at most as $e^{(j+C)(r-t)}$. The correction
is therefore bounded by $C e^{-(\Lambda-C_0)t}(X(0)+Z(0))$.
The same integral gives the correction on the fully retained slow
waves. Higher waves have no base part and satisfy the vertical
estimate with $\rho_j=\min(j,a'/\eps)$. The vertical estimates imply
\eqref{absolute} by the bounded slopes. Squaring and summing the
bounds for the vertical errors and the corrections gives
\eqref{tracking}. Restricting this global linear graph to an
interior chart only requires a small initial error.

Thus on the arrows in Figure~\ref{fig:wave} the integration
margin, allowing for the fast decay bound, is
$\rho_j-j\ge c\Lambda$. Across the two waves the diffusion rate
difference and both mean corrections are zero. The argument
requires no coincidence of eigenvalues at positive $\eps$.

\section{Fast stability with a diffusion matrix}\label{sec:fast}
We turn to the analytic estimates for Theorems~\ref{thm:criterion}
and~\ref{thm:fixed}. The fast problem has two spatial scales. We
freeze its reaction on small spatial patches and use a different
matrix inner product at each scaled frequency on a patch. This
allows a nonnormal reaction matrix without any commutation with $D$.

\subsection{Basic estimates}\label{sec:heat}
For $j=2,3,4$, $H^j$ is an algebra. We use the following two
consequences of the product rule and $H^2\subset L^\infty$,
$H^1\subset L^4$ in three dimensions.
\begin{align}
 \no{[\partial^\alpha,B']X}0
    &\le C\no{B'}{\max(3,k)}\no X{k-1},
                     &&1\le|\alpha|=k\le4,\label{comm}\\
 \no{\partial^\alpha b(x,w)-b_w(x,w)\partial^\alpha w}0
    &\le C,           &&|\alpha|=4,\quad\no w3\le C_0 .\label{tame}
\end{align}
In \eqref{tame} the function is smooth on a compact neighborhood
of the arguments. In \eqref{comm} one derivative of $B'$ is
bounded pointwise. When both differentiated factors have just one
Sobolev derivative left we use $L^4$ for each, and when all derivatives
fall on $B'$ the other factor has the required supremum bound for
$k\ge3$. In \eqref{tame} at most two factors have at least two
derivatives. Two second derivatives are in $L^4$ and a third
derivative is in $L^2$. Taylor's formula with the same estimates
on derivatives of the function gives smooth substitution on $H^j$
for $j=2,3,4$.

For fixed $\eps>0$, heat variation of constants gives a local
$C^1$ semiflow of \eqref{pde} in $\X$. Indeed, in a closed ball
inside the domain the time integral on continuous paths has
Lipschitz constant at most the interval length times the local
derivative bound for the reactions, including $A$ and $\eps^{-1}$.
On short intervals it is a contraction about the free heat solution.
The derivative in paths has the same bound, so inversion by a
Neumann series gives the variational equation. Iteration gives
the assertions on any compact segment of existence. Time
derivatives are continuous in $H^2$ by the equations. For positive
times the heat bound
\[
 \nn{e^{tD\Delta}}_{H^j\to H^{j+1}}
       +\nn{e^{-t\A}}_{H^j\to H^{j+1}}\le C(1+t^{-1/2})
\]
and substitution on successively higher integer orders give
smoothing on nested time intervals, also for variations.
Thus differential estimates below can first be integrated from
a positive time and then extended to the initial data by continuity.
A bounded solution whose pointwise values stay in a compact part of
the smooth domain continues at a finite endpoint. Indeed the heat
integral has a limit there by boundedness of its sources and
strong continuity.

\subsection{A family of fast norms}
Fix $0<a_0<a$ and numbers
\begin{equation}\label{rates}
 0<\sigma_0<1,\qquad
 (1+\sigma_0)a_0<b_1<b_2<b_3<a .
\end{equation}
For $J_0\ge1$ denote the norm with squared weight
$(J_0+|k|^2)^i$ by $|X|_{i,J_0}$. In particular
$|X|_{i-1,J_0}\le J_0^{-1/2}|X|_{i,J_0}$. From
\eqref{comm} and expansion of the weight,
\begin{equation}\label{shiftprod}
 |B'X|_{4,J_0}\le C\left(\no{B'}\infty+
                          \nn{B'}/\sqrt{J_0}\right)|X|_{4,J_0}.
\end{equation}
For $X$ supported on $\A$-rates at least $\Lambda/2$, and
$J_0\le\Lambda$, the right side can be replaced by
\begin{equation}\label{highprod}
 C\left(\no{B'}\infty+\nn{B'}/\sqrt\Lambda\right)\nn X .
\end{equation}
Here the high-frequency estimate also applies after mapping the
slow components into the fast space by a constant matrix.

The dissipative estimate will be used with a reference slow field
$z(t)$, which can be a low-frequency approximation to the actual
slow field. Its time derivative is needed only in a weaker norm.

\begin{lem}\label{lem:energy}
Assume $|z(x,t)|\le c_4R_+$ and
$\no z3+\no{z_t}2\le C_0$. There are Hilbert norms
$|X|_{i,J_0,z}$ uniformly equivalent to $|X|_{i,J_0}$,
$i=0,2,3,4$, with equivalence constants independent of $J_0$,
$\eps$ and $z$. For
\begin{equation}\label{fastlin}
 \eps X_t=\eps D\Delta X+\eps A X+B'(x,t)X+Y
\end{equation}
we have
\begin{equation}\label{fast-energy}
 \eps\frac{\di}{\di t}|X|_{i,J_0,z}
     \le -b_2 |X|_{i,J_0,z}+|Y|_{i,J_0,z}.
\end{equation}
It suffices that $\no{B'-F(x,z)}\infty$ and $\eps$ are
sufficiently small in terms of the fixed data and $C_0$.
For $i>0$ take $J_0$ sufficiently large also in terms of
a bound on $\no{B'}{\max(3,i)}$. For $i=0$ no bound on spatial
derivatives of $B'$ is needed.
\end{lem}
\begin{proof}
We first estimate the localized $L^2$ energy, then sum these
estimates for the spatial derivatives.

\stp{1}{Order zero}
For $F_0$ in the compact range of $F(x,z)$ and $r\ge0$, set
\[
 L_r=F_0-rD+b_3 I,\qquad
 H(F_0,r)=(1+r)\int_0^\infty e^{t L_r^*}e^{t L_r}\di t.
\]
The matrices $L_r/(1+r)$, including their limit $-D$, form
a compact family with real parts of all eigenvalues uniformly
negative by \eqref{fast-bound}. Their exponentials are bounded
by a uniform polynomial times a decreasing exponential, by unitary
triangularization and successive integration. Rescaling the
integral shows that $H$ is uniformly bounded and positive definite,
with a uniformly bounded first derivative in $F_0$. For the lower
bound integrate for a short interval in rescaled time, and for the
derivative differentiate the exponential by variation of constants.
Integrating the derivative of $e^{t L_r^*}e^{t L_r}$ gives
\begin{equation}\label{lyap}
 (F_0-rD)^* H+H(F_0-rD)=-2b_3 H-(1+r)I .
\end{equation}

Choose a smooth real partition $\sum_\alpha\chi_\alpha^2=1$
by small patches and a point $x_\alpha$ in each. Since $H^3$
bounds the spatial Lipschitz norm, the oscillation of $F(x,z(x,t))$
on each patch is uniformly small. Put $F_\alpha=F(x_\alpha,z(x_\alpha,t))$.
Use the squared norm
\begin{equation}\label{metric}
 |X|_{0,J_0,z}^2=\sum_{\alpha,k}
 \widehat{\chi_\alpha X}(k)^*
 H(F_\alpha,\eps|k|^2)\widehat{\chi_\alpha X}(k).
\end{equation}
By Parseval and the bounds on $H$, this squared norm is uniformly
equivalent to $\no X0^2$. Since $\no{z_t}\infty\le C$, differentiation
of the metric in \eqref{metric} contributes at most $C\eps\no X0^2$
to $\eps\frac{\di}{\di t}|X|_{0,J_0,z}^2$ along \eqref{fastlin}.
On $\chi_\alpha X$ we use \eqref{lyap} with
$r=\eps|k|^2$. The additional negative term in that identity
sums to at most $-\no X0^2-\eps\no{\nabla X}0^2$, because
$\sum_\alpha\chi_\alpha\nabla\chi_\alpha=0$.
The replacement of $B'$ by $F_\alpha$ costs at most
$C\sup_\alpha\no{B'-F_\alpha}{L^\infty(\operatorname{supp}\chi_\alpha)}
\no X0^2$. The coefficient $C$ here is independent of the number
of patches by Cauchy--Schwarz in $\alpha$.
Fix the patches and the pointwise tolerance so this cost is small.
Commuting $\eps D\Delta$ past $\chi_\alpha$ costs at most
$C_\chi\eps\no X0(\no X0+\no{\nabla X}0)$.
For small $\eps$, Young's inequality absorbs this error and
the $\eps A$ term. Cauchy--Schwarz for $Y$ in the metric itself
gives \eqref{fast-energy} at $i=0$ with slack in the rate.

\stp{2}{Higher orders}
For $i=2,3,4$ we sum the squared norms \eqref{metric}
of $\partial^\rho X$ with weights
$\binom{i}{k}J_0^{i-k}k!/\rho!$ for $|\rho|=k\le i$.
With identity metric this is exactly $|X|_{i,J_0}^2$.
By \eqref{comm} the commutators with $B'$ contribute at most
$C\no{B'}{\max(3,i)}|X|_{i,J_0}^2/\sqrt{J_0}$ to
$\eps\frac{\di}{\di t}|X|_{i,J_0,z}^2$. The commutators with
$\eps A$ contribute at most $C\eps|X|_{i,J_0}^2$.
The slack $b_3>b_2$ gives \eqref{fast-energy} for the indicated
choices. Where $|X|_{i,J_0,z}$ vanishes we use \eqref{fast-energy}
in integrated form.
\end{proof}

Testing only $r=0$ in \eqref{fast-bound} does not suffice.
For example, take
\[
 F=\begin{pmatrix}1&-2\\2&-3\end{pmatrix},\qquad
 D=\diag(1,20).
\]
Both eigenvalues of $F$ equal $-1$, but
$\det(F-rD)=1-17r+20r^2$ equals $-8/5$ at $r=1/5$.
Since $a_e<0$, the necessary bound $\limsup\eps\Lambda\le a_e$
in Theorem~\ref{thm:criterion}(1) rules out \eqref{domination}
for the graph germs in that theorem even when $\eps\Lambda\to0$.

\section{What domination requires at zero}\label{sec:necessary}
We prove Theorem~\ref{thm:criterion}(1) and Proposition~\ref{prop:edges}.
Short-time tests on the quotient give balance and the bound on
$\eps\Lambda$. To recover the band dynamics and the coordinates
we solve a jump problem on the whole time axis.
\subsection{Short-time tests on the quotient}
Write the tangent lift at zero as
$p\mapsto (L_u p,p+L_q p)$. Its range is invariant for the
linearization and belongs to the generator domain, since the base
evolves by a finite-dimensional linear equation. In the quotient we
use the representative $(X,Z)$ with $PZ=0$, subtracting the tangent
lift of the retained coordinate. All identifications have uniformly
bounded norms by the slope hypothesis. In these coordinates the
tangent generator is $-\A|_P+O(1)$ and the quotient satisfies
\begin{equation}\label{quot}
 \begin{aligned}
 X_t&=D\Delta X+AX+\eps^{-1}(FX+BZ)-L_uP(GX+HZ),\\
 Z_t&=-\A Z+(Q-L_q P)(GX+HZ),
 \end{aligned}
\end{equation}
with branch derivatives at zero. This follows by differentiating
the representative on the generator domain and then using continuity.
The equation for the base receives the additional forcing $P(GX+HZ)$.

For a fixed small $t_0>0$ we have
\begin{equation}\label{short}
 c e^{\Lambda t}\le\nn{T(t)^{-1}}\le C e^{(\Lambda+C)t},
 \qquad \nn{N(t)}\le C e^{-\Lambda t}
 \qquad(0\le t\le t_0).
\end{equation}
Duhamel's formula for the backward base equation gives the upper
bound on $\nn{T(t)^{-1}}$. On a unit eigenvector at rate $\Lambda$,
the difference from free backward evolution is at most
$Ct e^{(\Lambda+C)t}$, giving the lower bound for small $t_0$.
The estimate for $N(t)$ now follows from \eqref{domination}.

If $\tau\le\Lambda$, start
\eqref{quot} at $(0,Z_0)$ with $\A Z_0=\tau Z_0$ and $\nn{Z_0}=1$.
The slow integral and \eqref{short} give
$\nn{Z(t)-e^{-\tau t} Z_0}\le Ct e^{-\tau t}$. At a fixed small
positive time this proves $\Lambda-\tau\le C$.

Next fix $r\ge0$, choose lattice vectors $k$ with
$j=|k|^2\to\infty$ and $\eps j\to r$, and set
$X(0)=(1+j)^{-2}e^{ik\cdot x}w(x)$, $Z(0)=0$ for smooth $w$.
At $t=\eps s$, on each bounded interval of $s\ge0$,
\begin{equation}\label{packet}
 X(\eps s)=(1+j)^{-2}e^{ik\cdot x}e^{s(F(x,0)-rD)}w(x)+o(1),
 \qquad Z(\eps s)=o(1)
\end{equation}
in $H^4$. In the scaled equations the indicated approximation
has residual $O(\eps+\eps |k|+|\eps j-r|)$ in that norm,
by differentiation of the smooth amplitude. The scaled
nondiffusive terms are uniformly bounded operators, so the error
estimate follows by heat contraction and Gronwall's inequality.
By the product rule, the $H^4$ norm of the modulated wave tends
to the $L^2$ norm of its amplitude. At $s=1$ a nonzero amplitude
therefore gives an upper bound on $\eps\Lambda$ by \eqref{short}.
Passing to a subsequence with $\eps\Lambda\to\Theta=\limsup\eps\Lambda$,
we obtain for every $r,s\ge0$
\begin{equation}\label{packet-limit}
 \sup_x\nn{e^{s(F(x,0)-rD)}}\le C e^{-\Theta s}.
\end{equation}
Here we used density of smooth amplitudes and continuity in $x$,
with the same constant from \eqref{short}. Taking spectral radii
and then $s\to\infty$ gives $\Theta\le a_e$. At equality
\eqref{packet-limit} also excludes a nontrivial Jordan block on
the extremal line $\Re z=-a_e$ at any minimizing $(x,r)$.

For a minimizing point with $r=0$ we can say more, as in
\cite[\S12]{LuScalar}. We repeat the residual estimate with
unmodulated initial data $(w,0)$ to obtain
$\nn{e^{s(F(\cdot,0)+a_e I)}w}\le C\nn w$ for all $s\ge0$ when
$\Theta=a_e$. If $-a_e+i\omega$ occurs at some point, the matrices
\[
 T^{-1}\int_0^T e^{s(F(\cdot,0)+(a_e-i\omega)I)}\di s
\]
converge pointwise to its spectral projection, taken to be zero
where absent. Their columns are bounded in $H^4$ by the estimate
on constant inputs. Compactness in $C^0$ gives a continuous limit.
Its integer trace is constant on $\T^3$, so this eigenvalue occurs
everywhere with constant algebraic multiplicity.

\subsection{Exponential separation on the full space}\label{sec:split}
Suppose now that $\beta>0$.
Fix $0<d<d_1<\beta/2$. We first show that one can center the
linearized PDE at a rate $\lambda=\Lambda+O(1)$ so that the tangent
decays backwards and the quotient forwards with exponent $d_1$.
Indeed the functions
\[
 a_T(t)=e^{-\Lambda t}\nn{T(t)^{-1}},\qquad
 a_N(t)=e^{\Lambda t}\nn{N(t)}
\]
are submultiplicative and bounded by $C e^{Ct}$ on the positive
axis by iteration of \eqref{short}. Their product is at most
$C e^{-\beta t}$. At a fixed sufficiently large $t_1$, the interval
\[
 d_1+t_1^{-1}\log a_T(t_1)\le \lambda-\Lambda
 \le -d_1-t_1^{-1}\log a_N(t_1)
\]
is nonempty and contains a uniformly bounded choice. Iteration in
steps $t_1$ gives the desired estimates, with a common prefactor,
for $e^{-\lambda t}T(t)^{-1}$ and $e^{\lambda t}N(t)$.

For the generator shifted by $+\lambda I$ this gives a splitting
of the full space with the same estimates. The backwards decaying
subspace is the tangent. To lift a forward quotient solution to a
forward decaying solution, take the base at each time $t$ equal to
\[
 -\int_t^\infty U_P(t,s)P(GX(s)+HZ(s))\di s,
\]
where $U_P(t,s)$ denotes backward shifted tangent evolution in
base coordinates. Both factors decay, so this defines a bounded
linear lift with decay $C e^{-d_1 t}$ from time zero. Differentiation
verifies the base equation. The range of this lift at time zero
is complementary to the tangent, with uniformly bounded projections.
For $t\ge0$ the shifted evolutions forward on this range and
backward on the tangent both have norm at most $C e^{-d_1t}$.

On the line consider the shifted equation with piecewise continuous
source $j_0$ of finite weighted norm and jump $W(0^+)-W(0^-)=v_0$.
We can solve it with the bound
\begin{equation}\label{green}
 \no W{[d]}:=\sup_t e^{d|t|}\nn{W(t)}
 \le C_d(\nn{v_0}+\no{j_0}{[d]}).
\end{equation}
We count both one-sided values at zero. We integrate the forward
projection from the past and the negative of the backward projection
from the future, treating $v_0$ as a point mass. The bound follows
by integration of
$C e^{-(d_1-d)|t-s|}$. In particular with no source the solution
before the jump belongs to the tangent. The same is true of any
backwards decaying solution of the homogeneous shifted equation,
by applying the forward estimate to its forward component from
times tending to $-\infty$.

\subsection{The exact exponent on individual waves}
To prove Proposition~\ref{prop:edges} we use \eqref{short} and,
in part~(2), the splitting of Section~\ref{sec:split}. Neither
requires $\Theta<a_e$. We first construct approximate solutions in the
generator domain, adapting \cite[\S12]{LuScalar}. A wave can
excite other speeds without changing its wave vector. The
correction must remove these components too.

Write $\mathcal L$ for the full linearization at zero,
$\mathcal L^\dagger$ for its adjoint on the dual $H^{-4}$
product space, using the Hermitian integral pairing. For a wave at speed
$s_i$ as in Proposition~\ref{prop:edges} set $j=|k|^2$,
$\rho=s_i j$, $e=(1+j)^{-2}e^{ik\cdot x}$ and
$e'=(1+j)^2 e^{ik\cdot x}$. We use maps $Y_i,Z_i$ from $E_i^\C$
to the state and dual spaces respectively such that
\begin{equation}\label{quasi}
 \mathcal L Y_i=Y_i(-\rho I+m_i)+o(1),\qquad
 \mathcal L^\dagger Z_i=Z_i(-\rho I+m_i^*)+o(1)
\end{equation}
in operator norm. The maps will be uniformly bounded, with slow
rows $e\iota_i+o(1)$ and $e'\iota_i+o(1)$ for the inclusion
$\iota_i:E_i^\C\hookrightarrow\C^m$. The fast row of $Z_i$ will be
$o(1)$.

To construct them put
\[
 R(\xi)=\xi(D/s_i-I)-F,\qquad
 M'=H+G R(\Theta)^{-1}B,\qquad
 \delta_{\nu l}=s_\nu |k+l|^2-\rho .
\]
Take the matrix function $W$ with Fourier coefficients
\[
 \widehat W(l)=\bm1_{\{l=0\}}\iota_i+
 \sum_{\nu:\,|\delta_{\nu l}|\ge1}
            \frac{\Pi_\nu\widehat{M'}(l)\iota_i}{\delta_{\nu l}} .
\]
For each fixed $l$ with $\widehat{M'}(l)\ne0$ we have
$|\delta_{\nu l}|\to\infty$ except at $(\nu,l)=(i,0)$.
Indeed for $\nu\ne i$ the leading term is $(s_\nu-s_i)j$.
For $\nu=i$ and $l\ne0$ use \eqref{direction}, since with
constant coefficients only $l=0$ occurs.
Rapid Fourier decay and dominated convergence give in every
fixed smooth norm
\[
 W=\iota_i+o(1),\qquad
 e^{-1}(-\A+\rho I)(eW)=\iota_i m_i-M'\iota_i+o(1) .
\]
Use $W'$ defined in the same way with $(M')^*$.
Multiplying smooth $o(1)$ errors by $e,e'$ gives $o(1)$ errors
in $H^4,H^{-4}$ respectively, by
$(1+|k+l|^2)/(1+j)\le2(1+|l|^2)$ and its reciprocal bound.

With $R_j=R(\eps\rho)$ put
\[
 \begin{aligned}
 \mathcal D_k U&=D(\Delta+2i k\cdot\nabla)U+A U-U m_i,\\
 U_0&=R_j^{-1}B W,\qquad U_{a+1}=\eps R_j^{-1}\mathcal D_k U_a
                                  \quad(a=0,1),\\
 Y_i&=e\binom{U_0+U_1+U_2}{W},\qquad
 Z_i=e'\binom{\eps(R_j^*)^{-1}G^*W'}{W'} .
 \end{aligned}
\]
The inverses $R_j^{-1}$ and $(R_j^*)^{-1}$ are uniformly smooth
by the invertibility assumption. Since $\eps j$ is bounded, we have
$U_a=O(j^{-a/2})$ in each fixed smooth norm. After removing $e$,
the terms $-\eps^{-1}R_j U_{a+1}$ and $\mathcal D_k U_a$ cancel
for $a=0,1$. The fast residual in \eqref{quasi} is therefore
$\mathcal D_k U_2=O(j^{-1/2})$. For the dual,
after removing $e'$, the terms $-G^*W'$ and $G^*W'$ cancel
and the rest is $O(\eps\sqrt j)$. In the slow rows the reaction
terms tend to $M'\iota_i$ and $(M')^*\iota_i$ respectively.
The calculation for $W,W'$ gives \eqref{quasi}.

\begin{proof}[Proof of Proposition~\ref{prop:edges}]
Write $\E$ for the tangent, $[Y_h]$ for $Y_h$ followed by
passage to the quotient, and $\widetilde Z_i$ for $Z_i$ followed
by restriction of the functionals to $\E$. It suffices to show
that $[Y_h]$ on $\U$ and $\widetilde Z_i$ on $\V$ are uniformly
bounded below. Indeed \eqref{short} and iteration bound
$e^{\rho't}N(t)$ and $e^{-\rho t}T(t)^{-*}$ uniformly for each
fixed $t$, where $T(t)^{-*}$ is the adjoint of the inverse.
Variation of constants for \eqref{quasi} then gives
\[
 \begin{aligned}
 e^{\rho't}N(t)[Y_h]&=[Y_h] e^{t m_h}+o_t(1),\\
 e^{-\rho t}T(t)^{-*}\widetilde Z_i
                   &=\widetilde Z_i e^{-t m_i^*}+o_t(1).
 \end{aligned}
\]
For instance, the first error is bounded by
$\int_0^t\nn{e^{\rho'(t-s)}N(t-s)}\,o(1)\,\nn{e^{s m_h}}\di s=o_t(1)$.
With the asserted lower bounds we would have
\[
 \nn{e^{t m_h}|_\U}\,\nn{e^{-t m_i^*}|_\V}
 \le C e^{(\rho'-\rho)t}\nn{N(t)}\nn{T(t)^{-1}}+o_t(1).
\]
Take a subsequence realizing $h_0=\liminf(\rho'-\rho)$.
Using \eqref{domination} and passing to the limit at each fixed $t$
gives \eqref{edge-bound} with a constant independent of $t$.
It remains to prove the two lower bounds.

\pt{1} Since $P$ annihilates the entire $E_h$ wave at $k'$, the
retained projection of the slow row of $Y_h$ is $o(1)$ while
that row is bounded below. Subtracting the bounded tangent lift
proves the quotient bound. For unit $a\in E_i^\C$ we test
$Z_i a$ on the tangent lift of $ea$. This gives $1+o(1)$ because
$e'a$ annihilates $Q$ by $H^4$ orthogonality.

\pt{2} Use the splitting at $\lambda$ from Section~\ref{sec:split}
with fixed $0<d_1<\beta/2$. Denote the tangent and complementary
projections by $P_u,P_s$. The shifted evolutions on their ranges
are bounded by $C e^{-d_1t}$ backward and forward, respectively,
over time $t\ge0$.
On $\U=E_h(c')$ put $L_h=(\lambda-\rho')I+m_h$.
By $\lambda\le\rho'-c'$, $e^{t L_h}$ grows at most polynomially
for $t\ge0$, uniformly along the subsequence. Differentiate
\[
 e^{-t(\mathcal L+\lambda I)}P_u Y_h e^{t L_h}|_\U .
\]
The backward exponential here acts on the tangent only.
The derivative is bounded by $C e^{-d_1 t}$ times $o(1)$ times a
fixed polynomial by \eqref{quasi}. Integration to infinity gives
$P_uY_h|_\U=o(1)$.

On $\V=E_i^*(c)$, the inequality $\rho-c\le\lambda$ gives at
most polynomial growth of $e^{-t((\lambda-\rho)I+m_i^*)}$ for
$t\ge0$. We apply the same argument to
\[
 (e^{t(\mathcal L+\lambda I)}P_s)^* Z_i
                       e^{-t((\lambda-\rho)I+m_i^*)}|_\V .
\]
This gives $P_s^* Z_i|_\V=o(1)$. Both $Y_h,Z_i$ are bounded
below by their slow rows. Since $P_s$ annihilates the tangent
and $P_u$ has range in it, the uniform projection bounds imply
the required lower bounds on $[Y_h],\widetilde Z_i$.
\end{proof}

\subsection{Recovery of the compressed dynamics}\label{sec:compressed}
We return to Theorem~\ref{thm:criterion}(1) and now impose
$\limsup\eps\Lambda<a_e$. Fix $L$ large. For a full variation
$(X,V)$, change coordinates to
\[
 b=I_b V,\qquad o=I_o V,\qquad
 Z=X-\K b,\qquad \K=\sum_i K_i(x,0,\theta)\Pi_i,\quad
 \theta=\eps\Lambda .
\]
These identifications are uniformly bounded in both directions.
For the shifted homogeneous problem the equations are
\begin{equation}\label{centered}
 \begin{aligned}
 b_t&=(C_L+\lambda I)b+E_b(b,o,Z),\\
 o_t&=(\lambda-\A)o+O(1)(b,o,Z),\\
 \eps Z_t&=(\eps D\Delta+F+\eps\lambda I)Z
                  +o_L(1)b+O(1)o+O(\eps)Z ,
 \end{aligned}
\end{equation}
where $E_b=o_L(1)b+O(1)(o,Z)$. The notation $o_L(1)$
denotes an operator whose norm tends to zero for each fixed $L$.
All $O(1)$ bounds here and below are independent of $L$ once the
parameters are sufficiently far along the family for that $L$.

To check \eqref{centered}, the direct reaction in the band is
$I_b(H+G\K)b$. Its terms between distinct speeds are $o_L(1)$
by \eqref{sap}, since the radii differ by at least $c\sqrt\Lambda$.
For $b_i=\Pi_i b$, the leading terms in the last row cancel by
\[
 F K_i+B|_{E_i}+\theta(I-D/s_i)K_i=0 .
\]
Indeed $\nn{(\A-\Lambda)b}\le L\nn b$, and the derivatives
falling on $K_i$ in the Laplacian contribute
$O(\eps(1+\sqrt{\Lambda+L}))\nn b$. The reaction terms from
$-\eps\K b_t$ are bounded by $C\eps\nn{(b,o,Z)}$.
The shear commutes with the scalar shift on the full space.

In \eqref{green} prescribe a jump $v$ and a source $j$ only in the
$b$ row of the new coordinates. Since the jump in $o,Z$ vanishes,
one obtains
\begin{equation}\label{small-out}
 \no o{[d]}+\no Z{[d]}
 \le C_d(L^{-1}+o_L(1))(\nn v+\no j{[d]}).
\end{equation}
Indeed integrate $o$ on $Q_o$ from $-\infty$ and on $P_o$
from $+\infty$, using balance and the rate $L-|\lambda-\Lambda|$.
This gives the bound $C_d/L$ times the full norm. Choose $a_0$
in \eqref{rates} strictly above $\limsup\eps\Lambda$, with
$R_+$ small. We apply Lemma~\ref{lem:energy} at order four with
reference field $z\equiv0$. Since $\eps\lambda\le a_0<b_2$ eventually,
the shift and the $O(\eps)$ terms leave a fixed positive decay rate
in fast time. Integration from $-\infty$ gives
$\no Z{[d]}\le C(o_L(1)\no b{[d]}+\no o{[d]})$,
proving \eqref{small-out}.
On $(-\infty,0]$ write $\no Y{-,d}=\sup_{t\le0}e^{-dt}\nn{Y(t)}$.
For a homogeneous solution of finite weighted norm with
$P_o o(0)=0$, the $P_o$ integral ends at zero. The same estimates give
\[
 \no o{-,d}+\no Z{-,d}
 \le C_d(L^{-1}+o_L(1))\no{(b,o,Z)}{-,d}.
\]

Thus the error in \eqref{centered}, viewed as a linear function
of $(v,j)$, satisfies $\no{E_b}{[d]}\le\eta_L(\nn v+\no j{[d]})$
with $\eta_L=C_d/L+o_L(1)$. We choose $L$ large and then go
far enough along the family to make $\eta_L$ small. Solving
$j=-E_b(v,j)$ by a Neumann series gives $\no j{[d]}\le2\eta_L\nn v$.
The resulting $b$ solves exactly the homogeneous matrix equation
off zero with jump $v$, and $\no b{[d]}\le C_d\nn v$.
Every $v$ is therefore a sum of vectors in the forward and backward
decaying matrix subspaces. By the finite-dimensional generalized
eigenspace decomposition these subspaces are complementary and
exhaust the band. Thus $b(0^+)=\mathsf R_- v$ and
$b(0^-)=-\mathsf R_+ v$, giving \eqref{split}.

\subsection{Recovery of the coordinates}
To prove \eqref{transverse} we first bound $P_b$ from below on
$\ran\mathsf R_+$ and then prove surjectivity onto $\ran P_b$.

\hd{Lower bound}
For $v\in\ran\mathsf R_+$ we have $b(0^-)=-v$ and the other
two components are $O(\eta_L)\nn v$. With the same jump but no
source the pre-jump state lies in the tangent. By \eqref{green}
applied to the correcting source alone, the two pre-jump states
differ by at most $C_d\eta_L\nn v$ in these coordinates.
Since the tangent is a bounded lift over $P$, it follows that
\[
 \nn v\le C_d\nn{P_b v}+C_d\eta_L\nn v .
\]
Absorbing the last term gives the required lower bound.

\hd{Surjectivity}
Lift $p\in\ran P_b$ to the full tangent and evolve backwards
from zero. Since $P_o o(0)=0$ and $\no{(b,o,Z)}{-,d}\le C_d\nn p$,
the half-line bound in Section~\ref{sec:compressed} gives
$\no o{-,d}+\no Z{-,d}\le C_d\eta_L\nn p$.
Thus $\no{E_b}{-,d}\le C_d\eta_L\nn p$ by \eqref{centered}.
Integrating the stable component $\mathsf R_- b$ from $-\infty$
to zero gives $\nn{\mathsf R_- b(0)}\le C_d\eta_L\nn p$.
Since $P_b b(0)=p$, the map $p\mapsto P_b\mathsf R_+ b(0)$ on
$\ran P_b$ differs from the identity by less than one in operator norm.
It is onto, so $P_b|_{\ran\mathsf R_+}$ is onto as well.
This proves \eqref{transverse} with uniform $K$
after increasing the lower threshold for $L$, and completes the
proof of Theorem~\ref{thm:criterion}(1).

\section{Extension away from the physical ball}\label{sec:extension}
We now prove sufficiency in Theorems~\ref{thm:criterion}
and~\ref{thm:fixed}. We need the separation of
Section~\ref{sec:necessary} along entire trajectories.
To continue the retained coordinates backwards we use auxiliary
equations outside the physical ball. A retained diffusion rate
can exceed an omitted one, so simply removing the reactions could
destroy separation. We keep a linear correction on the band.

\subsection{Two reference evolutions}
We use $a_0$, the fast rates in \eqref{rates} and
$R<R_1<R_2<R_3<R_+$. We distinguish the following cases.

\hd{Local criterion}
Take $a_0$ strictly between $\limsup\eps\Lambda$ and $a_e$.
Assume the sufficient conditions on one band at the start of
Section~\ref{sec:oneband}, including \eqref{split}--\eqref{transverse}
for $C^0$ in \eqref{ref-matrix}. Enlarge $K$ if needed to bound
$\Lambda-\tau$.
Definition~\ref{def:test} allows $C^0=C_L$ after increasing $K$
to bound the correction. The reference generator on the band
is $C^0$, with center $\lambda$. The smallness needed of
$\nn{C^0-C_L}$ and of $R_+$ will be specified by estimates below.
We keep $a>a_0$ with fixed slack and take, for example,
$R_2=R_+/2$, $R_3=3R_+/4$.

\hd{Prescribed ball}
Under \eqref{margin-hyp} put $d=\gamma/2$. For fixed cuts
choose any $\theta_{\rm ref}\in[0,a_0]$ with
$\Delta(\bm n,\theta_{\rm ref})\ge\gamma$ and put
\[
 m(v)=\diag_i\av{M_i(x,v(x),\theta)},\qquad
 m_*=\diag_i\av{M_i(x,0,\theta_{\rm ref})},\qquad
 \mathsf B=I_b m_* I_b .
\]
This keeps the auxiliary equation's linear correction fixed as
$\eps$ varies.
For a background $z$ in $B_{R_+}$ and scalar $0\le\chi\le1$
the reference generator on the band is
\begin{equation}\label{moving}
 C^0(t)=-\A|_{I_b}+\big[\chi m(z)+(1-\chi)m_*\big]|_{I_b},
\end{equation}
where $z,\chi$ may depend continuously on time. Choose $\lambda(t)$
as the midpoint of the two endpoints in \eqref{margin} using the
symmetric extrema of this mixture. Write $m_i^\chi$ for its
$i$th block. For fixed unit $u\in E_i$, $w\in E_j$, the difference
\[
 s_i e(n_i)-s_j n_j-u^{\mathsf T}m_i^\chi u+w^{\mathsf T}m_j^\chi w
\]
is affine in $\chi$ and at least $\gamma$ at $\chi=0$ and $\chi=1$.
Taking the minimum over $u,w,i,j$ gives the same lower bound
throughout the mixture. On $P_b$ the symmetric part of $C^0(t)+\lambda(t) I$
is at least $d I$ and on $Q_b$ it is at most $-d I$.
Here take $\mathsf R_+=P_b$, $\mathsf R_-=Q_b$ and $J_b$
equal to inclusion.

In both cases write $C^0(t)$ for the reference generator.
The projections are constant. The evolution $U_b(t,s)$ of
$C^0(t)+\lambda(t)I$ preserves their ranges, with
\begin{equation}\label{reference}
 |\lambda(t)-\Lambda|\le K,\qquad
 \nn{U_b(t,s)\mathsf R_\pm}\le K e^{-d|t-s|}
 \quad\text{for }\ \pm(t-s)\le0 .
\end{equation}
For \eqref{moving} this follows by differentiation of squared norms
and the endpoint bounds after Theorem~\ref{thm:fixed}.
Here and below we may increase $K$ by constants depending only on
the data. In the prescribed ball case it is independent of
$\gamma,\beta,\mu$. We use $C$ and $\cs$ as in
Section~\ref{sec:fixed}. Notice that $\gamma\le3\min_i s_i$
by the within-speed comparisons in \eqref{margin}.
In estimates before choosing the band,
$C$ may depend on $K$, whereas $\cs$ may also depend on accuracy
parameters fixed before $L$. All estimates are for $L$ sufficiently
large and then $\Lambda$ sufficiently large depending on $L$.
In particular $P_o$ consists of all modes below the band.

\subsection{Cutoff in order of increasing diffusion rate}
Fix $L_0<\Lambda-L$. We divide the slow modes into a low list
of diffusion rates $\le L_0$ and a high list of rates $>L_0$.
Within each list we take full diffusion eigenspaces in order of
increasing rate, grouping the entire band $I_b$ into one block.
Both $-\A$ and $\mathsf B$ preserve these blocks.
For the blocks $v_j$ in each list put $r_j^2=\sum_{i\le j}\nn{v_i}^2$.
Each list has its own radius $S_*$ beyond which the cutoff vanishes.

\begin{cons}\label{con:cut}
Multiply $v_j$ by $\chi_j=\chi(r_j)$, where $\chi$ is smooth,
nonincreasing, equal to $1$ up to $R_2$ and zero from $S_*$ on.
For the low list take $S_*=R_3$ and denote its output by $\ell$.
For the high list take $S_*=R_2 e^{1/\eta}$ with $0<\eta<1$,
using a fixed smooth cutoff of $\eta\log(r/R_2)$ with transition
on $[0,1]$. Denote the combined output by $\bar v=\mathcal C(v)$
and the band factor by $\chi_b$. In \eqref{moving} take
$z=\ell$, $\chi=\chi_b$.
\end{cons}

The following bounds adapt the initial-segment cutoff of
\cite[\S5.1]{LuFold}, \cite[\S5]{LuScalar} to diffusion rates.
In particular the derivative of the cutoff applied to the linear
generator is controlled two derivatives below the state norm.

\begin{lem}\label{lem:clip}
The map $\mathcal C$ is smooth on $H^4$, equals identity on
$B_{R_2}$ and satisfies, for $i=2,3,4$,
\begin{align}
 \nn\ell&\le R_3,\quad \nn{\bar v-\ell}\le R_2 e^{1/\eta},
                       \quad \nn{\bar v}\le\nn v,\label{clipval}\\
 \no{\D\mathcal C(v)Y}i&\le C\no Yi,\qquad
 \no{\D^2\mathcal C(v)[X,Y]}i\le C\nn X\no Yi,\label{clipder}\\
 \nn{(\D\mathcal C(v)-\chi_b I) I_b}&\le C\eta .\label{clipband}
\end{align}
The error in \eqref{clipband} has support at rates at least
$\Lambda-L$. For $L_s=-\A+\mathsf B$, the map
$\E(v)=\D\mathcal C(v)L_s v$ is $C^1:H^4\to H^2$, with
\begin{equation}\label{cliptime}
 \no{\E(v)}2\le C\min(\nn v,R_3+R_2 e^{1/\eta}),\qquad
 \no{\D\E(v)X}2\le C\nn X .
\end{equation}
Constants for second derivatives may depend on the chosen radii.
\end{lem}
\begin{proof}
Only a prefix of norm at most $S_*$ can contribute in each list.
This gives \eqref{clipval}. On transition rows, for $k\ge1$,
\begin{equation}\label{prefix}
 |\D^k\chi_j[X_1,\ldots,X_k]|
 \le C_k\eta' r_j^{-k}\prod_h\nn{(X_h)_{\le j}},\qquad
 \sum_{\rm transition}\frac{\nn{v_j}^2}{r_j^2}
 \le 1+2\log(S_*/R_2),
\end{equation}
where $\eta'=1$ on the low list and $\eta'=\eta$ on the high list.
The first bound follows from the radial derivative bounds
$|r^k\chi^{(k)}|\le C_k\eta'$. For the second, bound the first
summand by one and integrate $1/x$ over $[r_{j-1}^2,r_j^2]$
for each subsequent row.

In a derivative of $\chi_j v_j$, at most one input replaces $v_j$.
Without a replacement one sums squares by \eqref{prefix}, using
$(\eta')^2(1+2\log(S_*/R_2))\le C$. With a replacement one sums
the squares of the replacing blocks. For a weak input on a prefix,
$\nn{Y_{\le j}}\le C\omega_j^{(4-i)/2}\no Yi$, where $\omega_j$
is one plus the largest diffusion rate on the block. The output
weight cancels this factor, since all $1+|k|^2$ in the block are
comparable to $\omega_j$ for $\Lambda>2L$. These estimates prove
\eqref{clipder} and higher derivative bounds with one weak input.
Taylor's formula on finite sets of rows, with the estimates at
the next two orders uniform in the set, proves differentiability
in the indicated operator norms.

For a unit input supported on the band, the error in
\eqref{clipband} vanishes before the band index $j_b$. If
$r_{j_b}=0$ it vanishes on every row. Otherwise the error on row
$j\ge j_b$ has norm at most $C\eta r_{j_b}\nn{v_j}/r_j^2$.
The sum of $\nn{v_j}^2/r_j^4$ from $j_b$ on is at most
$2/r_{j_b}^2$, by integrating $1/x^2$ after the first row.
This proves \eqref{clipband}.
For $\E(v)$ we may restrict $v$ in $L_s v$ to the contributing
prefix in each list. This gives the first bound in \eqref{cliptime}.
To estimate $\D^2\mathcal C(v)[X,L_s v]$ we use
\[
 \nn{(L_s v)_{\le j}}\le C\omega_j r_j,\qquad
 \nn{(L_s v)_j}\le C\omega_j\nn{v_j}.
\]
These hold because $\mathsf B$ acts in one block. The $H^2$
output cancels $\omega_j$, so the same sums bound this term.
For $\D\mathcal C(v)L_s X$ we use \eqref{clipder} with $i=2$.
This proves the second bound in \eqref{cliptime}.
\end{proof}

\subsection{An invariant neighborhood of the branch}
The auxiliary equations are
\begin{equation}\label{aux}
 \begin{aligned}
 u_t&=D\Delta u+A u+\eps^{-1}f(x,u,\bar v),\\
 v_t&=L_s v+\mathcal H(u,v),\qquad
 \mathcal H(u,v)=g(x,u,\bar v)-\mathsf B\bar v .
 \end{aligned}
\end{equation}
For $\nn v\le R_2$ these are precisely \eqref{pde}.
The local semiflow and smoothing arguments of
Section~\ref{sec:heat} apply. For $j>4$ the cutoff is contractive
in value, and the row formula gives
$\no{\D\mathcal C(v)Y}j\le C_j(\no Yj+\no vj\nn Y)$.
Only fixed parameters are needed for smoothing.

Use the norm $|X|_*=|X|_{4,J_0,\ell}$ of Lemma~\ref{lem:energy}.
Given any small $\delta_0>0$ and fixed $\eta$, we can choose $Y$
large, then $J_0,L_0$ large, all before $L$, so that
\begin{equation}\label{tube}
 |u-h(\ell)|_*\le Y
\end{equation}
and the same tube of radius $Y/2$ are forward invariant. Their
sections at fixed $Pv$ are convex, since $\ell$ depends only on
$Pv$. Throughout the larger tube we have
\begin{equation}\label{tube-bounds}
 \begin{gathered}
 \no{u-h(\ell)}3+\no{\bar v-\ell}3\le\delta_0,\qquad
 \no u3+\no{\bar v}3+\no{\ell_t}2\le C,\\
 \nn u+\nn{\bar v}+\nn{\mathcal H(u,v)}
                   +\nn{\ell_t}+\no{\ell}6\le\cs .
 \end{gathered}
\end{equation}

To see the order of the choices, take $L_0\ge J_0$ sufficiently
large. Then
\[
 |\bar v-\ell|_{4,J_0}\le C R_2 e^{1/\eta},\qquad
 \no{\bar v-\ell}3\le C R_2 e^{1/\eta}/\sqrt{L_0}.
\]
All pointwise arguments near $(h(\ell),\ell)$ stay in a fixed
compact subset of the smooth domain, with $|\bar v(x)|<c_4R_+$.
By \eqref{branch}, integration of $f_v$ on the segment to $\bar v$
and \eqref{shiftprod}, $|f(x,h(\ell),\bar v)|_*$ has a bound
independent of $J_0,L_0$. Fix $Y$ so large that this is at most
$b_2Y/8$. Since $\no{u-h(\ell)}3\le CY/\sqrt{J_0}$, the first
estimate in \eqref{tube-bounds} follows by increasing $J_0,L_0$.
The unshifted $H^4$ bounds on $u,\bar v$ depend only on $Y,\eta$
and the fixed data. Applying \eqref{cliptime} on the low list
and using $\no{g(x,u,\bar v)}2\le C$ gives $\no{\ell_t}2\le C$.
The $H^4$ bound on $\ell_t$ and the $H^6$ bound on $\ell$ then
follow by the low frequency cutoff.

Apply Lemma~\ref{lem:energy} to $u-h(\ell)$ with reaction derivative
averaged on the $u$ segment at $\bar v$. By \eqref{tube-bounds},
the order-four shift $J_0$ can be taken large enough for this
estimate and for $f_u(x,u,\bar v)$ itself. The additional source
$\eps(D\Delta h(\ell)+A h(\ell)-h_v(\ell)\ell_t)$ has norm at
most $\eps\cs$. The resulting scalar inequality is
\begin{equation}\label{tube-ineq}
 \eps\frac{\di}{\di t}|u-h(\ell)|_*
 \le-b_2 |u-h(\ell)|_*+ b_2Y/4
\end{equation}
for small $\eps$. This proves both invariances from the interior,
and from the boundaries by continuous dependence, approximating
at fixed $v$. The bound on $\mathcal H$ and the bounded linear
correction in $L_s$ control $v$ on finite intervals. Thus the
auxiliary flow exists globally forwards in the tube. For later use,
the order-two and order-three estimates of Lemma~\ref{lem:energy}
in the tube require only a fixed shift independent of $\eta,\delta_0$,
by \eqref{tube-bounds}.

\subsection{The reaction seen by a band variation}
Evaluate $f_u,f_v,g_u,g_v$ at $(x,u,\bar v)$ along a trajectory
of \eqref{aux} in the tube \eqref{tube}. For a variation $(X,V)$ define
\begin{equation}\label{shear}
 b=I_b V,\quad o=I_o V,\qquad
 \K=\sum_i K_i(x,\ell,\theta)\Pi_i,\qquad Z=X-\chi_b\K b .
\end{equation}
The rate-dependent correction must be multiplied by the same
factor as the slow input. Write
\[
 \mathcal J=g_u X+g_v\D\mathcal C(v)V+\mathsf B(V-\D\mathcal C(v)V),
 \qquad V_t=-\A V+\mathcal J .
\]

\begin{lem}\label{lem:band}
For any sufficiently small $\delta>0$ the choices above can be
made so that
\begin{align}
 \nn{\mathcal J}&\le C |Z|_*+\cs\nn V,\label{boundJ}\\
 \nn{b_t-C^0(t)b}&\le \delta\nn b+C |Z|_*+\cs\nn o,\label{band-err}\\
 \eps Z_t&=\eps D\Delta Z+\eps A Z+f_u Z+\mathcal R,\qquad
 |\mathcal R|_*\le\delta\nn b+\cs\nn o+\eps\cs |Z|_* .
 \label{fast-err}
\end{align}
In the local case take $R_+$ and $\nn{C^0-C_L}$ sufficiently
small before fixing $L$. In the prescribed ball case take $b_0$
in Theorem~\ref{thm:fixed} sufficiently large. The constants
$\cs$ may be fixed before $L$, and $C$ is independent of $\delta$.
\end{lem}
\begin{proof}
Use \eqref{shiftprod} for $g_u Z$, increasing $J_0$ after $Y,\eta$
are fixed. For the remaining terms use \eqref{clipder} and the
algebra bound. This gives \eqref{boundJ}. On a band input we have
$|\K b|_*\le C\nn b$ by \eqref{highprod}. In the terms of
$\mathcal J$ acting on $b$, we replace $\D\mathcal C(v)b$ by
$\chi_b b$ and the derivatives at $(u,\bar v)$ by those at
$(h(\ell),\ell)$. The cost is bounded by
\[
 [C(\eta+\delta_0)+\cs/\sqrt\Lambda]\nn b .
\]
Indeed the error from \eqref{clipband} has high support, and
\eqref{highprod} applies also to the composite coefficient $g_u\K$.
The remaining compression on $b$ is
\[
 \chi_b I_b M(x,\ell,\theta)b+(1-\chi_b)\mathsf B b
                         +o_L(1)b
\]
by \eqref{sap} between different speeds. Locally, replacing $\ell$
by zero costs $C R_3$ in norm and the discrepancy from
\eqref{ref-matrix} then costs at most $\nn{C^0-C_L}$.
For \eqref{moving}, \eqref{sap} and the prescribed separation
within each speed give the mean with error at most
$C(1+b_0)^{-5/2}$. This proves \eqref{band-err}. In particular
the bound $C R_3$ used to choose the local radius has $C$
independent of that radius.

For the fast equation the exact remainder is
\begin{equation}\label{commute}
 \begin{split}
 \mathcal R={}&\chi_b f_u\K b+ f_v\D\mathcal C(v)V
      +\eps\chi_b\sum_i (D K_i-s_i K_i)\Delta b_i\\
 &+\eps\chi_b\big(D[\Delta,\K]b+A\K b-\K I_b\mathcal J\big)
      -\eps(\chi_b\K)_t b ,
 \end{split}
\end{equation}
where $b_i=\Pi_i b$. Replace $\Delta b_i$ by
$-(\Lambda/s_i)b_i$ at a cost $C\eps L\nn b$. The leading terms
on $b$ cancel at the branch by \eqref{response}. Replacing the
derivatives at $(u,\bar v)$ by those at $(h(\ell),\ell)$ costs
the same high-frequency error in $|\cdot|_*$. For the commutator use
$\no{\K}6+\nn{\K_t}\le\cs$ from \eqref{tube-bounds} and
$\nn{\nabla b}\le C\sqrt\Lambda\nn b$. The prefix for the band
on transition has $\nn{(L_s v)_{\le j_b}}\le C(\Lambda+L+1)r_{j_b}$,
so
\[
 \eps|\dot\chi_b|\le C\eta\eps(\Lambda+L+1)+\eps\cs .
\]
Thus the unabsorbed band errors in \eqref{commute} are bounded by
$[C(\eta+\delta_0)+\cs(\Lambda^{-1/2}+\eps L)]\nn b$.
This gives \eqref{fast-err} by taking $\eta,\delta_0$ small and
then $\Lambda$ sufficiently large for the fixed $L$.
\end{proof}

\section{Mixed boundary estimates and the invariant graph}\label{sec:construction}
The band subspace in \eqref{transverse} need not be orthogonal to
the complementary spectral subspace. We prescribe the retained
coordinates at the final time, and measure deviations from a
particular lift at the initial time. We use the estimates of
Lemma~\ref{lem:mixed} with both weights in \eqref{weights} to
obtain the graph derivative and the two factors in \eqref{domination}.

\subsection{Estimates on a finite interval}\label{sec:mixed}
On slow fields define the lift $J$ and the projections $\Psi,\Psi_b$ by
\[
 Jp=P_o p+J_b P_b p,\qquad
 \Psi=I-JP,\qquad \Psi_b=I-J_b P_b\quad\text{on the band}.
\]
Here and henceforth a band or exterior projection applied to a
full vector includes restriction to that part. Thus $PJ=I$,
$\ran\Psi=\ran Q$, and
\[
 \mathsf R_-\Psi_b=\mathsf R_-,\qquad
 \Psi_b\mathsf R_-=\Psi_b,\qquad
 \Psi V=Q_o o+\Psi_b b .
\]
On $[0,T]$ take either of the weights
\begin{equation}\label{weights}
 w_\pm(t)=\exp\int_0^t(\lambda(s)\pm\nu)\di s,\qquad
 \nu=\beta/2<d .
\end{equation}
For a variation $(X,V)$ put $M_*=\sup_{[0,T]} w(t)\nn{V(t)}$.
Figure~\ref{fig:mixed} shows how we use the data in \eqref{mixed}.
Since $P_b\mathsf R_- b(T)$ need not vanish, we subtract it from
$P_b b(T)$ before applying $J_b$. In the fast row the integral of the
initial transient is $O(\eps)$, even though the convolution
with the additional factor $\eps^{-1}$ has order one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth,font=\small,ink]
 \node[anchor=east] at (34,69) {\textbf{Initial data}};
 \node[anchor=west] at (36,64) {$t=0$};
 \node[anchor=east] at (82,64) {$t=T$};
 \node at (125,45) {\textbf{Band at time $T$}};
 \node[anchor=west] at (84,69) {\textbf{Terminal data}};
 \node[anchor=west] at (84,64) {$PV(T)$};
 \node[anchor=east] at (34,64) {$\Psi V(0),\ Z(0)$};
 \draw[ink!40,densely dotted,line width=.75pt]
    (36,60)--(36,0) (82,60)--(82,0);
 \draw[ink!35] (0,29.5)--(93,29.5);
 \tikzset{forward/.style={bluegreen,line width=1pt,-{Stealth[length=2.6mm]}},
          backward/.style={rust,line width=1pt,dash pattern=on 5pt off 2.5pt,-{Stealth[length=2.6mm]}}}
 \draw[backward] (82,55)--(36,55);
 \node[right] at (83,55) {$P_o o(T)$};
 \node[left] at (35,45) {$Q_o o(0)$};
 \draw[forward] (36,45)--(82,45);
 \node[left] at (35,35) {$Z(0)$};
 \draw[forward] (36,35)--(82,35);
 \node[left] at (35,22) {$\mathsf R_-\Psi_b b(0)$};
 \draw[forward] (36,22)--(82,22);
 \node[below] at (58.5,21.6) {$\mathsf R_-b$};
 \draw[backward] (82,5)--(36,5);
 \node[below] at (58.5,4.6) {$\mathsf R_+b$};
 \foreach \y in {55,45}
   \node[above] at (59,\y+.08) {$O(L^{-1})$};
 \node[above] at (59,35.08) {$O(\eps)$};
 \foreach \y in {22,5}
   \node[above] at (59,\y+.08) {$O((d-\nu)^{-1})$};
 \node[anchor=west] at (108,34) {$P_b b(T)$};
 \node[anchor=west] at (106,22) {$-\,P_b\mathsf R_- b(T)$};
 \draw[violet,densely dotted,line width=1pt] (83.5,22)--(104.5,22);
 \draw[ink,line width=.7pt] (106,17)--(145,17);
 \node at (125,12) {$P_b\mathsf R_+ b(T)$};
 \draw[violet,-{Stealth[length=2.1mm]},line width=.95pt] (112,12)--(104,5)--(84,5);
 \node[violet,above] at (95,5.4) {$J_b$};
 \foreach \x/\y in {82/55,36/45,36/35,36/22,105/34}
   \fill[ink] (\x,\y) circle[radius=2.5pt];
 \draw[violet,fill=white,line width=1.05pt] (80.65,3.65) rectangle (83.35,6.35);
\end{tikzpicture}
\caption{Schematic integration directions and weighted kernel
integral bounds in Lemma~\ref{lem:mixed}. Dots mark given data
and the square the recovered $\mathsf R_+ b(T)$.}\label{fig:mixed}
\end{figure}

\begin{lem}\label{lem:mixed}
Given any small $\xi>0$, we may choose the accuracies in
Lemma~\ref{lem:band}, then $L$ and the remaining thresholds, so
that uniformly in $T$, for $w=w_\pm$,
\begin{align}
 M_*&\le C\big(w(T)\nn{PV(T)}+\nn{\Psi V(0)}\big)
                               +\eps\cs |Z(0)|_*,\label{mixed}\\
 \sup_t w(t)\nn{\Psi V(t)}
 &\le C\nn{\Psi V(0)}+\xi M_*+\eps\cs |Z(0)|_*,\label{vert}\\
 w(t)|Z(t)|_*&\le e^{-ct/\eps}|Z(0)|_*+\cs M_* .
 \label{transient}
\end{align}
Here $C,c>0$ do not depend on $\xi$ or $d-\nu$.
\end{lem}
\begin{proof}
We first estimate the exterior slow modes and the fast variable.
Their end transients have small integrals even when their suprema
cannot be absorbed. Write $O(t)=w(t)\nn{o(t)}$,
$N(t)=w(t)|Z(t)|_*$, and set
\[
 (D_\eps O)(t)=\eps^{-1}\int_0^t e^{-c(t-s)/\eps} O(s)\di s.
\]
By \eqref{fast-energy}, \eqref{rates} and \eqref{fast-err},
after absorbing the weight and $\eps\cs$ terms,
\begin{equation}\label{Nz}
 N(t)\le e^{-ct/\eps}|Z(0)|_*+C\delta M_*+\cs D_\eps O(t).
\end{equation}
As $O\le M_*$ this proves \eqref{transient}. Integrate the slow
equation forward on $Q_o$, backward on $P_o$. With $k=L/2$,
\begin{equation}\label{outer}
 \begin{split}
 O(t)\le{}& e^{-kt}\nn{Q_o o(0)}
             +e^{-k(T-t)}w(T)\nn{P_o o(T)}\\
 &+\int_0^T e^{-k|t-s|}(C N(s)+\cs M_*)\di s .
 \end{split}
\end{equation}
By \eqref{transient} the second line is at most
$(\cs/L)M_*+C\eps |Z(0)|_*$.

Set $a'=d-\nu>0$ and
$E(t)=w(t)\nn{b_t-C^0(t)b}$. By \eqref{band-err},
\eqref{Nz} and \eqref{outer},
\begin{equation}\label{bandint}
 \sup_t\int_0^T e^{-a'|t-s|}E(s)\di s
 \le \left(\frac{C\delta}{a'}+\frac{\cs}L\right)M_*
                          +\eps\cs |Z(0)|_* .
\end{equation}
Indeed the first line of \eqref{outer} has integral at most
$2 M_*/k$, and $D_\eps$ is bounded by $1/c$ on both $L^1$
and $L^\infty$. For the constant errors use the kernel integral
$2/a'$, allowing $\cs$ to depend on $a'$.

Now $w b$ solves the reference equation shifted by $\lambda\pm\nu$
with a forcing of norm $E(t)$. Since $\mathsf R_-\Psi_b=\mathsf R_-$,
\eqref{reference} bounds $w(t)\nn{\mathsf R_- b(t)}$ by
\[
 K\nn{\Psi_b b(0)}+K\int_0^t e^{-a'(t-s)}E(s)\di s .
\]
For the $\mathsf R_+$ part we subtract the physical projection of
the forward component at $T$ before integrating backwards, using
\[
 \mathsf R_+ b(T)=J_b\big(P_b b(T)-P_b\mathsf R_- b(T)\big).
\]
We thus bound $\sup w\nn b$ by $C$ times the sum of the two slow
data norms in \eqref{mixed} and the left side of \eqref{bandint}.
For $\Psi_b b$ only the forward estimate is needed. For $Q_o o$
use just the first initial term and the integral in \eqref{outer}.
This gives \eqref{vert} and, by absorption, \eqref{mixed} on
choosing $\delta$ small first, then $L$ large compared with the
resulting constants. The coefficient of the data after absorption
depends only on $K$ and the fixed bounds. The factor $1/a'$ enters
the smallness choices and $\cs$ only.
\end{proof}

We record how a vertical perturbation can be treated while fixing
the final coordinates. Write $W=(X,V)$ and $\pi W=PV$. For a
graph lift $D_p$ of tangent vectors, assume
\begin{equation}\label{narrow}
 \pi D_p=I,\qquad
 \nn{\Psi(D_p)_v}\le\kappa,\qquad \nn{D_p}\le D_* ,
\end{equation}
where $(D_p)_v$ is the slow row. If
$W(0)=D_p h+e$, $\pi e=0$, then $\nn h\le M_*$ and
\[
 \nn{\Psi V(0)}\le\kappa M_*+\nn e,\qquad
 |Z(0)|_*\le\cs(D_* M_*+\nn e).
\]
For small fixed $\kappa$ and then sufficiently small $\eps$
depending also on $D_*$, \eqref{mixed} therefore gives
\begin{equation}\label{tangent-mixed}
 M_*\le C\big(w(T)\nn{\pi W(T)}+\nn e\big).
\end{equation}
If $\pi W(T)=0$, \eqref{transient} gives in addition
$\sup w\nn W\le\cs(1+D_*)\nn e$. In particular the projected
derivative of the time-$T$ map on such a graph is injective.

\subsection{Images of an initial graph}\label{sec:images}
Start with $\Gamma^0(p)=(h(\ell(p)),Jp)$ for all $p\in\ran P$.
Its image under \eqref{aux} at every $T\ge0$ is a $C^1$ graph
$\Gamma^T$ over the entire base. In fact the map to the terminal coordinates is
a local diffeomorphism by \eqref{tangent-mixed} with the initial
lift $\D\Gamma^0$. It differs from $P e^{T L_s}J$ by a bounded
function of $p$ for fixed $T$, by \eqref{tube-bounds}.
The linear map is invertible since $L_s$ preserves $\ran J$
and acts there in finite dimension. Thus the map is proper.
A proper local diffeomorphism here is a diffeomorphism. Its image
is open and closed, and compactness of the preimages of compact
sets gives finitely many local inverse sheets over a small ball
at each point. The base is simply connected and the domain
connected, so the covering has one sheet.

Writing $\Gamma^T=(U^T,Jp+\widetilde q^T)$, $P\widetilde q^T=0$, one has
\begin{equation}\label{stage-est}
 \nn{U^T}\le\cs,\quad \nn{\widetilde q^T}\le\cs/\Lambda,\qquad
 \nn{\D U^T}\le\cs,\quad \nn{\D \widetilde q^T}\le\kappa .
\end{equation}
Here $\kappa$ may be prescribed arbitrarily small. Invariance of
the tube of radius $Y/2$ gives the bound on $U^T$. To estimate
$\widetilde q^T$ we use $\Psi e^{tL_s}J=0$. On the exterior omitted
space we have decay at least $\Lambda+L$. On the band,
$\nn{\Psi_b e^{t L_s}|_{I_b}}\le C e^{-(\Lambda-C)t}$
by \eqref{split} for the local criterion, or by \eqref{moving}
at $\chi=0$ on the prescribed ball. Applying $\Psi$ to the slow
integral thus gives the bound on $\widetilde q^T$. For the derivatives,
\eqref{tangent-mixed} with $e=0$ gives
$M_*\le C w(T)\nn{\pi W(T)}$ and
$|Z(0)|_*\le\cs M_*$. Now use \eqref{transient} and \eqref{vert}
with $\Psi V(0)=0$, taking $\xi$ small enough for the requested
$\kappa$, then $\eps$ small enough. This also fixes $D_*$
in \eqref{narrow} for every stage and their convex combinations.
We may decrease the upper bound on $\eps$ again for this $D_*$.
For \eqref{slopes} take $\kappa\le\mu$.

To prove convergence as $T\to\infty$, we interpolate linearly at
fixed $p$ between $\Gamma^0$ and any $\Gamma^s$, $s\ge0$.
These graphs lie in the half tube and satisfy
\eqref{narrow}. The properness argument applies since their
vertical differences are bounded. Flow them for time $T$ and
differentiate with respect to the interpolation parameter at
fixed terminal projection, using the inverse function theorem.
The initial variation is the sum of a lifted base increment and
a vertical vector $e$ equal to $\Gamma^s-\Gamma^0$ at the current
starting coordinate. Hence $\nn e\le\cs$. By
\eqref{tangent-mixed} and \eqref{transient}, integration in the
parameter gives
\[
 \sup_p\nn{\Gamma^{T+s}(p)-\Gamma^T(p)}
             \le\cs e^{-(\Lambda-C)T}.
\]
The limiting graph $\Gamma=(U,Jp+\widetilde q)$ is Lipschitz, lies in the
half tube and contains zero. It is forward invariant for
\eqref{aux} by continuous dependence. The projected vector field
on it is globally Lipschitz for fixed parameters, by the uniform
slope bounds and smooth substitution on bounded sets of arguments.
Here one may extend pointwise functions smoothly from a compact
subset of their domain when estimating differences. Thus the base
flow exists also backwards, giving a complete history on the graph
through each point.

\subsection{Differentiability in the current coordinates}
Fix the parameters and put the terminal time at zero. Take
$T_i\to\infty$, $p_i\to p$ and a fixed terminal increment $h$.
The trajectories ending at $\Gamma^{T_i}(p_i)$ and starting on
$\Gamma^0$ at $-T_i$ converge on compact past intervals to the
complete trajectory through $\Gamma(p)$. Indeed at $-T_i\le s\le0$
the states lie on $\Gamma^{T_i+s}$. On each compact past interval
the assertion follows from uniform convergence of these graphs and
their common Lipschitz bound in the backward projected equations.

The corresponding tangent variations satisfy for $-T_i\le s\le0$
\begin{equation}\label{back}
 \begin{split}
 \nn{PV(s)}&\le C\exp\left(\int_s^0(\lambda(t)-\nu)\di t\right)\nn h,\\
 \nn{W(s)}&\le\cs\nn{PV(s)} .
 \end{split}
\end{equation}
These follow from \eqref{tangent-mixed} with $w_-$ starting at $s$
and from \eqref{stage-est}. On compact past intervals the variations
are precompact in continuous $H^4$ paths. Starting one unit earlier
gives a uniform $H^5$ bound by heat smoothing with bounded $H^4$
sources. The time derivatives are bounded in $H^2$, so interpolation
gives equicontinuity in $H^4$. Compact Sobolev embedding and diagonal
extraction give limiting variations on the limiting trajectory, by
the integral equations. They have terminal projection $h$ and satisfy
\eqref{back}, since $\lambda$ depends continuously on the trajectory.

Two such limits differ by a variation with zero terminal projection.
Apply \eqref{mixed} and \eqref{transient} on $[s,0]$ with $w_+$,
using \eqref{back} at $s$. Its terminal norm is bounded by
$\cs e^{2\nu s}\nn h$, which tends to zero as $s\to-\infty$.
Thus the derivative limit is unique even for varying terminal points.
Applying this argument to a basis gives locally uniform convergence
of $\D\Gamma^T$ to a continuous map. Indeed along any convergent
sequence of points one may approximate the pointwise derivative
limits within $1/i$ by stages $T_i\ge i$. The same uniqueness
then gives continuity, and compactness gives uniform convergence
on compact sets. Integrating along base segments proves that
$\Gamma$ is $C^1$. Both \eqref{stage-est} and \eqref{back} hold
on the limiting graph. Its points are smooth in space by smoothing
from the past.

For the prescribed ball, the same argument gives joint $C^1$
regularity in $(p,\eps)$ with one additional source term.
We work on a compact interval of admissible positive $\eps$ for fixed
cuts, using the same $\mathsf B$ and the same $\Gamma^0$ throughout.
Each finite-time
graph is jointly $C^1$ by differentiation of the integral equation
and the inverse function theorem. For a parameter increment $\zeta$
the equation for $\eps Z_t$ has the additional source
$-\eps^{-1}f(x,u,\bar v)\zeta$, since the change
\eqref{shear} is applied to the total variation at the given
trajectory. Its weighted supremum on $[-T,0]$ with $w_-$
normalized to one at zero is at most $C_I|\zeta|$, where $C_I$
may depend on the cuts and the compact interval. Thus \eqref{Nz}
has an additional term $C_I|\zeta|$, and \eqref{outer},
\eqref{bandint} and \eqref{mixed} acquire at most $C_I|\zeta|$
by the integrable kernels there. This leaves all absorption
coefficients unchanged. The initial lift has zero parameter
derivative. Hence the full variation at $s$ is bounded by
$C_I(\nn h+|\zeta|)$ times the exponential in \eqref{back}.
The compactness argument applies also to converging parameters,
since the bound $\sup_p\nn{\Gamma^{T+\sigma}(p)-\Gamma^T(p)}
\le\cs e^{-(\Lambda-C)T}$ for $\sigma\ge0$ in Section~\ref{sec:images}
is uniform on the parameter interval. Differences of limits at the same
parameter solve the homogeneous equation, so
the $w_+$ argument again gives uniqueness. No derivative across
a change of projection is asserted.

\section{Uniform estimates and restriction to the PDE}\label{sec:uniform}
The bounds in \eqref{stage-est} still involve the high cutoff
radius. We remove this dependence on physical data by estimating
a product of a state and a tangent variation along past trajectories.
Two top-order bounds would cost twice the retained rate. We use
three derivatives on one factor and separate a small fraction of
the diffusion spectrum, adapting the estimates of
\cite[\S8]{LuScalar}.

\subsection{Backward growth at two orders}
Consider any complete graph history and a tangent variation with
$\nn{PV(0)}=1$. Write
\[
 P_0=1+\nn{p(0)},\quad E_r=e^{(\Lambda+C)r},\quad
 H_r=e^{\sigma_0\Lambda r},\quad B_r'=1+\nn{u(-r)}+\nn{\bar v(-r)}
 \qquad(r\ge0).
\]
We choose the fixed constant in $E_r$ to dominate all the
bounded shifts of $\Lambda$ in \eqref{back} and in the following
base estimate. We claim
\begin{align}
 1+\nn{p(-r)}+\nn{v(-r)}&\le C P_0 E_r,\qquad
 B_r'\le\min(\cs,C P_0 E_r),\label{past}\\
 \nn{V(-r)}&\le C E_r,\qquad
 \no{V(-r)}3+\no{X(-r)}3\le C H_r+(\cs/\sqrt\Lambda) E_r .
 \label{pastder}
\end{align}
In the equation for $p$ the linear part on $\ran J$, in base
coordinates, is $-\A|_P+P\mathsf B J$. The remaining source
$P\mathsf B \widetilde q(p)+P\mathcal H(u,v)$ is bounded by $\cs$,
where $\widetilde q(p)=\Psi v$ is the vertical remainder in
Section~\ref{sec:construction}. Thus
$\nn{p(-r)}\le E_r(\nn{p(0)}+\cs/\Lambda)$.
Increase the threshold so that $\cs/\Lambda\le1$.
Then \eqref{stage-est} and \eqref{clipval} bound $v,\bar v$.
Differentiate the fast equation four times in space. After keeping
$f_u\partial^\alpha u$ in $\eps\partial_t\partial^\alpha u$,
the remaining reaction source has $L^2$ norm at most
$C(1+\nn{\bar v})$ by \eqref{tame} and \eqref{tube-bounds}.
Commutators with $\eps A$ use the $H^3$ bound on $u$.
Lemma~\ref{lem:energy} at order zero with $z=\ell$ now gives
\eqref{past} by integration from $-\infty$, since $u$ is provisionally
bounded by $\cs$ and $\eps(\Lambda+C)<b_1$.

For \eqref{pastder}, \eqref{back} and the bound on $\D\widetilde q$
in \eqref{stage-est} give $\nn{V(-r)}\le C E_r$. On rates above
$\sigma_0\Lambda$ this gives $C E_r/\sqrt\Lambda$ in $H^3$.
On rates at most $\sigma_0\Lambda$ we integrate $V_t=-\A V+\mathcal J$
backwards from zero using $\nn{\mathcal J(-s)}\le\cs E_s$
by \eqref{boundJ} and \eqref{stage-est}. The result is bounded by
\[
 C H_r+\cs\int_0^r e^{\sigma_0\Lambda(r-s)} E_s\di s
 \le C H_r+(\cs/\Lambda) E_r .
\]
At order three the fast variation has source
$f_v\D\mathcal C(v)V$ in scaled time with norm at most $C\no V3$.
Lemma~\ref{lem:energy} with a fixed shift and the provisional
bound $\nn{X(-r)}\le\cs E_r$ allow integration from $-\infty$
and give the other estimate in \eqref{pastder}.

In particular, for any $0\le B(r)\le\min(\cs,C P_0 E_r)$,
\begin{equation}\label{product}
 B(r)(\no{X(-r)}3+\no{V(-r)}3)\le C P_0 E_r H_r,\qquad
 \int_0^\infty e^{-b_1r/\eps}E_r H_r\di r\le C\eps .
\end{equation}
In \eqref{pastder} we multiply $C H_r$ by $C P_0 E_r$ and
$(\cs/\sqrt\Lambda)E_r$ by $\cs$, increasing the threshold until
$\cs^2/\sqrt\Lambda\le1$. The integral bound follows from
$(1+\sigma_0)a_0<b_1$ in \eqref{rates}. After four derivatives of the fast variation
equation the source in scaled time, apart from the terms acting
on $\partial^\alpha X$ in \eqref{fastlin}, is bounded in $L^2$ by
\[
 C\big(\nn V+B_r'(\no X3+\no V3)\big)
\]
at $-r$. Indeed \eqref{comm} applies to $f_u,f_v$, whose $H^4$
bounds are $C B_r'$ by \eqref{tame}, and \eqref{clipder} controls
$\D\mathcal C(v)V$ at both orders. Using \eqref{product} in
Lemma~\ref{lem:energy} at order zero yields
\begin{equation}\label{uniformslope}
 \nn{\D U(p)}\le C(1+\nn p)
\end{equation}
on the entire auxiliary graph.

\subsection{Defect from the critical branch}\label{sec:defect}
Set $w=u-h(\bar v)$ on the graph. Then
\begin{equation}\label{defeq}
 \begin{aligned}
 w_t&=D\Delta w+\eps^{-1} f(x,u,\bar v)+J_h,\\
 J_h&=D\Delta h(\bar v)+A u-h_v(\bar v)\bar v_t,\qquad
 \bar v_t=\E(v)+\D\mathcal C(v)\mathcal H(u,v).
 \end{aligned}
\end{equation}
By \eqref{cliptime}, \eqref{tame} and \eqref{past},
$\no{\bar v_t(-r)}2+\no{J_h(-r)}2\le\min(\cs,C P_0 E_r)$.
Write the reaction as the average of $f_u$ on the segment from
$h(\bar v)$ to $u$, applied to $w$. Lemma~\ref{lem:energy}
at order two with a fixed shift and reference $\ell$ gives
\begin{equation}\label{w-est}
 \no{w(-r)}2\le\eps\min(\cs,C P_0 E_r).
\end{equation}
Here we set $A=0$ in the lemma since $A u$ is included in $J_h$.

Write $\delta$ for the variation with unit terminal base increment,
and $\bar V=\D\mathcal C(v)V$. Differentiating \eqref{defeq} gives
\[
 (\delta w)_t=D\Delta\delta w+\eps^{-1}f_u\,\delta w
       +\eps^{-1}\big(f_u h_v(\bar v)+f_v\big)\bar V+\delta J_h.
\]
Differentiating \eqref{branch} shows that $f_u h_v(\bar v)+f_v$
vanishes at $u=h(\bar v)$. Its $H^2$ norm is therefore at most
$C\no w2$ by smooth substitution. In the equation for
$\eps(\delta w)_t$, \eqref{w-est} and \eqref{product} give
$\no{(f_u h_v(\bar v)+f_v)\bar V}2\le C\eps P_0 E_r H_r$
at $-r$. To bound $\eps\delta J_h$ at the same time we use
\[
 \begin{aligned}
 \no{\delta\bar v_t}2
   &\le C(\nn V+\no X3),\\
 \nn{h_v(\bar v)\bar V}
   &\le C\big(\nn V+B_r'\no V3\big),\\
 \no{h_{vv}(\bar v)[\bar V,\bar v_t]}2
   &\le\min(\cs,C P_0 E_r)\no V3 .
 \end{aligned}
\]
The first follows by differentiating \eqref{defeq} using
\eqref{clipder} and \eqref{cliptime}, since $\mathcal H$ is
bounded in $H^2$ and $\mathsf B$ acts boundedly at this order.
The second follows by \eqref{comm} and the third by the algebra
estimate. Together with $\no{A X}2\le C\no X3$ and \eqref{product}
these give $\no{\eps\delta J_h}2\le C\eps P_0 E_r H_r$.
Using $\no{\delta w(-r)}2\le\cs E_r$, we integrate from the past
as for \eqref{w-est}. The factor $\eps^{-1}$ in the convolution
cancels the $\eps$ in the source bounds, so \eqref{product} gives
\begin{equation}\label{dw-est}
 \no{\delta w(0)}2\le C\eps P_0 .
\end{equation}
For a global estimate use the bounds $\cs$ on the arguments
of the reactions and $\cs E_r$ on their variations throughout
this calculation. This gives $\no{\delta w(0)}2\le\eps\cs$
for every terminal base point.

\subsection{The physical chart}\label{sec:chart}
For Theorem~\ref{thm:fixed}, $J$ is inclusion. In the local case
choose $R<R_1$ sufficiently small that $\nn J R_1<R_2$ with
uniform slack. Since $\nn{\widetilde q(p)}\le\cs/\Lambda$, the graph for
$\nn p\le R_1$ lies in $\nn v<R_2$ with fixed slack.
Thus \eqref{aux} agrees with \eqref{pde} near each such point,
including the variational equations. The projected equation is
\eqref{reduced} and local invariance follows. With
$q(p)=(J-I)p+\widetilde q(p)$ we obtain the slope estimates by
\eqref{stage-est} and \eqref{uniformslope}. Equations
\eqref{w-est} and \eqref{dw-est} give the first bound in
\eqref{graph-limit}. In $H^2$ both $q$ on the chart and $Q$
on $B_{R_1}$ have values and derivatives bounded by $C/\Lambda$
by \eqref{weak-tail}. Smooth substitution and the chain rule in
$H^2$ give the second bound. These estimates hold on the larger
chart of radius $R_1$.

To prove the backward uniqueness assertion of Theorem~\ref{thm:quant},
we compare a solution meeting the graph with the graph solution
through the meeting point. Their difference $z$ on a short preceding
interval satisfies
$z_t=-L' z+b'$ with $L'=-\diag(D\Delta,S\Delta)$ self-adjoint
on $\X$ and $\nn{b'}\le C_\eps\nn z$. At positive times while
$z\ne0$, put $\rho=(L'z,z)/\nn z^2$. By smoothing,
\[
 \dot\rho=\frac{-2\nn{(L'-\rho)z}^2+2((L'-\rho)z,b')}{\nn z^2}
     \le C_\eps^2,\qquad
 (\log\nn z)'\ge-\rho-C_\eps .
\]
Starting from any intermediate nonzero value these inequalities
exclude a first zero in finite time. This proves coincidence on
the short interval and, by continuation, on the preceding connected
interval in the chart.

\section{Normal domination and tracking by one orbit}\label{sec:dynamics}
The two weights in \eqref{weights} now give a relative rate
along graph trajectories. We then estimate the two errors in
Figure~\ref{fig:tracking}. The initial point may
lie outside \eqref{tube}, whose thickness in $H^4$ depends on
the construction. We first prove a vertical estimate in a fixed
physical neighborhood.

\subsection{The tangent and quotient bounds}
Along a graph trajectory set $L_\pm(t)=\int_0^t(\lambda(s)\pm\nu)\di s$.
Then $L_+(t)-L_-(t)=\beta t$. By \eqref{back} and the physical
slope bounds, $\nn{T(t)^{-1}}\le C e^{L_-(t)}$.

For the quotient estimate choose any representative of the initial
class. Subtract the tangent lift of the representative's base
component. Since this subtraction is a uniformly bounded projection,
the vertical representative $e$ has norm at most $C$ times the
quotient norm. By invertibility of the projected tangent evolution
we can add to $e$ a unique initial tangent vector so that
$\pi W(t)=0$ at the terminal time.
Applying \eqref{tangent-mixed} with $w_+$ gives
\[
 \nn{V(s)}\le C e^{-L_+(s)}\nn e\quad(0\le s\le t),
 \qquad \nn{X(0)}\le C\nn e .
\]
For $X$ we can now apply Lemma~\ref{lem:energy} directly at order
four with a fixed shift, reference $v$ and source $f_v V$ in
scaled time. Indeed the physical $H^4$ bounds are uniform,
$\no{v_t}2\le C$ and \eqref{graph-limit} gives the required
pointwise closeness to the branch. Since
$\eps(\lambda+\nu)\le a_0+C\eps<b_1$, integration gives
$\nn{X(t)}\le C e^{-L_+(t)}\nn e$. Hence
\begin{equation}\label{two-rates}
 \nn{N(t)}\le C e^{-L_+(t)},\qquad
 \nn{N(t)}\,\nn{T(t)^{-1}}\le C e^{-2\nu t}.
\end{equation}
This proves Theorem~\ref{thm:fixed} and the existence and
domination assertions of Theorem~\ref{thm:criterion}(2), including
the sufficient condition at the start of Section~\ref{sec:oneband}.

\subsection{Vertical approach to the graph}
For a solution as in Theorem~\ref{thm:quant}(1), let $p=Pv$,
$w=u-U(p)$ and $z=Qv-q(p)$. Write $\delta g$ for
$g(x,u,v)-g(x,U(p),p+q(p))$, and
similarly for $f$. Invariance gives
\[
 \begin{aligned}
 w_t&=D\Delta w+A w+\eps^{-1}\delta f-\D U(p)P\delta g,\\
 z_t&=-\A z+(Q-\D q(p)P)\delta g .
 \end{aligned}
\]
For $E=\nn{(w,z)}$ sufficiently small the arguments along the
segments in each variable lie in a fixed smooth domain,
$\nn v<R_2$, $\no{v_t}2\le C$ and $\nn{\delta g}\le C E$.
Indeed the physical bounds and \eqref{graph-limit} give
\[
 \no{U(p)+s w-h(p+q(p)+s' z)}\infty\le C(\eps+E)
 \qquad(0\le s,s'\le1).
\]
In particular the averaged derivative of $f$ on the $u$ segment
at $v$ is close to $F(x,v)$ in supremum norm. Use
Lemma~\ref{lem:energy} with a fixed shift and reference $v$,
and balance on $Q$. For $W_0=|w|_{4,J_0,v}$ and $Z_0=\nn z$
we obtain, in the sense of integrated inequalities,
\begin{equation}\label{vertical}
 \frac{\di W_0}{\di t}\le-\frac{b_1}\eps W_0+\frac C\eps Z_0,
 \qquad \frac{\di Z_0}{\di t}\le-(\Lambda-C) Z_0+C W_0.
\end{equation}
Here the slack $b_2-b_1$ absorbs bounded terms in the first row.
For $\alpha=\Lambda-C_0$ denote the suprema of
$e^{\alpha t}W_0,e^{\alpha t}Z_0$ on the interval by
$\widehat W,\widehat Z$. Then
\[
 \widehat W\le W_0(0)+\frac C{b_1-a_0}\widehat Z,\qquad
 \widehat Z\le Z_0(0)+\frac C{C_0-C}\widehat W .
\]
Choosing $C_0$ large proves by continuation that
$E(t)\le C e^{-\alpha t}E(0)$ up to exit of the projected orbit
for sufficiently small $E(0)$. This part uses only invariance,
the uniform graph estimates, balance and the fast bound.

\subsection{Adjustment of the initial coordinates}
For $1<T<\infty$, the vertical displacement $e=(w(1),z(1))$
has norm at most $C e^{-\alpha}E(0)$. Thus the translates
$\Gamma(p)+s e$, $0\le s\le1$, lie inside \eqref{tube} for
all $p$ after increasing the threshold on $\Lambda$. In fact
$\Gamma$ lies in the tube of radius $Y/2$, $\ell$ is unchanged
since the translation preserves $Pv$, and
$\cs e^{-\alpha}$ can be made arbitrarily small. Each translate
satisfies \eqref{narrow}. As in Section~\ref{sec:images},
propagate the translates by \eqref{aux} from time one with fixed
terminal projection $p(T)$. Properness and
\eqref{tangent-mixed} give a unique starting coordinate depending
in a $C^1$ fashion on $s$.

At $s=1$ this is the given solution by the vertical bound and
$\nn v<R_2$. At $s=0$ we obtain a graph trajectory with base
$p_*(t)$. Integrate \eqref{tangent-mixed} for the derivative in
$s$ with zero terminal projection. Its constant for the slow row
is uniform even along the interpolating trajectories. We find
\[
 \nn{p_*(t)-p(t)}\le C e^{-(\Lambda-C)(t-1)}\nn e
               \le C e^{-(\Lambda-C)t} E(0)
                  \qquad(1\le t\le T).
\]
For small $E(0)$ this places $p_*$ in the physical chart with
a fixed interior margin.

For $T\le1$ take $p_*(T)=p(T)$. In either finite-time case let
$t_0=\min(1,T)$ and continue $p_*$ backwards by \eqref{reduced}
from $t_0$. The projected equation for $p$ differs by $P\delta g$.
On $0\le t\le t_0$, backward Gronwall and \eqref{vertical} give
\[
 \begin{split}
 \nn{p_*(t)-p(t)}
 &\le e^{(\Lambda+C)(t_0-t)}\nn{p_*(t_0)-p(t_0)}
       +C\int_t^{t_0} e^{(\Lambda+C)(s-t)} E(s)\di s\\
 &\le C e^{-(\Lambda-C)t} E(0).
 \end{split}
\]
Here $s\le1$, so the bounded shifts in the exponents give a
uniform factor. This excludes exit for $E(0)<e_r$ chosen in
terms of $R-r$ and the fixed bounds. The slope and vertical
estimates now prove \eqref{tracking} for finite $T$.

For $T=\infty$ we take increasing finite terminal times and a
converging subsequence of the initial tracking coordinates in the
fixed finite-dimensional base $\ran P$. The interior margin and continuous dependence give one
tracking orbit on the whole half-line.

\section{Finite-time accuracy with and without a graph}\label{sec:limits}
In \eqref{tracking} the comparison orbit lies on the graph.
We now compare the slow field of \eqref{pde} with the solution
of \eqref{critical-flow} from the same slow initial datum.
On finite intervals we obtain an $H^4$ error of order $\eps$
without a spectral cut. For Theorem~\ref{thm:quant}(3) we must
also account for the omitted initial modes.

\subsection{A comparison independent of spectral separation}
Let $\mathcal S_\eps(t)(u_0,v_0)=(u(t),v(t))$ be the local flow
of \eqref{pde}. In the next proposition $|\cdot|_{1,j}$ includes
the derivative in both initial fields, with the product $H^4$ norm.
The critical solution $v^0(t)=S_0(t)v_0$ depends only on $v_0$.

\begin{prop}\label{prop:free}
Assume \eqref{branch} and $a>0$. Fix $0<r<r'<R_+$,
$M_0<\infty$ and $0<T<\infty$. There are $\kappa_0,c,C>0$ such
that for all sufficiently small $\eps>0$ the following holds.
Suppose
\[
 v_0\in B_r,\quad \sup_{0\le t\le T}\nn{v^0(t)}\le r',
 \quad \nn{u_0}\le M_0,\quad \no{u_0-h(v_0)}2\le\kappa_0 .
\]
Then the full solution exists on $[0,T]$ and, for $w=u-h(v)$,
\begin{equation}\label{free}
 \begin{split}
 |v(t)-v^0(t)|_{1,4}&\le C\eps,\\
 |w(t)|_{1,2}&\le C(e^{-ct/\eps}+\eps),\qquad
 |w(t)|_{1,4}\le C\eps/(\eps+t).
 \end{split}
\end{equation}
\end{prop}

For example, Proposition~\ref{prop:free} applies near the equilibria
\eqref{axes} of Theorem~\ref{thm:sharp}, even when coupling rules out a graph
over the specified coordinates. There is a common positive time
of existence for \eqref{critical-flow} with $\nn{v^0}\le r'$
on $B_r$, by heat contraction and the bounded reaction on
$\overline B_{r'}$.

\begin{proof}
We first work on intervals starting at zero where $\nn v\le r''$
for fixed $r'<r''<R_+$, $\nn u\le M$ and $\no w2$ is sufficiently
small. In Step~3 we choose $M$ and close these restrictions.
We suppress $x$ in substitutions.

\stp{1}{Fast evolution and variations}
In \eqref{defeq} take $\bar v=v$ and write
\[
 \eps w_t=\eps D\Delta w+B_1 w+\eps J_h,\qquad
 B_1=\int_0^1 f_u(h(v)+s w,v)\di s .
\]
Both $B_1$ and $f_u(u,v)$ meet the pointwise tolerance in
Lemma~\ref{lem:energy} with reference $v$ if $\no w2$ is small.
We have $\no{v_t}2\le C_M$ and $\no{J_h}2\le C_M$.
The order-two bound first gives
\begin{equation}\label{bootstrap}
 \no{w(t)}2\le C_M(e^{-b_2t/\eps}\no{w(0)}2+\eps) .
\end{equation}
Here we take any fixed $0<a_0<a$ for \eqref{rates}.

For a variation $(X,V)$ with unit initial norm we have
$\nn X+\nn V\le C_M$ throughout these intervals. Indeed at order
four the fast estimate with $B'=f_u$ bounds $\nn{X(t)}$ by
$C_M(1+\sup_{s\le t}\nn{V(s)})$. The slow heat integral then
gives the assertion by Gronwall. Hence $B_1$ and its variations
are bounded in $H^4$. The equation for $\eps(\delta w)_t$ has
sources $(\delta B_1)w$ and $\eps\delta J_h$, with
$\no{\delta J_h}2\le C_M$. Convolving \eqref{bootstrap}
with the fast exponential gives the $H^2$ assertion of \eqref{free}
for any $0<c<b_2$.

\stp{2}{The initial layer in the slow equation}
For $y_t=-\A y+J'$ with fixed finite time horizon we use
\begin{equation}\label{heatest}
 \no y{L^\infty H^4}+\no y{L^2 H^5}
 \le C_T(\nn{y(0)}+\no{J'}{L^2 H^3}).
\end{equation}
Pair the equation with $y$ in $H^4$ on finite Fourier sums.
The diffusion form bounds $c\no y5^2-C\nn y^2$ from below
and the source pairing is at most $\no{J'}3\no y5$.
Young's inequality, Gronwall and passage to the limit give
\eqref{heatest}. For estimates in time-integrated norms we
fix one initial direction, taking the supremum only in the final
pointwise bounds. By \eqref{heatest}, $v,V$ are bounded in
$L^2 H^5$, hence $v_t,V_t$ in $L^2 H^3$. This bounds $J_h$ and
$\delta J_h$ in $L^2 H^3$, since one spatial derivative of
$h(v)$ and $h_v(v)V$ is bounded in $L^2 H^4$.

We split $w=w_i+w_f$ using the fast equation of Step~1 with
the given coefficient $B_1$. The solution $w_i$ has initial value
$w(0)$ and zero source, while $w_f$ has zero initial value and
source $\eps J_h$ in scaled time. We claim
\begin{equation}\label{two-sources}
 \nn{w_i(t)}+\nn{\delta w_i(t)}\le C_M e^{-ct/\eps},\qquad
 \no{w_f}{L^2 H^3}+\no{\delta w_f}{L^2 H^3}\le C_M\eps .
\end{equation}
For the first inequality use Lemma~\ref{lem:energy} at order four
and then the source $(\delta B_1)w_i$ for the variation, decreasing
$c$ if necessary. For the second use order three and the
$L^1$ norm $\eps/b_2$ of the kernel $e^{-b_2 t/\eps}$ on positive
times. The additional unscaled source
$\eps^{-1}(\delta B_1)w_f$ is then bounded in $L^2 H^3$, as needed
for the variation.

Set $g_0(v)=g(h(v),v)$. The error $g(u,v)-g_0(v)$ is the
averaged $g_u$ on the same segment times $w$. The multiplier
and its variation are bounded in $H^4$. For the part with $w_i$
we integrate in $L^1 H^4$ by heat contraction. For the part with
$w_f$ use \eqref{heatest}. Thus
\begin{equation}\label{integrated}
 \left|\int_0^t e^{-(t-s)\A}
       \big(g(u(s),v(s))-g_0(v(s))\big)\di s\right|_{1,4}
     \le C_M\eps .
\end{equation}
Gronwall in $H^4$ applied to the two slow integral equations gives
the bound for $v-v^0$ in \eqref{free}. For the variation of
$g_0(v)-g_0(v^0)$ we use
\[
 \D g_0(v)(V-V^0)+(\D g_0(v)-\D g_0(v^0))V^0 ,
 \qquad V^0=\delta v^0 ,
\]
where $V^0$ is uniformly bounded by the heat equation and Gronwall.
This argument avoids a nonintegrable two-derivative heat bound
at $s=t$.

\stp{3}{Continuation}
We choose $M$ independently of the constants $C_M$ in the
preceding estimates. First assume also $\no w3\le1$.
Then $\no u3+\no v4+\no{v_t}2\le C$ independently of $M$.
As in the proof of \eqref{past}, apply the order-zero estimate
to fourth derivatives of $u$. The reaction source apart from
$f_u\partial^\alpha u$ is bounded in $L^2$ by $C(1+\nn v)$
by \eqref{tame}. This gives $\nn u\le C(1+M_0)$ with $C$
independent of $M$, for a fixed sufficiently small pointwise
tolerance on $w$. Choose $M$ larger than twice this bound.
Now \eqref{bootstrap} and
$\no w3^2\le\no w2\nn w$ keep both smallness restrictions strict
for small $\kappa_0$ and then small $\eps$. Step~2 gives
$\nn{v-v^0}<r''-r'$. The initial restrictions and continuity,
followed by the continuation argument of Section~\ref{sec:heat},
therefore give existence and all the preceding bounds through $T$.

\stp{4}{Decay of the fast error at order four}
Heat smoothing from zero gives for $0<t\le T$
\[
 \no{v(t)}5+\no{V(t)}5\le C t^{-1/2},\qquad
 \no{u(t)}5+\no{X(t)}5\le C t^{-1/2}(1+t/\eps) .
\]
For each spatial derivative $\partial_i u$ use
Lemma~\ref{lem:energy} at order four on $[t/2,t]$ with
$B'=f_u$. The source in scaled time is
$\eps(\partial_i A)u+\partial_{x_i} f+f_v\partial_i v$,
where the partial derivative of $f$ is taken at fixed field
arguments. It is bounded by $C t^{-1/2}$ in $H^4$. Since
$(1+t/\eps)e^{-b_2 t/(2\eps)}\le C$, this gives
$\no{u(t)}5\le Ct^{-1/2}$. For $\partial_i X$ the extra terms
use derivatives of $f_u,f_v$ multiplied by $X,V$, with the same
bound by the estimate just proved. Hence $\no{X(t)}5\le Ct^{-1/2}$.
The slow sources are now bounded by $Ct^{-1/2}$ in $H^5$ on
$[t/2,t]$. Gaining one more derivative from $t/2$ gives
$\no{v(t)}6+\no{V(t)}6\le C/t$.
Consequently $\nn{J_h(s)}+\nn{\delta J_h(s)}\le C/t$ on
$[t/2,t]$, by differentiating the compositions twice.

For $t\ge\eps$ the order-four estimate from $t/2$ gives
$\nn{w(t)}\le C(e^{-b_2 t/(2\eps)}+\eps/t)$.
Together with the uniform bound for $t<\eps$ this gives the
last estimate in \eqref{free} for the value. In the variational
equation $\eps^{-1}(\delta B_1)w$ is then bounded by $C/t$ on
$[t/2,t]$, giving the same result for the derivative.
\end{proof}

\subsection{Projection and the free tail}
To prove Theorem~\ref{thm:quant}(3), work first on an interval
starting at zero where $p(t)=S_P(t)P v_0$ stays in the chart.
Put $(u,v)=\Gamma(p(t))$. The physical bounds used in Steps~1, 2
and~4 of the proof of Proposition~\ref{prop:free} hold here, including closeness
to the branch by \eqref{graph-limit}. The variations from $v_0$
are uniformly bounded in $H^4$ by the projected heat integral
equation, the slope bounds and Gronwall. Thus \eqref{integrated}
and the last bound in \eqref{free} apply to this solution,
with derivatives in $v_0$. The initial difference
$d_0=v(0)-v_0$ and its derivative are bounded in $H^4$ with
range in $\ran Q$. Hence
\[
 |e^{-t\A}d_0|_{1,4}\le C e^{-\tau t},\qquad
 |e^{-t\A}d_0|_{1,2}\le C/\Lambda .
\]
By \eqref{integrated}, the difference
$y(t)=v(t)-v^0(t)-e^{-t\A}d_0$ satisfies
\[
 |y(t)|_{1,4}\le C\eps+C\int_0^t(|y(s)|_{1,4}+e^{-\tau s})\di s .
\]
Since $\tau\ge\Lambda-C$, Gronwall's inequality gives
\begin{equation}\label{free-tail}
 |v(t)-v^0(t)-e^{-t\A}d_0|_{1,4}\le C\delta_\Lambda .
\end{equation}
Applying $P$ proves \eqref{projected}. In particular
$\nn{p(t)}\le r'+C\delta_\Lambda<R$ for large $\Lambda$,
so there is no exit before $T$.

In $H^2$ use \eqref{free-tail}, the tail estimate and
\eqref{graph-limit} evaluated at $p(t)$ to get
$|F_t|_{1,2}\le C\delta_\Lambda$. Interpolation with the
uniform bound at order four gives \eqref{flow-weak}.
In $H^4$ combine \eqref{free-tail} with the fast error from
Step~4 and smooth substitution in $h$. This proves \eqref{layer}.
All differentiated comparisons were on open domains about the
given orbits for fixed parameters. The upper bounds use only the
given orbit restrictions, as required.

\section{The error at the retained frequencies}\label{sec:sharpness}
For a retained input $p\in P B_R$ consider the fast defect
$U(p)-h(p+q(p))$. This compares the fast field with the branch at
the actual slow field, so there is no loss from missing initial modes.
We give a condition under which this defect is unavoidable, even
when $\eps\Lambda\to0$, and then approximate the fast field in $H^4$.
Write $\rho=\min(1,\eps\Lambda)$.

\subsection{An upper and a lower bound at the same scale}
For $0<r\le R<R_+$ consider the condition
\begin{equation}\label{active}
 (D-s_i I) h_v(x,v_*(x))|_{E_i}\not\equiv0
 \quad\text{for some }i\text{ and some }v_*\in B_r .
\end{equation}
Thus a slow direction can change the critical branch in a fast
component of different diffusivity. The upper estimates use the
graphs of Theorems~\ref{thm:criterion}(2) and~\ref{thm:fixed}.
For balanced cuts under \eqref{branch} and \eqref{active},
the lower bound \eqref{matched-lower} on $\Gamma(p)-\Gamma_0(p)$
holds for every continuous locally invariant graph. For
\eqref{defect-lower} on $U(p)-h(p+q(p))$ we assume in addition
a common $H^4$ bound on the graph values.

\begin{thm}\label{thm:loss}
Let $0\le\sigma\le2$.
\begin{enumerate}
\item In both constructions we have on $P B_R$
\begin{equation}\label{top}
 |U-h(p+q)|_{1,4-\sigma}\le C\rho\,\Lambda^{-\sigma/2}.
\end{equation}
For Theorem~\ref{thm:fixed} also
$|\Gamma-\Gamma_0|_{1,4-\sigma}\le C(\rho+\mu)\Lambda^{-\sigma/2}$
on matched inputs.
\item Suppose \eqref{branch} and \eqref{active} hold. For any
balanced cuts, all sufficiently large $\Lambda$ and $\eps>0$,
every continuous locally invariant graph on $P B_r$ satisfies
\begin{equation}\label{matched-lower}
 \sup_{p\in P B_r}\no{\Gamma(p)-\Gamma_0(p)}{4-\sigma}
                  \ge c\,\rho\,\Lambda^{-\sigma/2}.
\end{equation}
If in addition $\sup_{P B_r}\nn{\Gamma(p)}\le M$ for a fixed $M$,
then
\begin{equation}\label{defect-lower}
 \sup_{p\in P B_r}\no{U(p)-h(p+q(p))}{4-\sigma}
                  \ge c_M\,\rho\,\Lambda^{-\sigma/2}.
\end{equation}
The constants and thresholds may depend on $r$ and the balance
bound, and in \eqref{defect-lower} also on $M$. For $C^1$ graphs
through zero the same respective lower bounds divided by $r$
apply to the suprema of the derivatives of the differences.
\end{enumerate}
\end{thm}

\begin{proof}
\pt{1} Every graph point over $P B_R$ has a past segment of
length $c_0/\Lambda$ in the larger physical chart $P B_{R_1}$,
for a fixed $c_0>0$. Indeed \eqref{reduced} bounds the base
velocity there by $C\Lambda$. The initial lift for this segment
depends on the terminal base with derivative bounded by $C$,
by \eqref{back} and \eqref{uniformslope}. Apply Step~4 of the
proof of Proposition~\ref{prop:free} on this segment. Its
hypotheses on the trajectory and its variations hold throughout,
with a common upper time horizon of one. At the terminal point
\[
 |U-h(p+q)|_{1,4}\le C\eps/(\eps+c_0/\Lambda)\le C\rho .
\]
At order two \eqref{graph-limit} gives
$|U-h(p+q)|_{1,2}\le C\eps\le C\rho/\Lambda$ since $\eps\Lambda\le a_0$.
Interpolation proves \eqref{top}.
In Theorem~\ref{thm:fixed}, \eqref{slopes} and \eqref{weak-tail}
give $|q|_{1,4}\le C\mu$ and $|q|_{1,2}\le C\mu/\Lambda$.
Use smooth substitution at both orders and interpolate again.

\pt{2} We test a single coefficient of the fast defect equation.
The test wave has lower spatial frequency than all omitted modes,
including those at the fastest speed. This choice permits the
comparison with $h(p+q)$ even for an unknown bounded graph.

\stp{1}{Norms for the test}
Put $s=4-\sigma$. To treat graphs without a common $H^4$ bound
we use an auxiliary norm
\[
 [y]_\Lambda=\no y2+
 \left(\sum_k\min(1+|k|^2,\Lambda)^4|\widehat y(k)|^2\right)^{1/2}.
\]
Then $[y]_\Lambda\le 2\Lambda^{\sigma/2}\no ys$ for
$\Lambda\ge1$, and $\nn{P y}\le C[y]_\Lambda$ because the
retained spatial energies are at most $\Lambda/\min_i s_i$.
This norm is a uniform algebra norm up to a fixed factor.
Indeed each Fourier weight before squaring at $k+l$ is bounded
by a constant times the sum of the weights at $k$ and $l$,
and $H^2$ controls the sum of absolute Fourier coefficients.

Smooth substitution on bounded sets in $[\cdot]_\Lambda$ is
uniformly bounded and locally Lipschitz on compact pointwise
domains. To see boundedness, extend the pointwise function
smoothly with bounded derivatives off the domain of interest.
Split the input at $1+|k|^2=\Lambda$. The lower part is bounded
in $H^4$. The upper part is bounded in $H^2$ and is $O(\Lambda^{-2})$
in $L^2$. Consequently the difference of the substitutions on
the full and lower inputs is bounded in $H^2$ and is
$O(\Lambda^{-2})$ in $L^2$, which suffices for the auxiliary
norm. Apply the same argument to the first derivative and use
the algebra bound for differences.

\stp{2}{The two comparisons}
If \eqref{matched-lower} or \eqref{defect-lower} fails, we can
take a sequence with $\Lambda\to\infty$ for which the corresponding
left side is $o(\rho\Lambda^{-\sigma/2})$. For \eqref{matched-lower} put
$z=p$, $g_z=P g(u,v)$, and for \eqref{defect-lower} put
$z=v$, $g_z=g(u,v)$. Along such graphs
\begin{equation}\label{test-bound}
 \begin{gathered}
 z_t=S\Delta z+g_z,\qquad \nn z+\nn{g_z}\le C,\qquad
 [u]_\Lambda+[v]_\Lambda\le C,\\
 w=u-h(z),\qquad
 [w]_\Lambda+[f(x,u,v)]_\Lambda=o(\rho) .
 \end{gathered}
\end{equation}
Indeed in the first case $[v-p]_\Lambda+[u-h(p)]_\Lambda=o(\rho)$.
In the second, $v$ is bounded in $H^4$ and
$\no{Qv}2\le C_M/\Lambda$, so $h(v)$ is defined for large
$\Lambda$. In both cases the arguments stay in a fixed compact
part of the smooth domain, and \eqref{branch} and Step~1 give
\eqref{test-bound}. In the first case we use $\nn{P g}\le C[g]_\Lambda$
to bound $g_z$, and in the second we use the ordinary $H^4$ bound.

By density take $v_*$ in \eqref{active} to be a trigonometric
polynomial. Choose a real unit $a_i\in E_i$ such that
\[
 B_*(x)=(D-s_i I)h_v(x,v_*(x))a_i\not\equiv0 .
\]
Choose a unit eigenvector $a_f$ of $D$ of eigenvalue $d_f$ and
$l\in\Z^3$ with $a_f^*\widehat B_*(l)\ne0$.
Let $s_{\max}=\max_i s_i$ and take lattice vectors $k$ on one
axis with $j=|k|^2\sim\Lambda/(4s_{\max})$.
All components at $k$ and the modes of $v_*$ are retained by
balance. Start on the graph at
\[
 p(0)=v_*+c_1 a_i e_k,\qquad
 e_k=\sqrt2(1+j)^{-2}\cos(k\cdot x)
\]
with fixed small $c_1>0$ giving a fixed interior margin.
The solution remains in the chart to $t_*=\rho/\Lambda$.
Indeed $\nn{Pg}\le C$ and the free heat evolution is contractive.
At each fixed cut the graph on a closed interior base ball is
compact by continuity, which gives continuation. Uniformly for
$0\le t\le t_*$ we have
\begin{equation}\label{test-profile}
 p(t)=v_*+c_1 e^{-s_i j t}a_i e_k+O(t)\quad\text{in }H^4,
 \qquad \no{z(t)-v_*}2=o(1)
\end{equation}
by the projected heat equation and \eqref{weak-tail}.

\stp{3}{A nonzero forcing at one frequency}
The defect $w=u-h(z)$ satisfies
\[
 w_t=D\Delta w+\eps^{-1}f(x,u,v)+J_z,\qquad
 J_z=D\Delta h(z)-h_v(z) S\Delta z+A u-h_v(z)g_z .
\]
We claim that at $m=k+l$, uniformly up to $t_*$,
\begin{equation}\label{forcing-mode}
 (1+j)a_f^*\widehat J_z(m)
   =-\frac{c_1}{\sqrt2}e^{-s_i j t}
                   a_f^*\widehat B_*(l)+o(1) .
\end{equation}
The last two terms of $J_z$ have bounded auxiliary norm,
so contribute $O(1/\Lambda)$ here. By the chain rule
$\Delta h(z)-h_v(z)\Delta z$ is bounded in $H^3$ since
$\nn z\le C$, hence also gives $o(1)$. In the coefficient of
$\Delta z$, replacing $h_v(z)$ by $h_v(v_*)$ costs $o(1)$ in
$H^2$ by \eqref{test-profile}. The part with $\Delta v_*$
is smooth and fixed. If $z=v$, the support of $Qv$ has radii
at least $\sqrt{(\Lambda-C)/s_{\max}}$. Its distance from $m$
tends to infinity. Thus the product of $\Delta Qv$, bounded in
$H^2$, with the fixed smooth coefficient contributes $o(1)$
in \eqref{forcing-mode}, by approximation of the coefficient
by trigonometric polynomials in $H^2$. Only the wave in
\eqref{test-profile} remains. At $m=k+l$ the contribution from
$e^{-ik\cdot x}$ in the cosine is $o(1)$ since
$\widehat B_*(2k+l)\to0$. This proves \eqref{forcing-mode}.

For $w,f$ the coefficients at $m$ multiplied by $1+j$ are
$o(\rho/\Lambda)$ by \eqref{test-bound}. Integrate the $a_f$
component of the defect equation at this wave to $t_*$.
The initial, terminal and reaction terms are $o(\rho/\Lambda)$
in this normalization since $t_*/\eps\le1$. But
\[
 \int_0^{t_*}e^{-d_f|m|^2(t_*-s')} e^{-s_i j s'}\di s'
                 \ge c t_* .
\]
By \eqref{forcing-mode} the source contributes a fixed nonzero
coefficient times this integral, up to $o(t_*)$. Its magnitude is
therefore bounded below by a positive multiple of $t_*$, a contradiction.
For $C^1$ graphs through zero, integration on the segments from
zero to $p$ gives the respective derivative bounds with the factor
$1/r$.
\end{proof}

\subsection{Approximation of the fast component and its derivative}
We now approximate the fast field in the norm $|\cdot|_{1,4}$,
which measures values and first derivatives with output in $H^4$.
The response \eqref{response} enters at each individual diffusion
rate. In Theorem~\ref{thm:criterion}(2) the omitted slow component
$q$ can have an order-one derivative on the band. We keep the
band part of $q$ in the formula. For whole-speed cuts in
Theorem~\ref{thm:fixed} we obtain a formula in $p$ alone.

Take $I_a=\bm1_{\{\A\le(1+\sigma_0)\Lambda\}}$ and
$a_1=(1+\sigma_0)a_0<a$. For $z=I_a z$ with values in the
branch domain define
\begin{equation}\label{symbol}
 \begin{split}
 T_i(x,z,\xi)&=K_i(x,z,\xi)-h_v(x,z)|_{E_i},\\
 \mathcal T_z y&=\sum_{i,k}T_i(x,z(x),\eps s_i |k|^2)
                     \Pi_i\widehat y(k)e^{ik\cdot x},\qquad y=I_a y,\\
 \mathcal P(z)&=h(x,z)+\mathcal T_z z .
 \end{split}
\end{equation}
The sum uses the indicated rates in $I_a$ only. The multiplier
acts first on the input wave, with an output coefficient depending
on $x$ and the whole field $z$. Thus the output may contain other
waves.

In Theorem~\ref{thm:criterion}(2) the input to $\mathcal P$ will be
$I_a(p+q)$. We fix the radius $R$ before choosing the additional
tolerance $\omega$ in \eqref{formula-general}.

\begin{prop}\label{prop:formula}
For each tolerance $0<\omega\le1/2$ in
Theorem~\ref{thm:criterion}(2), the graphs can be chosen on the
same ball, with the same bounds on the slopes and in
\eqref{two-rates}, so that
\begin{equation}\label{formula-general}
 |U-\mathcal P(I_a(p+q))|_{1,4}\le C\omega\quad\text{on }P B_R .
\end{equation}
The threshold may depend on $\omega$. In Theorem~\ref{thm:fixed}
take $\omega=\mu$. Then in addition
\begin{align}
 |U-\mathcal P(p)|_{1,4}&\le C\mu
                          &&\text{on }P B_R,\label{formula-whole}\\
 \left|\Gamma S_P(t)P-
       \big(\mathcal P(P S_0(t)),P S_0(t)\big)\right|_{1,4}
    &\le C(\mu+\delta_\Lambda)
                          &&\text{on the set in Theorem~\ref{thm:quant}(3)}.
 \label{formula-flow}
\end{align}
\end{prop}

\begin{proof}
We adapt the residual estimate of \cite[\S9]{LuScalar}. Cutting
the input strictly above the entire band allows oblique subspaces
and avoids a small slope assumption on $q$. We first estimate the
multiplier and its input along a trajectory. We then bound the
residual and compare with the fast solution.

\stp{1}{Calculus of the multiplier}
For any smooth symbol $D_i'(x,z,\xi)$ on $0\le\xi\le a_1$,
the corresponding rule on $I_a y=y$ equals the sum over $i$ of
\begin{equation}\label{mult-int}
 D_i'(x,z,0)\Pi_i y+
 \int_0^{a_1}\partial_\xi D_i'(x,z,\xi)
                    \bm1_{\{\eps\A\ge\xi\}}\Pi_i y\di\xi .
\end{equation}
This follows by integration on each wave. The projections have
norm at most one at every order and commute with spatial derivatives.
For $\no z3\le C$, \eqref{comm} and \eqref{tame} bound this rule in
$H^4$ by $C\nn y+C(1+\nn z)\no y3$, and in $H^3$ by $C\no y3$.
For a coefficient variation in direction $z'$ the respective
supremum and $H^4$ bounds on the coefficients are
$C\no{z'}3$ and $C(\nn{z'}+(1+\nn z)\no{z'}3)$.
The same integral gives uniform bounds on two derivatives of
$\mathcal P$ on bounded $H^4$ sets in the domain.
By \eqref{response},
\begin{equation}\label{symbol-id}
 T_i(x,z,0)=0,\qquad F(x,z)T_i(x,z,\xi)
                       =\xi(D/s_i-I)K_i(x,z,\xi) .
\end{equation}
Since $T_i(x,z,0)=0$, the quotient $T_i/\xi$ extends smoothly
to $\xi=0$. We can apply \eqref{mult-int} with this symbol to
$\eps\A y$.

\stp{2}{A clipped trajectory}
On the complete auxiliary graph put $z=I_a\bar v$.
The cutoff commutes with $I_a$ in the sense
$I_a\mathcal C(v)=\mathcal C(I_a v)$, since $I_a$ ends between
blocks. At an arbitrary time let $\delta$ be any tangent variation
and $l=PV$. Then
\begin{equation}\label{tail-above}
 \nn{\bar v-z}\le\cs/\Lambda,\qquad
 \nn{\delta(\bar v-z)}\le(\cs/\Lambda)\nn l .
\end{equation}
Indeed on rates above $(1+\sigma_0)\Lambda$ the slow source in
\eqref{aux} is bounded by $\cs$ and its variation at time $-r$
relative to the given time by $\cs E_r\nn l$, by \eqref{back}
and \eqref{stage-est}. Integrating the heat equation from the
past gives both bounds before applying $\mathcal C$, as the
excess rate is at least $\sigma_0\Lambda-C$. The initial terms
vanish by \eqref{past} and \eqref{pastder}. The derivative bounds
of Lemma~\ref{lem:clip} give \eqref{tail-above} afterwards.
The values of $z$ stay inside the branch domain by
\eqref{tube-bounds} and \eqref{tail-above}.

Write $z_t=-\A z+R_z$ and
$B_0'=1+\min(\nn v,R_3+R_2 e^{1/\eta})$ at the time in question.
We have
\begin{align}
 \nn{R_z}&\le\cs+C\eta\Lambda B_0',&
 \nn{\delta R_z}&\le(\cs+C\sqrt\eta\,\Lambda)\nn l,\label{rz}\\
 \no{R_z}3&\le\cs\sqrt\Lambda,&
 \no{\delta R_z}3&\le\cs\sqrt\Lambda\nn l .\label{rzlow}
\end{align}
In fact $R_z$ contains $\D\mathcal C(I_a v)I_a(\mathsf B v+\mathcal H)$
and the row contributions $\D\chi_j[-\A I_a v]v_j$ within $I_a$.
The first term and its variation for unit $l$ are bounded by $\cs$.
Indeed $\mathsf B v$ is supported on the band. If the prefix
of the high list for $I_a v$ through the band has norm at least $R_2 e^{1/\eta}$,
all cutoff rows from the band onwards vanish with their derivatives.
Otherwise $\nn{I_b v}\le R_2 e^{1/\eta}$. The low rows of the second
sum are also bounded by $\cs$ including variations. On a high
transition row the scalar factor and its variation are bounded by
$C\eta\omega_j$ and $C\eta\omega_j\nn l/r_j$ respectively, by
\eqref{prefix} and $\nn V\le C\nn l$. Here $\omega_j$ is one
plus the largest rate in the block, at most $C\Lambda$.
Active blocks have combined norm at most $B_0'$.
The sum in \eqref{prefix} is at most $1+2/\eta$, proving
\eqref{rz}. The extra output factor $\omega_j^{-1/2}$ gives
\eqref{rzlow}.

\stp{3}{Residual in the fast equation}
Put
\[
 \mathcal R_1=\eps\big(D\Delta\mathcal P(z)+A\mathcal P(z)
                          -\partial_t\mathcal P(z)\big)
                          +f(x,\mathcal P(z),\bar v).
\]
Choose $\eta\le\omega^2$ in Lemma~\ref{lem:band}. We show
\begin{equation}\label{R1}
 \nn{\mathcal R_1}\le C\omega B_0',\qquad
 \nn{\delta\mathcal R_1}\le C\omega(\nn l+B_0'\no V3).
\end{equation}
All errors of size $\cs/\sqrt\Lambda$ can be required to be
at most $\omega$. For the next estimates we include first
variations for unit $l$. By the support of $z$, \eqref{clipder}
and \eqref{rz}--\eqref{rzlow}, the bounds are
\[
 \begin{array}{c|ccccc}
 &z&\nabla z&\Delta z&z_t&\eps\A z\\ \hline
 H^4&\cs&\cs\sqrt\Lambda&\cs\Lambda&\cs\Lambda&\cs\\
 H^3&C&\cs&\cs\sqrt\Lambda&\cs\sqrt\Lambda&\cs/\sqrt\Lambda .
 \end{array}
\]
The bounds on $\eps\A z$ also hold for $\mathcal T_z z$,
by \eqref{mult-int}--\eqref{symbol-id} with symbol $T_i/\xi$. Thus the pointwise arguments
stay in the smooth domain. The product estimate
$\nn{a'b'}\le C(\nn{a'}\no{b'}3+\no{a'}3\nn{b'})$ follows
from \eqref{comm}. By Taylor expansion, the bound on the two
factors of $\mathcal T_z z$ in the quadratic remainder and
\eqref{tail-above},
\[
 f(x,\mathcal P(z),\bar v)=F(x,z)\mathcal T_z z+O_*(\Lambda^{-1/2})
                    \quad\text{in }H^4
\]
also to first order in the variation. Here $O_*$ allows $\cs$.

When the Laplacian and the diffusion part $-\A z$ of $z_t$ act
on the input alone, the resulting symbol in the scaled residual
at rate $s_i|k|^2$ is
$-\eps s_i|k|^2(D/s_i-I)K_i(x,z,\eps s_i|k|^2)$.
This cancels $F(x,z)\mathcal T_z z$ by \eqref{symbol-id}.
The other spatial derivatives in $\Delta h(z)$ contain at most
two first derivatives of $z$, giving a bound $\cs\sqrt\Lambda$
before scaling. In \eqref{mult-int} with $T_i/\xi$ on $\eps\A z$,
one derivative on each factor gives the same bound by the product
estimate. If a Laplacian or time derivative falls on a coefficient,
its $H^4,H^3$ bounds are $\cs\Lambda,\cs\sqrt\Lambda$ respectively.
The bounds $\cs,\cs/\sqrt\Lambda$ on $\eps\A z$ in these
orders give $\cs\sqrt\Lambda$ for the product. All these estimates include one variation since
the projections in \eqref{mult-int} are fixed.

It remains to estimate the inputs
$-\eps(h_v(z)R_z+\mathcal T_z R_z)$. Step~1 bounds their norm
by $C\eps\nn{R_z}+\eps\cs\no{R_z}3$, and the variation by
\[
 C\eps\big(\nn{\delta R_z}+\nn{R_z}\no V3\big)
       +\eps\cs\big(\no{\delta R_z}3+\no{R_z}3\nn l\big)
\]
using $\no{\delta z}3\le C\no V3$.
This gives \eqref{R1} by \eqref{rz}--\eqref{rzlow} and
$\eps\Lambda\le a_0$.

\stp{4}{Comparison along the graph}
Set $w_1=u-\mathcal P(z)$. By \eqref{w-est} and the global bound
$\no{\delta w(0)}2\le\eps\cs$ in Section~\ref{sec:defect},
interpolation with \eqref{stage-est} bounds $u-h(\bar v)$ and
its unit base derivatives by $\cs/\sqrt\Lambda$ in $H^3$.
The same holds for $w_1$ by \eqref{tail-above} and the $H^3$
bound on $\mathcal T_z z$ and its variations in Step~3. Now
\[
 \eps (w_1)_t=\eps(D\Delta+A)w_1+
             f(x,u,\bar v)-f(x,\mathcal P(z),\bar v)+\mathcal R_1 .
\]
The averaged fast derivative is close to $F(x,\ell)$ pointwise
by \eqref{tube-bounds} and the $H^3$ estimate. Differentiate
four times in space. By \eqref{comm} the commutators are bounded
by $\cs/\sqrt\Lambda$ in $L^2$. Apply Lemma~\ref{lem:energy} at
order zero with \eqref{R1}, integrating from the past and using
$B_0'(-r)\le C P_0 E_r$ by \eqref{past}. We obtain
\begin{equation}\label{w1}
 \nn{w_1(p)}\le\min(\cs,C\omega(1+\nn p)).
\end{equation}

In the variational equation retain $f_u(x,u,\bar v)\delta w_1$.
The remaining reaction terms are differences of first derivatives
times $\delta\mathcal P(z)$ or $\delta\bar v$. Their total $H^4$
norm is bounded by
\begin{equation}\label{w1diff}
 C\nn{w_1}\no V3+(\cs/\sqrt\Lambda)\nn l .
\end{equation}
Indeed, each difference is an averaged second derivative applied
to $w_1$. The product of this coefficient with the variation
$\delta\mathcal P(z)$ or $\delta\bar v$ has $H^4$ norm at most
$\cs\nn l$ and supremum norm at most $C\no V3$.
In \eqref{comm} we leave the top derivatives on $w_1$.
The commutators in the equation for
four derivatives of $\delta w_1$ itself also cost at most
$(\cs/\sqrt\Lambda)\nn l$ by the $H^3$ estimate.
Along a history with unit terminal increment the sources at $-r$
are thus bounded by $C\omega P_0 E_r H_r$ in $L^2$ by
\eqref{R1}, \eqref{w1}, \eqref{w1diff} and \eqref{product}.
In using \eqref{product} here take
$B(r)=B_0'(-r)+\nn{w_1(-r)}/\omega$, whose global bound
may depend on $\omega$. The exponential integration in
\eqref{product} gives $\nn{\delta w_1(0)}\le C\omega P_0$.

On the physical chart $z=I_a\bar v=I_a(p+q)$, giving
\eqref{formula-general}. In the local case the prescribed
tolerance affects $\eta$, the starred constants and the band
and parameter thresholds only. Indeed $\delta$ for
Lemma~\ref{lem:mixed} and the small local radius in
Lemma~\ref{lem:band} can be fixed first. Definition~\ref{def:test}
permits the subsequent choice of $L$. For Theorem~\ref{thm:fixed}
we have $|I_a q|_{1,4}\le C\mu$, so Step~1 proves
\eqref{formula-whole}. The same uniform second derivative bound
for $\mathcal P$ and \eqref{projected} give \eqref{formula-flow}.
\end{proof}

For the whole-speed construction, \eqref{formula-whole} gives a
criterion for convergence even at order four on matched balls.
Suppose $\eps\Lambda\to\Theta>0$ and $\mu\to0$. The graphs
converge to $\Gamma_0$ in $|\cdot|_{1,4}$ on $P B_r$ if and
only if \eqref{active} fails on $B_r$. Indeed failure means
$(D-s_i I)h_v(x,v)|_{E_i}=0$ for every $v\in B_r$ and every $i$.
Then \eqref{response} gives $T_i=0$ on this ball, including
variations along its interior. The converse follows from
\eqref{matched-lower}.

Suppose a pattern has strict margin at the target. For fixed
tolerances, including $\mu$, the thresholds in Theorem~\ref{thm:fixed}
are finite and Lemma~\ref{lem:repeat} gives
$\Lambda=h_*(\eps)+O(1)$. To send $\mu$ to zero on successive
parameter intervals, we can require relative error at most $1/j$
at stage $j$, keeping $\Lambda/h_*(\eps)\to1$.

For a single speed $s_1=1$ and $D=dI$, the symbol in \eqref{symbol} reduces to
$- (d-1)\xi \big((d-1)\xi I-F\big)^{-1}h_v$.
Together with the gap-three progression this gives the scalar
graph approximation in \cite[Theorem B]{LuScalar}.
For distinct speeds each summand has its own argument and
its own matrix factor, even at one spatial frequency.

\section{Optimal local slopes and the fast boundary}\label{sec:cost}
We finally ask how small the local Lipschitz constant of the
fast component can be, allowing subtraction of a fixed linear map.
At one spatial frequency we must combine the input columns at
the different diffusion rates. The same test gives a necessary
condition for graph existence at a singular response, without
assuming domination.

\subsection{A necessary condition on germs}
In this section $F,B$ are evaluated at zero. Let $C_0(x)$ be any
smooth $l\times m$ matrix acting by multiplication. For a map
$b$ vanishing at zero put
\[
 \ell_0(b)=\limsup_{p\to0,\ p\ne0}\frac{\nn{b(p)}}{\nn p}.
\]
Allow also $P=I$, $\tau=\infty$ and $q=0$ in the next proposition.
We use the first \emph{omitted} rate, so every strictly lower
diffusion eigenspace is available as input. For balanced finite
cuts $\tau=\Lambda+O(1)$ by \eqref{three}.

\begin{prop}\label{prop:pole}
Suppose \eqref{branch} holds, $\eps\to0$, $\tau\to\infty$ and
$\eps\tau\to\Theta\in[0,\infty]$. Let continuous locally invariant
graph germs through zero satisfy $\sup\ell_0(\Gamma)<\infty$ and
put $L=\liminf\ell_0(U-C_0|_P)$. Write
\[
 R_i(x,\xi)=\xi(D/s_i-I)-F(x,0),\quad
 B_i=B|_{E_i},\qquad C_i=C_0|_{E_i}.
\]
For every $x$, every finite $0\le\xi\le\Theta$ and $a'\in\R^l$,
\begin{equation}\label{pole}
 |(B_i-R_i C_i)^*a'|\le L |R_i^*a'|.
\end{equation}
If $0\le\Theta<a_e$, let
\[
 E(r)=\bigoplus_{s_i r\le\Theta}E_i,\qquad
 K(x,r)y=\sum_{s_i r\le\Theta} K_i(x,0,s_i r)\Pi_i y
                         \quad (y\in E(r)).
\]
Then
\begin{equation}\label{opt-cost}
 L\ \ge\ \mathfrak L_\Theta(C_0):=
 \max\left\{\nn{h_v(\cdot,0)-C_0}_{H^4\to H^4},
    \sup_{r\ge0,x}\nn{K(x,r)-C_0(x)|_{E(r)}}\right\}.
\end{equation}
An empty input space contributes zero.
\end{prop}

\begin{proof}
We test one input speed by time averaging, as in
\cite[\S11.2]{LuScalar}, to prove \eqref{pole}. For the joint
bound \eqref{opt-cost} we prescribe several amplitudes at a
common terminal time.

\stp{1}{Scaled packets}
Pass to a subsequence realizing $L$. Fix $T>0$, $r\ge0$ and
a set of speeds with $\xi_i=s_i r<\Theta$. For $\Theta=0$
allow $r=0$ and all speeds. Choose $k$ on an axis with
$j=|k|^2\to\infty$, $\eps j\to r$ and
$\sqrt{\tau/s_i}-|k|\to\infty$ for these speeds. For $r>0$ take
$|k|=\lfloor\sqrt{r/\eps}\rfloor$. For $r=0$ take
$|k|=\lfloor\min(\eps^{-1/4},\tau^{1/4})\rfloor$. Put
\[
 e_k=\sqrt2(1+j)^{-2}\cos(k\cdot x),\qquad
 e_k'=\sqrt2(1+j)^2\cos(k\cdot x).
\]
For fixed smooth amplitudes $a',b'$ we have
\begin{equation}\label{dualwaves}
 \nn{e_k a'}\to\no{a'}0,\qquad
 \no{e_k' b'}{-4}\to\no{b'}0,\qquad e_ke_k'\rightharpoonup 1
\end{equation}
with the last convergence against smooth tests. For polynomials
these follow by separation of the two translated Fourier supports.
For smooth functions use density and the bounds by $C\no{a'}4$
and $C\no{b'}4$ from
$1+|k+l|^2\le2(1+j)(1+|l|^2)$ and its reverse with $k$ and
$k+l$ exchanged. The bounds and convergences are uniform on
compact sets of smooth amplitudes in $H^4$.

For real trigonometric polynomials $a_i(x)$ in the specified
$E_i$, take
$p(0)=\delta e_k\sum_i e^{\xi_i T}a_i$, which is retained
eventually. Denote the solution at time $\eps t$ divided by
$\delta$ by $(X,V)(t)$. We can choose $\delta\downarrow0$ so
that on $[0,T]$ we have
\begin{equation}\label{radial}
 \nn{(X,V)}\le C\nn{PV},\qquad
 \nn{X-C_0 PV}\le(L+o(1))\nn{PV}.
\end{equation}
Indeed the scaled reactions near zero are uniformly Lipschitz.
The initial bound and Gronwall give an $O_T(\delta)$ bound
before division. For each index choose $\delta$ to stay in the
neighborhood of invariance and the defining bounds for $\ell_0$.
The projected slow integral and commutation with diffusion give
\begin{equation}\label{packet-slow}
 PV(t)=e_k\sum_i e^{\xi_i(T-t)}a_i+o(1),\qquad
 \nn{QV(t)}\le C e^{-\eps\tau t}\nn{PV(0)}+O_T(\eps)
\end{equation}
uniformly on that interval. The first estimate uses
$\eps(|k+l|^2-j)\to0$ for each fixed shift $l$, and the second
is understood as zero when $P=I$.

For a smooth fast test $b'=b'(t,x)$ let $(\cdot,\cdot)_0$
denote the integral pairing. In scaled time we have
\begin{equation}\label{dual-fast}
 \begin{split}
 \frac{\di}{\di t}(e_k' b',X)_0={}&
 (e_k'(\partial_t b'+(F-rD)^*b'),X)_0
                   +(e_k'B^*b',V)_0+o(1) .
 \end{split}
\end{equation}
Indeed the error from differentiating the amplitude in the heat
operator is $O_T(\eps(1+|k|))$ in $H^{-4}$, and replacing
$\eps j$ by $r$ costs $O_T(|\eps j-r|)$. The linearization
error after division is $O_T(\delta)$ in $H^4$ and $\eps A X$
costs $O_T(\eps)$. If $\Theta=0$, the pairing with $QV$ in
\eqref{dual-fast} is $o(1)$ for fixed $T$. For a trigonometric
polynomial approximation to $B^*b'$, every shifted wave lies
strictly below the first omitted rate at every speed.
Equation~\eqref{dualwaves} controls the approximation error. This uses only
full inclusion below $\tau$, even if $P$ mixes equal rates.

\stp{2}{Singular responses}
Use only speed $i$ and set $b'(t,x)=e^{\xi_i(t-T)}b(x)$ for fixed
smooth $b$. Then in \eqref{dual-fast},
$\partial_t b'+(F-rD)^*b'=-R_i(x,\xi_i)^*b'$.
We subtract $C_0 PV$ from $X$ in this term and combine the known
part with the $PV$ forcing. The exponential in $b'$ cancels
$e^{\xi_i(T-t)}$ in \eqref{packet-slow}. We integrate over
$[0,T]$, divide by $T$ and let the index tend to infinity.
By \eqref{dualwaves}--\eqref{packet-slow} the endpoint contributions
are bounded by $C\no b0\no{a_i}0/T$. For $\Theta>0$ the averaged
$QV$ term is $O(1/T)$ in the limit since
$\liminf(\eps\tau-\xi_i)>0$. For $\Theta=0$ use Step~1.
Letting $T\to\infty$ gives
\[
 |(b,(B_i-R_i C_i)a_i)_0|\le L\no{R_i^* b}0\no{a_i}0 .
\]
Take the supremum over unit inputs, extend by density and localize
$b$ to a constant vector on a shrinking ball. Continuity gives
\eqref{pole}, including any finite endpoint by taking a limit
in $\xi_i$.

\stp{3}{The combined input}
For $\Theta<a_e$ use all speeds with $s_i r<\Theta$,
including all at $r=0$ if $\Theta=0$. For a nonempty set of
such inputs write $a'=\sum_i a_i$ and $\xi_{\max}=\max_i\xi_i$
over this set. In \eqref{dual-fast} take
\[
 b'(t,x)=e^{(F(x,0)-rD)^*(T-t)} b(x).
\]
The coefficient of $X$ vanishes. Choose $\Theta<c<a_e$.
The exponential is bounded by $C_r e^{-c(T-t)}$ by finite
matrix stability. First let the index tend to infinity for
fixed $T$. The initial contribution is bounded by
$C_r e^{-(c-\xi_{\max})T}\no{a'}0\no b0$ in the limit.
For $\Theta>0$ the omitted contribution is bounded in the limit
by a constant times
\[
 e^{\xi_{\max} T}\int_0^T e^{-c(T-t)} e^{-\Theta t}\di t ,
\]
which tends to zero. For $\Theta=0$ it already vanishes at
fixed $T$. Thus after $T\to\infty$ the pairing at the terminal
time is the pairing of $b$ with
\[
 \sum_i\int_0^\infty e^{(F-rD+\xi_i I)t} B_i a_i\di t
     =\sum_i K_i(x,0,\xi_i)a_i .
\]
By the terminal estimate in \eqref{radial} this proves the
$L^2$ multiplier bound $L$ on the combined columns after
subtracting $C_0$. Localization and approach from smaller $r$
give the second term in \eqref{opt-cost}.

For the first term use $r=0$ and fixed polynomial input $a'$
without modulation, so $e_k=e_k'=1$ in the argument. Test with
any smooth $b$, retaining the exact dual norms.
The same limit is $h_v(x,0)a'$, and the terminal inequality gives
\[
 |(b,(h_v(\cdot,0)-C_0)a')_0|\le L\no b{-4}\nn{a'} .
\]
Density gives $\nn{h_v(\cdot,0)-C_0}_{H^4\to H^4}\le L$.
\end{proof}

\subsection{Optimality below the fast bound}
At low spatial frequencies differentiation of a spatially varying
coefficient can contribute to the norm, which explains the first
term in \eqref{opt-cost}. At high spatial frequencies the pointwise
matrix norm suffices. We show that these two lower bounds are
jointly sharp.

\begin{main}\label{thm:cost}
Under the assumptions and scale convention of
Theorem~\ref{thm:selection}, fix $0<\beta<\mathcal D_{\rm s}$.
The infimum of
\begin{equation}\label{cost}
 \limsup_{\eps\to0}\Lip_{P B_R}\big(p\mapsto U(p)-C_0p\big)
\end{equation}
over the families with exponent $\beta$ in that theorem, allowing
any fixed $R>0$, equals $\mathfrak L_\Theta(C_0)$ in
\eqref{opt-cost}. If $0<\beta<\mathcal D_{\rm w}$ the same
infimum holds for whole-speed cuts alone.
\end{main}

\begin{proof}
The lower bound is Proposition~\ref{prop:pole}, since the cuts
are balanced. For the upper bound we first estimate
$\D\mathcal P(0)-C_0$ for $\mathcal P$ in \eqref{symbol}, uniformly
over all retained inputs.

\stp{1}{An operator norm estimate}
On $\bm1_{\{\A\le\Lambda\}}H^4$ the operator
$\D\mathcal P(0)-C_0$ has symbol with columns
$K_i(x,0,\eps s_i|k|^2)-C_i(x)$ on the available components
at $k$. Fix $\delta>0$ with $\Theta+2\delta<a_e$ and let
$D'(x,r)$ have columns
\[
 \chi(s_i r)\big(K_i(x,0,s_i r)-C_i(x)\big)
\]
where $\chi$ is smooth, equals one up to $\Theta+\delta$ and
vanishes from $\Theta+2\delta$ on, with $0\le\chi\le1$.
Extend the columns by zero. The resulting operator
\[
 \mathcal B_\eps y=\sum_k D'(x,\eps|k|^2)\widehat y(k)e^{ik\cdot x}
\]
agrees with $\D\mathcal P(0)-C_0$ on $\bm1_{\{\A\le\Lambda\}}H^4$
once $\eps\Lambda\le\Theta+\delta$.

We claim
\begin{equation}\label{symbol-norm}
 \limsup_{\eps\to0}\nn{\mathcal B_\eps}_{L^2\to L^2}
                    \le M_\delta:=\sup_{x,r}\nn{D'(x,r)} .
\end{equation}
Take a finite smooth partition $\sum_j\chi_j(r)^2=1$ on
$r\ge0$ of mesh $h$ over the support in $r$, with a final
unbounded piece outside that support. Write $X_j$ for Fourier
multiplication by $\chi_j(\eps|k|^2)$. The commutator with
$\mathcal B_\eps$ has $L^2$ norm $O_{\delta,h}(\sqrt\eps)$.
Indeed $y\mapsto\chi_j(|y|^2)$ is Lipschitz, giving a bound
$C_h\sqrt\eps |l|$ on the difference at shift $l$, and
$\sum_l(1+|l|)\sup_r|\widehat{D'}(l,r)|<\infty$ by smoothness
in $x$. The same summability for $\partial_r D'$ allows freezing
$r$ on each piece in $\mathcal B_\eps X_j y$ with error at most
$C_\delta h\no{X_j y}0$, by the Fourier convolution bound.
The frozen multiplication has norm at most $M_\delta$.
Taking the square sum in $j$ for $X_j\mathcal B_\eps y$,
then sending $\eps\to0$ and $h\to0$, proves \eqref{symbol-norm}.

For a sequence of unit $H^4$ inputs pass to a subsequence
$y_\eps\rightharpoonup y$ in $H^4$, with strong convergence
in $H^3$. The operators are uniformly bounded on $H^4$ for
fixed $\delta$ by the same Fourier sum using four derivatives.
Polynomial approximation gives $\mathcal B_\eps y\to D'(\cdot,0)y$
in $H^4$, where $D'(x,0)=h_v(x,0)-C_0(x)$.
The outputs $\mathcal B_\eps(y_\eps-y)$ tend to zero in $H^3$,
hence weakly in $H^4$ by boundedness. In their fourth derivatives
every term involving a derivative of the symbol tends to zero
in $L^2$ by the $H^3$ convergence. We apply \eqref{symbol-norm}
to the fourth derivatives of $y_\eps-y$ and sum with the multinomial
weights of Step~2 of Lemma~\ref{lem:energy}. Since
$\nn{y_\eps-y}^2\to1-\nn y^2$, we obtain
\[
 \limsup\nn{\mathcal B_\eps y_\eps}^2
 \le\nn{(h_v(\cdot,0)-C_0)y}^2+M_\delta^2(1-\nn y^2).
\]
This argument applies on a subsequence realizing any upper limit.
As $\delta\downarrow0$, $\limsup M_\delta$ is at most the
second term of \eqref{opt-cost}. In fact at a limiting maximizing
$(x,r)$ only columns with $s_i r\le\Theta$ remain, multiplied
by numbers in $[0,1]$. Such a diagonal contraction cannot increase
the norm. We have proved
\begin{equation}\label{upper-mult}
 \limsup_{\eps\to0}\nn{(\D\mathcal P(0)-C_0)
                      |_{\bm1_{\{\A\le\Lambda\}}}}
             \le \mathfrak L_\Theta(C_0).
\end{equation}

\stp{2}{Realization by invariant graphs}
Use the reference matrices in the proof of
Theorem~\ref{thm:selection}(1) or (2) for the desired list.
In each case $\ran\mathsf R_+=\ran P_b$, so $J$ is inclusion
even when $\mathsf R_+$ is oblique. Given $\eta'>0$, take
$\kappa$ in \eqref{stage-est} sufficiently small that
$\nn{\D q}\le\kappa$ and the $C^1$ difference between
$\mathcal P(I_a(p+q))$ and $\mathcal P(p)$ on a small ball
is at most $\eta'$. This uses $q(0)=0$ and the uniform first
and second derivative bounds from \eqref{mult-int}.
The radius required in Lemma~\ref{lem:band} is now fixed.
Choose $\omega$ in Proposition~\ref{prop:formula} small enough
for another error at most $\eta'$. That proof uses only a single
sufficiently large band. We may therefore choose its width and
then the separation in Lemma~\ref{lem:repeat} as in the proof
of Theorem~\ref{thm:selection}. Finally restrict to a fixed
smaller ball on which $\nn{\D\mathcal P(p)-\D\mathcal P(0)}
\le\eta'$. By \eqref{upper-mult} the resulting upper limit in
\eqref{cost} is at most $\mathfrak L_\Theta(C_0)+3\eta'$.
This proves the theorem.
\end{proof}

\subsection{A noncommuting fast block with a sharp cutoff}
At a nonzero scaled spatial frequency the matrix $R_1$ in
\eqref{pole} can be singular exactly at $\xi=a_e$. For any $b>1$ take $S=\diag(1,b)$,
$D=\diag(1,4)$, $A=0$, and let $J$ exchange the two coordinates.
Consider
\begin{equation}\label{pole-ex}
 F=\begin{pmatrix}1&-2\\2&-3\end{pmatrix},\qquad
 f=F(u-Jv),\qquad
 g_i=u_i+L_0 v_j+\phi(x)v_j^2\quad(i\ne j)
\end{equation}
with $L_0\ge4$ and any smooth nonconstant $\phi$.
The fast matrix does not commute with $D$. At zero the coupling
$\partial_{v_j}g_i=L_0$ gives $L_g\ge L_0\ge4$ on a unit constant
variation. Thus by \eqref{y7} condition \cite[(Y7)]{KS} fails
at every cut in the representation of Section~\ref{sec:gap}.
Since
\[
 \det(F-rD+I/3)=4(r-1/3)^2,\qquad
 \operatorname{tr}(F-rD+I/3)=-4/3-5r,
\]
we have $a=a_e=1/3$. At speed one, $B_1=(2,3)^{\mathsf T}$
and
\[
 R_1(\xi)=\begin{pmatrix}-1&2\\-2&3+3\xi\end{pmatrix},
 \qquad K_1(\xi)=\frac{(6\xi,1)^{\mathsf T}}{1-3\xi}.
\]
Here $(-2,1)R_1(1/3)=0$ but $(-2,1)B_1=-1$.
Thus \eqref{pole} fails at $\xi=1/3$. No sequence of germs as in
Proposition~\ref{prop:pole} can have $\eps\tau\to\Theta\ge1/3$,
even over the full slow space. This conclusion requires a uniform
bound at zero.

In this example, uniformly bounded, uniformly Lipschitz invariant
graphs on a fixed ball must eventually pass through zero.
At $p=0$ set $M=\nn u+\nn v$. Since $\A p=0$, the argument of
Lemma~\ref{lem:forced} gives $\nn{u_t}+\nn{v_t}\le C M$
for the right derivatives. The omitted equation gives
$\nn v\le CM/\tau$, and
$\sup_{r\ge0}\nn{(F-rD)^{-1}}<\infty$ on Fourier coefficients gives
$\nn u\le C(\nn v+\eps M)$. For large $\tau$ and small $\eps$
this implies $M=0$.

Conversely, at every fixed $0\le\Theta<1/3$ both $M_i$ in
\eqref{response} are scalars independent of $x,v$, since
$g_u=I$ and the diagonal of $g_v$ vanishes. Thus
\eqref{margin} at $\Theta$ is precisely the whole-speed
expression in \eqref{opt}, which can be positive by
Theorem~\ref{thm:selection}. Theorem~\ref{thm:fixed} and
Lemma~\ref{lem:repeat} give graphs with positive uniform
domination on any prescribed ball. For $\Theta$ sufficiently
close to $1/3$ the optimal local fast Lipschitz bound is exactly
\[
 \mathfrak L_\Theta(0)=\frac{\sqrt{1+36\Theta^2}}{1-3\Theta}.
\]
Indeed $h_v=J$ has operator norm one. For fixed $b>1$ both
columns occur on $0\le r\le\Theta/b$. Here $r\le1/(3b)<1/3$,
so the fast decay rate stays strictly above $1/3$ and the joint
norm remains bounded as $\Theta\uparrow1/3$. On
$\Theta/b<r\le\Theta$ only $K_1(r)$ occurs. Its norm increases
with $r$ and its value at $\Theta$ tends to infinity. Thus for
$\Theta$ close enough to $1/3$ this endpoint determines
\eqref{opt-cost}. The assertion follows from Theorem~\ref{thm:cost}.

Figure~\ref{fig:dispersion} compares the fast decay rate
$-\sa(F-rD)$ with $r$ and $2r$ for $b=2$ and plots
$\nn{K(x,r)}$ in \eqref{opt-cost} for $\Theta=1/4$ and $C_0=0$.
The fast decay rate is
$1+5r/2-\sqrt{24r+9r^2}/2$. It meets $r$ at its minimum
$r=1/3$. Where it meets $2r$, we already have $2r\ge1/3$,
so the speed-two input is unavailable at $\Theta=1/4$.
Up to $r=1/8$ the columns are $K_1(r)$
and $K_2(2r)=(1-2r,2r)^{\mathsf T}/(1-5r-2r^2)$.
Their entries are nonnegative and increasing, and at $1/8$
the squared Frobenius norm is $4+640/121<52$. For $1/8<r\le1/4$
only $K_1(r)$ remains, reaching norm $\sqrt{52}=2\sqrt{13}$ at
$r=1/4$. Thus the maximum follows from the formulas. The curves use
linear joins over 128 equal subdivisions per piece, in $\sqrt r$
for the fast decay and in $r$ for the norms.
\begin{figure}[htbp]
\centering
\input{points}
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[x=11.7cm,y=3.9cm]
  \node[ink] at (.25,1.19) {Scaled decay rates};
  \draw[ink,->] (0,0)--(.535,0) node[right] {$r$};
  \draw[ink,->] (0,0)--(0,1.09);
  \foreach \x/\lab in {.166667/{1/6},.333333/{1/3},.5/{1/2}}
      \draw[ink] (\x,0)--++(0,-2pt) node[below] {$\lab$};
  \node[ink,below left] at (0,0) {$0$};
  \draw[ink] (0,1)--++(-2pt,0) node[left] {$1$};
  \draw[ink!65,densely dashed] (0,.333333) node[ink,left] {$1/3$}
        --(.333333,.333333)--(.333333,0);
  \draw[violet,densely dotted,line width=.8pt] (.125,.25)--(.5,1);
  \draw[violet,densely dotted,line width=1.45pt] (0,0)--(.125,.25);
  \fill[violet] (.125,.25) circle[radius=2.1pt];
  \node[violet] at (.418,.935) {$2r$};
  \draw[rust,dashed,line width=.65pt] (.25,.25)--(.5,.5);
  \draw[rust,dashed,line width=1.35pt] (0,0)--(.25,.25);
  \fill[rust] (.25,.25) circle[radius=2.1pt];
  \node[rust] at (.482,.571) {$r$};
  \draw[bluegreen,line width=1.25pt] plot coordinates {\FastDecayPoints};
  \node[bluegreen] at (.178,.81) (fast) {$-\sa(F-rD)$};
  \draw[bluegreen,->] (fast.south west)--(.058,.579);
  \fill[ink] (.333333,.333333) circle (2.25pt);
 \end{scope}
 \draw[ink!25] (7.15,-1.38)--(7.15,4.87);
 \begin{scope}[x=11.7cm,y=1mm]
  \draw[violet,line width=1pt] (0,-8.5)--(.125,-8.5);
  \fill[violet] (0,-8.5) circle (2pt) (.125,-8.5) circle (2pt);
  \node[violet,anchor=west] at (.138,-8.5) {$2r\le\Theta$};
  \draw[rust,line width=1pt] (0,-14)--(.25,-14);
  \fill[rust] (0,-14) circle (2pt) (.25,-14) circle (2pt);
  \node[rust,anchor=west] at (.263,-14) {$r\le\Theta$};
 \end{scope}
 \begin{scope}[shift={(8.15,0)},x=22.3cm,y=.506cm]
  \node[ink] at (.125,9.17) {Fast response norm};
  \draw[ink,->] (0,0)--(.271,0) node[right] {$r$};
  \draw[ink,->] (0,0)--(0,8.42);
  \foreach \y in {2,4,6,8}
       \draw[ink] (0,\y)--++(-2pt,0) node[left] {$\y$};
  \foreach \x/\lab in {.125/{1/8},.25/{1/4}}
       \draw[ink] (\x,0)--++(0,-2pt) node[below] {$\lab$};
  \node[ink,below left] at (0,0) {$0$};
  \draw[ink!60,densely dashed] (.125,0)--(.125,\JointTop);
  \draw[ink!60,densely dashed] (.25,0)--(.25,7.2111);
  \draw[violet,line width=1.2pt] plot coordinates {\JointNormPoints};
  \draw[bluegreen,very thick,dashed] plot coordinates {\SingleNormPoints};
  \fill[violet] (.125,\JointTop) circle (2pt);
  \draw[bluegreen,fill=white,line width=1pt] (.125,2) circle (2.3pt);
  \fill[bluegreen] (.25,7.2111) circle (2.2pt);
  \node[bluegreen,anchor=east] at (.248,7.48) {$2\sqrt{13}$};
  \node[violet] at (.072,4.24) (dual) {both inputs};
  \draw[violet,->] (dual.south)--(.085,1.97);
  \node[bluegreen] at (.136,6.03) (single) {speed one only};
  \draw[bluegreen,->] (single.south east)--(.218,4.82);
 \end{scope}
 \begin{scope}[xshift=81.5mm,x=22.3cm,y=1mm]
  \draw[violet,line width=1pt] (0,-8.5)--(.125,-8.5);
  \fill[violet] (0,-8.5) circle (2pt) (.125,-8.5) circle (2pt);
  \node[violet,anchor=west] at (.132,-8.5) {$K_1,\ K_2$};
  \draw[bluegreen,dashed,line width=1pt] (.125,-14)--(.25,-14);
  \draw[bluegreen,fill=white,line width=1pt] (.125,-14) circle (2.3pt);
  \fill[bluegreen] (.25,-14) circle (2.2pt);
  \node[bluegreen,anchor=east] at (.118,-14) {$K_1$ only};
 \end{scope}
\end{tikzpicture}
\caption{Sampled decay and response norm in \eqref{pole-ex} for
$b=2$, $r=\eps|k|^2$. Bars mark $s_i r\le\Theta=1/4$.
At $r=1/8$ the filled point uses both columns and the open
point gives the right limit.}
\label{fig:dispersion}
\end{figure}

\section*{Use of artificial intelligence}
OpenAI Codex was used extensively to develop and check the mathematical
arguments, search the literature, draft and revise the manuscript,
prepare the figures and run the reproducibility checks.
Google Antigravity was used to revise the exposition and proof
presentation and to run compilation and reproducibility checks on
a draft.

\end{document}